\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0in]{geometry}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Counterflow: proof of no cycles or deadlocks},pdfauthor={Mark Steere}}
\newcommand{\piece}[4]{\put(#1,-#2){{#3#4}}}
\newcommand{\justified}[5]{\put(#1,-#2){\hbox to #3bp{#4\spaceskip=2pt plus 1fil minus 1fil\relax #5}}}
\definecolor{shadeA}{rgb}{0.9098,0.8392,0.698}
\definecolor{shadeB}{rgb}{0.6902,0.5569,0.3765}
\definecolor{shadeC}{rgb}{0.2314,0.1412,0.0628}
\definecolor{shadeD}{rgb}{0.3608,0.4353,0.7176}
\definecolor{shadeE}{rgb}{0.902,0.3137,0.2863}
\definecolor{shadeF}{rgb}{0.251,0.251,0.251}
\definecolor{shadeG}{rgb}{0.2039,0.2784,0.6039}
\definecolor{shadeH}{rgb}{0.7098,0.149,0.1176}
\definecolor{shadeI}{rgb}{0.1177,0.5804,0.251}
\definecolor{shadeJ}{rgb}{0.9657,0.9389,0.8852}
\font\styleAFont=ptmb8t at 17.2154bp
\newcommand{\styleA}{\styleAFont\color{black}}
\font\styleBFont=ptmr8t at 11.9552bp
\newcommand{\styleB}{\styleBFont\color{black}}
\font\styleCFont=ptmr8t at 8.9664bp
\newcommand{\styleC}{\styleCFont\color{black}}
\font\styleDFont=ptmb8t at 9.9626bp
\newcommand{\styleD}{\styleDFont\color{black}}
\font\styleEFont=ptmr8t at 9.9626bp
\newcommand{\styleE}{\styleEFont\color{black}}
\font\styleFFont=ptmb8t at 14.3462bp
\newcommand{\styleF}{\styleFFont\color{black}}
\font\styleGFont=ptmr8t at 10.9091bp
\newcommand{\styleG}{\styleGFont\color{black}}
\font\styleHFont=ptmb8t at 10.9091bp
\newcommand{\styleH}{\styleHFont\color{black}}
\font\styleIFont=ptmri8t at 10.9091bp
\newcommand{\styleI}{\styleIFont\color{black}}
\font\styleJFont=cmr10 at 10.9091bp
\newcommand{\styleJ}{\styleJFont\color{black}}
\font\styleKFont=cmsy10 at 10.9091bp
\newcommand{\styleK}{\styleKFont\color{black}}
\font\styleLFont=cmmi10 at 10.9091bp
\newcommand{\styleL}{\styleLFont\color{black}}
\font\styleMFont=ptmr8t at 7.9701bp
\newcommand{\styleM}{\styleMFont\color{black}}
\font\styleNFont=ptmr8t at 6.9738bp
\newcommand{\styleN}{\styleNFont\color{black}}
\font\styleOFont=ptmr8t at 6.9738bp
\newcommand{\styleO}{\styleOFont\color{shadeF}}
\font\stylePFont=ptmb8t at 10.9589bp
\newcommand{\styleP}{\stylePFont\color{shadeG}}
\font\styleQFont=ptmb8t at 10.9589bp
\newcommand{\styleQ}{\styleQFont\color{shadeH}}
\font\styleRFont=cmsy10 at 9.9626bp
\newcommand{\styleR}{\styleRFont\color{black}}
\font\styleSFont=ptmb8t at 11.457bp
\newcommand{\styleS}{\styleSFont\color{white}}
\font\styleTFont=ptmr8t at 7.5716bp
\newcommand{\styleT}{\styleTFont\color{shadeH}}
\font\styleUFont=ptmr8t at 7.5716bp
\newcommand{\styleU}{\styleUFont\color{shadeG}}
\font\styleVFont=ptmri8t at 9.9626bp
\newcommand{\styleV}{\styleVFont\color{black}}
\font\styleWFont=ptmbi8t at 11.8555bp
\newcommand{\styleW}{\styleWFont\color{white}}
\begin{document}

% Page 1
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=black,fill=none,line width=0.398bp] (72,588.722) --(259.197,588.722);
\end{tikzpicture}}
\piece{140.079}{80.261}{\styleA}{Counterflow:}
\justified{246.057}{80.261}{225.8662}{\styleA}{proof of no cycles or deadlocks}
\justified{224.827}{112.64}{157.3663}{\styleB}{Mark Steere (with AI assistance)}
\piece{382.191}{110.282}{\styleC}{*}
\justified{267.989}{138.0441}{76.0231}{\styleB}{December 2026}
\piece{99.273}{184.3711}{\styleD}{Abstract.}
\justified{144.576}{184.3711}{368.1478}{\styleE}{Counterflow is a board game for two players in which two armies of checkers flow through}
\justified{99.273}{196.3261}{130.4304}{\styleE}{each other in opposite directions.}
\justified{234.2961}{196.3261}{227.456}{\styleE}{This paper proves that cycles and deadlocks cannot occur.}
\justified{466.3449}{196.3261}{46.3858}{\styleE}{No position}
\justified{99.273}{208.2811}{106.7891}{\styleE}{comes up twice in a game.}
\justified{211.3821}{208.2811}{242.2703}{\styleE}{In every reachable position in which neither player has won,}
\justified{456.432}{208.2811}{56.2986}{\styleE}{at least one of}
\justified{99.273}{220.2361}{131.9347}{\styleE}{the two players has a legal move.}
\justified{236.189}{220.2361}{115.4566}{\styleE}{Every game ends with a win.}
\justified{72}{273.7822}{95.0723}{\styleF}{1 Introduction}
\justified{72}{305.0972}{126.3492}{\styleG}{Counterflow is a two-player,}
\justified{202.0474}{305.0972}{152.6729}{\styleG}{non-capturing breakthrough game.}
\justified{361.342}{305.0972}{178.6583}{\styleG}{Blue checkers start in the upper rows of}
\justified{72}{318.6472}{44.4546}{\styleG}{the board,}
\justified{120.2073}{318.6472}{181.451}{\styleG}{and red checkers start in the lower rows.}
\justified{308.3456}{318.6472}{231.6546}{\styleG}{The two armies flow through each other in opposite}
\piece{72}{332.1962}{\styleG}{directions.}
\piece{72}{352.2212}{\styleG}{A}
\piece{82.753}{352.2212}{\styleH}{cycle}
\justified{108.647}{352.2212}{317.1929}{\styleG}{is a series of moves that leads from a position back to the same position.}
\piece{431.5126}{352.2212}{\styleG}{A}
\piece{442.266}{352.2212}{\styleH}{deadlock}
\justified{486.9669}{352.2212}{53.029}{\styleG}{is a position}
\justified{71.9999}{365.7702}{310.8656}{\styleG}{in which neither player has won and neither player has a legal move.}
\justified{389.8146}{365.7702}{150.1855}{\styleG}{This paper proves that cycles and}
\justified{71.9999}{379.3192}{174.6111}{\styleG}{deadlocks cannot occur in Counterflow,}
\justified{249.9601}{379.3192}{101.0836}{\styleG}{on a board of any size.}
\justified{357.2401}{379.3192}{150.6764}{\styleG}{Counterflow is finite and decisive.}
\piece{514.1129}{379.3192}{\styleG}{Every}
\justified{71.9999}{392.8682}{108.4037}{\styleG}{game produces a winner.}
\justified{71.9999}{412.8932}{58.0364}{\styleG}{Mark Steere,}
\justified{134.8909}{412.8932}{132.3382}{\styleG}{in collaboration with Claude,}
\justified{272.0837}{412.8932}{152.6837}{\styleG}{an AI model made by Anthropic,}
\justified{429.6111}{412.8932}{110.3891}{\styleG}{designed Counterflow in}
\justified{71.9999}{426.4422}{72.9928}{\styleG}{November 2026.}
\piece{71.9999}{468.0332}{\styleF}{2}
\justified{89.2154}{468.0332}{153.2748}{\styleF}{The rules of Counterflow}
\justified{71.9999}{499.3492}{52.08}{\styleH}{The board.}
\justified{130.3669}{499.3492}{174.011}{\styleG}{Counterflow is played on an odd-sided,}
\justified{307.7925}{499.3492}{59.3237}{\styleG}{square board.}
\justified{373.4108}{499.3492}{57.9273}{\styleG}{In this paper,}
\piece{434.7639}{499.3492}{\styleI}{n}
\justified{443.5009}{499.3492}{96.5019}{\styleG}{stands for the number}
\justified{71.9999}{512.8982}{93.4146}{\styleG}{of rows of the board,}
\justified{168.9164}{512.8982}{167.0728}{\styleG}{which is also the number of columns.}
\justified{342.3819}{512.8982}{53.64}{\styleG}{The number}
\piece{399.3709}{512.8982}{\styleI}{n}
\justified{408.1779}{512.8982}{29.7164}{\styleG}{is odd,}
\piece{441.4071}{512.8982}{\styleG}{and}
\piece{460.5079}{512.8982}{\styleI}{n}
\justified{469.3149}{512.8982}{53.389}{\styleG}{is at least 3.}
\piece{529.0858}{512.8982}{\styleG}{At}
\justified{71.9999}{526.4473}{93.6873}{\styleG}{the start of the game,}
\justified{169.0255}{526.4473}{109.7346}{\styleG}{the middle row is empty.}
\justified{284.9455}{526.4473}{218.8254}{\styleG}{Blue checkers fill the rows above the middle row,}
\justified{507.1091}{526.4473}{32.8909}{\styleG}{and red}
\justified{71.9999}{539.9962}{191.8692}{\styleG}{checkers fill the rows below the middle row.}
\justified{269.2692}{539.9962}{68.9455}{\styleG}{Each player has}
\piece{340.8829}{539.9962}{\styleI}{k}
\justified{348.5809}{539.9962}{126.0981}{\styleG}{filled rows at the start, where}
\piece{477.3429}{539.9962}{\styleI}{k}
\justified{484.7429}{539.9962}{15.0873}{\styleJ}{= (}
\piece{499.8219}{539.9962}{\styleI}{n}
\piece{506.7389}{539.9962}{\styleK}{\char0{}}
\piece{516.6769}{539.9962}{\styleG}{1}
\piece{522.1309}{539.9962}{\styleJ}{)}
\piece{526.3639}{539.9962}{\styleL}{\char61{}}
\piece{531.8179}{539.9962}{\styleG}{2.}
\justified{71.9999}{553.5452}{68.2473}{\styleG}{Each player has}
\piece{142.5709}{553.5452}{\styleI}{kn}
\piece{155.3739}{553.5452}{\styleG}{checkers.}
\justified{201.203}{553.5452}{188.9347}{\styleG}{No checker is ever removed from the board.}
\justified{395.1886}{553.5452}{60.9819}{\styleG}{The board has}
\piece{458.4939}{553.5452}{\styleI}{n}
\piece{463.9479}{549.5852}{\styleM}{2}
\piece{470.7519}{553.5452}{\styleG}{squares,}
\justified{508.5955}{553.5452}{31.4072}{\styleG}{and the}
\piece{71.9998}{567.0942}{\styleG}{2}
\piece{77.4548}{567.0942}{\styleI}{kn}
\piece{90.3748}{567.0942}{\styleJ}{=}
\piece{101.2888}{567.0942}{\styleI}{n}
\piece{106.7429}{563.1353}{\styleM}{2}
\piece{112.7498}{567.0942}{\styleK}{\char0{}}
\piece{122.7498}{567.0942}{\styleI}{n}
\justified{130.9558}{567.0942}{97.5274}{\styleG}{checkers leave exactly}
\piece{231.2358}{567.0942}{\styleI}{n}
\justified{239.4408}{567.0942}{139.1563}{\styleG}{squares unoccupied at all times.}
\justified{384.0954}{567.0942}{155.9018}{\styleG}{Figure 1 shows the starting position}
\justified{71.9998}{580.6442}{35.1491}{\styleG}{on the 5}
\piece{108.6638}{580.6442}{\styleK}{\char2{}}
\justified{118.6548}{580.6442}{35.7491}{\styleG}{5 board.}
\piece{84.154}{597.469}{\styleN}{*}
\justified{88.139}{599.183}{41.9807}{\styleC}{The proofs,}
\justified{133.1683}{599.183}{49.9518}{\styleC}{the programs,}
\justified{186.1776}{599.183}{40.4923}{\styleC}{the figures,}
\justified{229.7185}{599.183}{261.1194}{\styleC}{and the text of this paper were developed in collaboration with Claude,}
\justified{493.8864}{599.183}{46.1142}{\styleC}{an AI model}
\justified{72}{610.142}{71.4712}{\styleC}{made by Anthropic.}
\piece{303.273}{749.888}{\styleG}{1}
% Navigation
\put(72,-68.4){\hypertarget{refDoc-Start}{}}
\put(72,-251.53){\hypertarget{refsection.1}{}}
\put(72,-443.733){\hypertarget{refsection.2}{}}
\put(383.096,-570.452){\hyperlink{reffigure.caption.1}{\phantom{\rule{38.681bp}{13.646bp}}}}
\put(72,0){\pdfbookmark[1]{Introduction}{toc0}}
\put(72,0){\pdfbookmark[1]{The rules of Counterflow}{toc1}}
\end{picture}\par

% Page 2
\newpage
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=none,fill=shadeA] (160.015,197.433) --(160.015,84.0453) --(273.4027,84.0453) --(273.4027,197.433) --(160.015,197.433);
\path[draw=shadeB,fill=none,line width=0.4981bp] (182.6925,197.433) --(182.6925,84.0453);
\path[draw=shadeB,fill=none,line width=0.4981bp] (205.3701,197.433) --(205.3701,84.0453);
\path[draw=shadeB,fill=none,line width=0.4981bp] (228.0476,197.433) --(228.0476,84.0453);
\path[draw=shadeB,fill=none,line width=0.4981bp] (250.7251,197.433) --(250.7251,84.0453);
\path[draw=shadeB,fill=none,line width=0.4981bp] (160.015,174.7554) --(273.4027,174.7554);
\path[draw=shadeB,fill=none,line width=0.4981bp] (160.015,152.0779) --(273.4027,152.0779);
\path[draw=shadeB,fill=none,line width=0.4981bp] (160.015,129.4004) --(273.4027,129.4004);
\path[draw=shadeB,fill=none,line width=0.4981bp] (160.015,106.7228) --(273.4027,106.7228);
\path[draw=shadeC,fill=none,line width=1.0959bp] (160.015,197.433) --(160.015,84.0453) --(273.4027,84.0453) --(273.4027,197.433) --(160.015,197.433);
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (171.3538,95.3841) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (194.0313,95.3841) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (216.7088,95.3841) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (239.3864,95.3841) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (262.0639,95.3841) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (171.3538,118.0616) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (194.0313,118.0616) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (216.7088,118.0616) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (239.3864,118.0616) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (262.0639,118.0616) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (171.3538,163.4167) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (194.0313,163.4167) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (216.7088,163.4167) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (239.3864,163.4167) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (262.0639,163.4167) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (171.3538,186.0942) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (194.0313,186.0942) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (216.7088,186.0942) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (239.3864,186.0942) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (262.0639,186.0942) circle[radius=8.1639bp];
\path[draw=shadeE,fill=none,line width=1.594bp] (285.8754,139.6052) --(285.8754,116.0778);
\path[draw=shadeE,fill=shadeE,line width=1.0087bp] (285.8754,113.52) --(284.1228,116.9858) --(285.8754,115.8257) --(287.6279,116.9858) --(285.8754,113.52);
\path[draw=shadeD,fill=none,line width=1.594bp] (285.8754,141.8731) --(285.8754,165.4005);
\path[draw=shadeD,fill=shadeD,line width=1.0087bp] (285.8754,167.9583) --(287.6279,164.4925) --(285.8754,165.6526) --(284.1228,164.4925) --(285.8754,167.9583);
\end{tikzpicture}}
\piece{169.806}{205.005}{\styleO}{a}
\piece{192.288}{205.005}{\styleO}{b}
\piece{215.16}{205.005}{\styleO}{c}
\piece{237.642}{205.005}{\styleO}{d}
\piece{260.515}{205.005}{\styleO}{e}
\piece{153.141}{188.459}{\styleO}{1}
\piece{153.141}{165.782}{\styleO}{2}
\piece{153.141}{143.07}{\styleO}{3}
\piece{153.141}{120.427}{\styleO}{4}
\piece{153.141}{97.715}{\styleO}{5}
\justified{277.586}{98.38}{22.9361}{\styleC}{row 5:}
\justified{305.0053}{98.38}{122.4721}{\styleC}{Red's far row and Blue's near row}
\justified{277.586}{189.089}{22.9361}{\styleC}{row 1:}
\justified{305.0053}{189.089}{122.4721}{\styleC}{Red's near row and Blue's far row}
\piece{206.051}{77.571}{\styleP}{Blue}
\piece{207.273}{220.845}{\styleQ}{Red}
\justified{292.876}{128.069}{51.0367}{\styleC}{Red moves up}
\justified{292.876}{158.475}{64.2623}{\styleC}{Blue moves down}
\justified{204.398}{239.402}{38.0073}{\styleD}{Figure 1.}
\justified{247.387}{239.402}{117.0605}{\styleE}{The starting position on the 5}
\piece{365.83}{239.402}{\styleR}{\char2{}}
\justified{374.955}{239.402}{32.6474}{\styleE}{5 board.}
\piece{72}{271.98}{\styleH}{Directions.}
\justified{129.043}{271.98}{126.3819}{\styleG}{The rows are numbered 1 to}
\piece{258.946}{271.98}{\styleI}{n}
\justified{267.92}{271.98}{140.3019}{\styleG}{from the bottom of each figure.}
\justified{414.8655}{271.98}{125.1382}{\styleG}{Red's checkers move up the}
\justified{72}{285.529}{79.9201}{\styleG}{board, toward row}
\piece{154.778}{285.529}{\styleI}{n}
\piece{160.233}{285.529}{\styleG}{.}
\justified{168.6112}{285.529}{232.3965}{\styleG}{Blue's checkers move down the board, toward row 1.}
\justified{406.6586}{285.529}{107.04}{\styleG}{For a red checker in row}
\piece{516.557}{285.529}{\styleI}{r}
\justified{521.051}{285.529}{18.9491}{\styleG}{, the}
\justified{72}{299.078}{96.1528}{\styleG}{next row ahead is row}
\piece{171.012}{299.078}{\styleI}{r}
\piece{177.071}{299.078}{\styleJ}{+}
\piece{187.111}{299.078}{\styleG}{1.}
\justified{200.9438}{299.078}{111.8946}{\styleG}{For a blue checker in row}
\piece{315.699}{299.078}{\styleI}{r}
\justified{320.193}{299.078}{117.96}{\styleG}{, the next row ahead is row}
\piece{441.014}{299.078}{\styleI}{r}
\piece{447.0721}{299.078}{\styleK}{\char0{}}
\piece{457.1121}{299.078}{\styleG}{1.}
\justified{470.9448}{299.078}{69.0545}{\styleG}{A checker in its}
\justified{72.0001}{312.627}{134.1819}{\styleG}{far row has no row ahead of it.}
\justified{211.8329}{312.627}{328.1673}{\styleG}{The words ahead and behind always refer to the direction of the checker or}
\justified{72.0001}{326.176}{96.8728}{\styleG}{the player in question.}
\piece{174.3056}{326.176}{\styleG}{Row}
\piece{197.3341}{326.176}{\styleI}{n}
\justified{205.4871}{326.176}{34.8218}{\styleG}{is Red's}
\justified{243.0121}{326.176}{34.4946}{\styleH}{far row}
\justified{277.511}{326.176}{86.2473}{\styleG}{, and row 1 is Red's}
\justified{366.462}{326.176}{41.7709}{\styleH}{near row}
\piece{408.237}{326.176}{\styleG}{.}
\justified{416.3861}{326.176}{123.6108}{\styleG}{Row 1 is Blue's far row, and}
\piece{72}{339.726}{\styleG}{row}
\piece{91.418}{339.726}{\styleI}{n}
\justified{99.6}{339.726}{80.8255}{\styleG}{is Blue's near row.}
\justified{72}{359.75}{96.2946}{\styleH}{Object of the game.}
\piece{176.463}{359.75}{\styleG}{A}
\piece{188.87}{359.75}{\styleH}{group}
\justified{221.09}{359.75}{318.9056}{\styleG}{is an orthogonally interconnected group of one or more same-colored}
\piece{72}{373.3}{\styleG}{checkers.}
\justified{120.4037}{373.3}{329.8147}{\styleG}{You win if all of your groups have at least one checker in your far row.}
\justified{457.8439}{373.3}{82.1564}{\styleG}{The game ends as}
\justified{72}{386.849}{96.0437}{\styleG}{soon as a player wins.}
\piece{72}{406.874}{\styleH}{Play.}
\justified{100.029}{406.874}{439.9746}{\styleG}{Red and Blue take turns moving checkers of their own color, one checker per turn, starting with Red.}
\justified{72}{420.423}{223.8001}{\styleG}{If you have an available move, you must make one.}
\justified{301.2547}{420.423}{119.0837}{\styleG}{If not, your turn is skipped.}
\justified{72}{440.448}{61.2219}{\styleH}{Legal moves.}
\justified{139.948}{440.448}{218.7929}{\styleG}{Checkers move like non-capturing Chess queens,}
\justified{362.5264}{440.448}{74.0399}{\styleG}{directly forward,}
\justified{440.3518}{440.448}{86.7819}{\styleG}{diagonally forward,}
\piece{530.9191}{440.448}{\styleG}{or}
\piece{72}{453.997}{\styleG}{sideways,}
\justified{117.9383}{453.997}{234.4256}{\styleG}{over any number of consecutive unoccupied squares.}
\justified{358.8766}{453.997}{58.2218}{\styleG}{In this paper,}
\justified{420.6984}{453.997}{119.3018}{\styleG}{a move directly forward or}
\justified{72}{467.546}{195.2511}{\styleG}{diagonally forward is called a forward move.}
\justified{272.5747}{467.546}{267.4254}{\styleG}{Two rules restrict these moves, the wall rule and the sideways}
\justified{72}{481.095}{73.6037}{\styleG}{move restriction.}
\justified{72}{501.12}{65.9564}{\styleH}{The wall rule.}
\justified{144.458}{501.12}{220.2328}{\styleG}{When a row is filled with same-colored checkers,}
\justified{368.2909}{501.12}{97.4182}{\styleG}{those checkers form a}
\piece{469.138}{501.12}{\styleH}{wall}
\piece{488.534}{501.12}{\styleG}{.}
\justified{497.7631}{501.12}{42.24}{\styleG}{You must}
\justified{72}{514.67}{148.6802}{\styleG}{not complete a wall except when:}
\justified{226.9311}{514.67}{129.491}{\styleG}{1) your move wins the game,}
\justified{359.8039}{514.67}{130.3309}{\styleG}{2) the wall is in your far row,}
\justified{493.5167}{514.67}{46.4836}{\styleG}{or 3) there}
\justified{72}{528.219}{288.4911}{\styleG}{is another wall of your color in the next row ahead of the wall.}
\justified{367.8548}{528.219}{172.1455}{\styleG}{This paper refers to the three cases as}
\justified{72}{541.768}{252.3819}{\styleG}{exception 1, exception 2, and exception 3 of the wall rule.}
\piece{72}{561.793}{\styleH}{Openings.}
\piece{123.988}{561.793}{\styleG}{An}
\piece{139.594}{561.793}{\styleH}{opening}
\justified{178.851}{561.793}{274.102}{\styleG}{of a checker is an unoccupied square in the next row ahead of it,}
\justified{455.3203}{561.793}{84.6764}{\styleG}{with one exception.}
\justified{72}{575.342}{337.1128}{\styleG}{A square is not an opening of a checker if all three of the following are true:}
\justified{415.0801}{575.342}{124.9199}{\styleG}{1) a checker of that color on}
\justified{72}{588.891}{151.1674}{\styleG}{the square would complete a wall,}
\justified{226.4838}{588.891}{209.6837}{\styleG}{2) the wall would not be in that color's far row,}
\justified{439.473}{588.891}{100.5272}{\styleG}{and 3) there would not}
\justified{72}{602.44}{273.5674}{\styleG}{be a wall of the wall's color in the next row ahead of the wall.}
\justified{351.4911}{602.44}{188.509}{\styleG}{This paper refers to the three statements as}
\justified{72}{615.99}{265.7455}{\styleG}{condition 1, condition 2, and condition 3 of the opening rule.}
\piece{72}{636.015}{\styleH}{Distance.}
\piece{121.067}{636.015}{\styleG}{The}
\piece{141.354}{636.015}{\styleH}{distance}
\justified{182.858}{636.015}{357.142}{\styleG}{of a checker is the number of columns from the checker's column to the column}
\justified{72}{649.564}{98.0619}{\styleG}{of its nearest opening.}
\justified{176.3674}{649.564}{275.4437}{\styleG}{An opening straight ahead of the checker is at a distance of 0.}
\justified{458.1275}{649.564}{81.8727}{\styleG}{A checker with no}
\justified{72}{663.113}{106.8001}{\styleG}{opening has no distance.}
\piece{184.1019}{663.113}{\styleG}{The}
\justified{203.646}{663.113}{77.7164}{\styleH}{shortest distance}
\justified{283.939}{663.113}{256.0582}{\styleG}{is the shortest distance of all checkers of both colors on the}
\piece{72}{676.662}{\styleG}{board.}
\piece{303.273}{749.888}{\styleG}{2}
% Navigation
\put(72,-61.625){\hypertarget{reffigure.caption.1}{}}
\end{picture}\par

% Page 3
\newpage
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=none,fill=shadeA] (253.559,205.976) --(253.559,92.5883) --(366.9467,92.5883) --(366.9467,205.976) --(253.559,205.976);
\path[draw=shadeB,fill=none,line width=0.4981bp] (276.2365,205.976) --(276.2365,92.5883);
\path[draw=shadeB,fill=none,line width=0.4981bp] (298.9141,205.976) --(298.9141,92.5883);
\path[draw=shadeB,fill=none,line width=0.4981bp] (321.5916,205.976) --(321.5916,92.5883);
\path[draw=shadeB,fill=none,line width=0.4981bp] (344.2691,205.976) --(344.2691,92.5883);
\path[draw=shadeB,fill=none,line width=0.4981bp] (253.559,183.2985) --(366.9467,183.2985);
\path[draw=shadeB,fill=none,line width=0.4981bp] (253.559,160.6209) --(366.9467,160.6209);
\path[draw=shadeB,fill=none,line width=0.4981bp] (253.559,137.9434) --(366.9467,137.9434);
\path[draw=shadeB,fill=none,line width=0.4981bp] (253.559,115.2659) --(366.9467,115.2659);
\path[draw=shadeC,fill=none,line width=1.0959bp] (253.559,205.976) --(253.559,92.5883) --(366.9467,92.5883) --(366.9467,205.976) --(253.559,205.976);
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (264.8978,103.9271) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (310.2528,103.9271) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (332.9304,103.9271) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (355.6079,103.9271) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (287.5753,126.6047) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (310.2528,126.6047) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (332.9304,126.6047) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (355.6079,126.6047) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (264.8978,149.2822) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (287.5753,149.2822) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (310.2528,149.2822) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (332.9304,149.2822) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (355.6079,149.2822) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (264.8978,171.9597) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (287.5753,171.9597) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (310.2528,171.9597) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (355.6079,171.9597) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (264.8978,194.6373) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (287.5753,194.6373) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (332.9304,194.6373) circle[radius=8.1639bp];
\path[draw=none,fill=shadeC] (264.8978,126.6046) circle[radius=2.4945bp];
\path[draw=none,fill=shadeC] (332.9304,171.9597) circle[radius=2.4945bp];
\end{tikzpicture}}
\justified{72}{79.359}{179.4111}{\styleH}{An example of openings and distances.}
\justified{256.863}{79.359}{149.7274}{\styleG}{Figure 2 shows a position on the 5}
\piece{408.104}{79.359}{\styleK}{\char2{}}
\justified{418.096}{79.359}{118.7563}{\styleG}{5 board, with Red to move.}
\piece{263.349}{213.548}{\styleO}{a}
\piece{285.831}{213.548}{\styleO}{b}
\piece{308.704}{213.548}{\styleO}{c}
\piece{331.186}{213.548}{\styleO}{d}
\piece{354.058}{213.548}{\styleO}{e}
\piece{246.685}{197.002}{\styleO}{1}
\piece{246.685}{174.324}{\styleO}{2}
\piece{246.685}{151.612}{\styleO}{3}
\piece{246.685}{128.97}{\styleO}{4}
\piece{246.685}{106.258}{\styleO}{5}
\piece{262.033}{153.388}{\styleS}{3}
\piece{284.711}{153.457}{\styleS}{2}
\piece{307.388}{153.457}{\styleS}{2}
\piece{330.065}{153.388}{\styleS}{3}
\piece{352.742}{153.457}{\styleS}{4}
\justified{72}{230.37}{38.1468}{\styleD}{Figure 2.}
\justified{115.343}{230.37}{76.9511}{\styleE}{A position on the 5}
\piece{193.73}{230.37}{\styleR}{\char2{}}
\justified{202.907}{230.37}{32.7869}{\styleE}{5 board,}
\justified{238.3639}{230.37}{73.7431}{\styleE}{with Red to move.}
\justified{317.2975}{230.37}{149.2995}{\styleE}{The dots mark the squares a4 and d2.}
\justified{471.7875}{230.37}{68.214}{\styleE}{The number on a}
\justified{72}{242.325}{153.3443}{\styleE}{checker is the distance of that checker.}
\justified{230.3257}{242.325}{178.6393}{\styleE}{A checker without a number has no opening.}
\justified{72}{274.903}{235.8437}{\styleG}{The square d2 is the only unoccupied square of row 2.}
\justified{313.2437}{274.903}{226.7564}{\styleG}{Row 2 is the next row ahead of the blue checkers on}
\justified{72}{288.452}{44.5637}{\styleG}{a3 and b3,}
\justified{119.0619}{288.452}{186.9272}{\styleG}{and d2 is an opening of both blue checkers.}
\justified{311.1491}{288.452}{197.8584}{\styleG}{The blue checker on b3 is 2 columns from d2,}
\justified{511.5057}{288.452}{28.4945}{\styleG}{and its}
\justified{72}{302.001}{56.8801}{\styleG}{distance is 2.}
\justified{134.4983}{302.001}{292.3202}{\styleG}{The blue checker on a3 is 3 columns from d2, and its distance is 3.}
\justified{432.4366}{302.001}{107.5637}{\styleG}{An opening of a checker}
\justified{72}{315.551}{250.4838}{\styleG}{does not have to be a square that the checker can move to.}
\justified{327.7529}{315.551}{212.2472}{\styleG}{Neither of the two blue checkers can move to d2.}
\justified{72}{335.575}{310.8002}{\styleG}{Row 2 is also the next row ahead of the red checkers on a1, b1, and d1.}
\justified{388.353}{335.575}{151.6473}{\styleG}{The square d2 is not an opening of}
\justified{72}{349.125}{336.5565}{\styleG}{these three checkers, because all three conditions of the opening rule are true:}
\justified{413.8584}{349.125}{126.1418}{\styleG}{1) a red checker on d2 would}
\justified{72}{362.674}{382.2329}{\styleG}{complete a wall in row 2, 2) row 2 is not Red's far row, and 3) Red has no wall in row 3.}
\justified{459.5784}{362.674}{80.4218}{\styleG}{The wall rule does}
\justified{72}{376.223}{203.8256}{\styleG}{not allow the red checker on d1 to move to d2.}
\justified{281.4657}{376.223}{258.5347}{\styleG}{The move would complete a wall in row 2, and none of the}
\justified{72}{389.772}{169.0911}{\styleG}{three exceptions of the wall rule holds.}
\justified{72}{409.797}{73.7128}{\styleG}{In the same way,}
\justified{148.7019}{409.797}{234.142}{\styleG}{the square a4 is the only unoccupied square of row 4.}
\justified{388.6039}{409.797}{151.3965}{\styleG}{The square a4 is an opening of the}
\justified{72}{423.346}{85.331}{\styleG}{red checkers on c3,}
\piece{160.571}{423.346}{\styleG}{d3,}
\justified{177.4474}{423.346}{31.9091}{\styleG}{and e3,}
\justified{212.5965}{423.346}{121.1127}{\styleG}{and their distances are 2, 3,}
\justified{336.9492}{423.346}{27.0655}{\styleG}{and 4.}
\justified{370.0911}{423.346}{169.9092}{\styleG}{The square a4 is not an opening of the}
\justified{72}{436.8951}{388.6147}{\styleG}{blue checkers in row 5, because all three conditions of the opening rule are true for them.}
\justified{72}{456.92}{191.5638}{\styleG}{The other three unoccupied squares are b5,}
\piece{267.142}{456.92}{\styleG}{c1,}
\justified{283.7347}{456.92}{32.1818}{\styleG}{and e1.}
\justified{322.3856}{456.92}{217.6146}{\styleG}{The square b5 could only be an opening of a red}
\justified{72}{470.47}{77.4328}{\styleG}{checker in row 4,}
\justified{153.0328}{470.47}{139.0037}{\styleG}{and no red checker is in row 4.}
\justified{298.5384}{470.47}{241.462}{\styleG}{The squares c1 and e1 could only be openings of blue}
\justified{72}{484.019}{221.302}{\styleG}{checkers in row 2, and no blue checker is in row 2.}
\justified{72}{504.044}{131.4547}{\styleG}{Five checkers have a distance.}
\justified{208.9092}{504.044}{113.0182}{\styleG}{The shortest distance is 2.}
\justified{72}{524.069}{144.7202}{\styleH}{The sideways move restriction.}
\justified{222.927}{524.069}{317.0727}{\styleG}{A sideways move is legal only if 1) the shortest distance after the move}
\justified{72}{537.618}{364.0148}{\styleG}{is shorter than the shortest distance before the move, or 2) the move wins the game.}
\justified{441.4911}{537.618}{98.5091}{\styleG}{If the shortest distance}
\justified{72}{551.167}{301.4947}{\styleG}{is 0, no sideways move is legal, except for a winning sideways move.}
\piece{303.273}{749.888}{\styleG}{3}
% Navigation
\put(72,-84.908){\hypertarget{reffigure.caption.2}{}}
\put(255.867,-82.717){\hyperlink{reffigure.caption.2}{\phantom{\rule{38.658bp}{11.871bp}}}}
\end{picture}\par

% Page 4
\newpage
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=none,fill=shadeA] (106.157,246.624) --(106.157,133.2363) --(219.5447,133.2363) --(219.5447,246.624) --(106.157,246.624);
\path[draw=shadeB,fill=none,line width=0.4981bp] (128.8345,246.624) --(128.8345,133.2363);
\path[draw=shadeB,fill=none,line width=0.4981bp] (151.5121,246.624) --(151.5121,133.2363);
\path[draw=shadeB,fill=none,line width=0.4981bp] (174.1896,246.624) --(174.1896,133.2363);
\path[draw=shadeB,fill=none,line width=0.4981bp] (196.8671,246.624) --(196.8671,133.2363);
\path[draw=shadeB,fill=none,line width=0.4981bp] (106.157,223.9465) --(219.5447,223.9465);
\path[draw=shadeB,fill=none,line width=0.4981bp] (106.157,201.269) --(219.5447,201.269);
\path[draw=shadeB,fill=none,line width=0.4981bp] (106.157,178.5914) --(219.5447,178.5914);
\path[draw=shadeB,fill=none,line width=0.4981bp] (106.157,155.9139) --(219.5447,155.9139);
\path[draw=shadeC,fill=none,line width=1.0959bp] (106.157,246.624) --(106.157,133.2363) --(219.5447,133.2363) --(219.5447,246.624) --(106.157,246.624);
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (117.4958,144.5751) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (162.8508,144.5751) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (185.5284,144.5751) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (208.2059,144.5751) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (140.1733,167.2527) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (162.8508,167.2527) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (185.5284,167.2527) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (208.2059,167.2527) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (117.4958,189.9302) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (140.1733,189.9302) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (162.8508,189.9302) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (185.5284,189.9302) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (208.2059,189.9302) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (117.4958,212.6077) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (140.1733,212.6077) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (162.8508,212.6077) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (208.2059,212.6077) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (117.4958,235.2853) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (140.1733,235.2853) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (185.5284,235.2853) circle[radius=8.1639bp];
\path[draw=none,fill=shadeC] (117.4958,167.2527) circle[radius=2.4945bp];
\path[draw=none,fill=shadeC] (185.5284,212.6077) circle[radius=2.4945bp];
\path[draw=none,fill=shadeA] (253.559,246.624) --(253.559,133.2363) --(366.9467,133.2363) --(366.9467,246.624) --(253.559,246.624);
\path[draw=shadeB,fill=none,line width=0.4981bp] (276.2365,246.624) --(276.2365,133.2363);
\path[draw=shadeB,fill=none,line width=0.4981bp] (298.9141,246.624) --(298.9141,133.2363);
\path[draw=shadeB,fill=none,line width=0.4981bp] (321.5916,246.624) --(321.5916,133.2363);
\path[draw=shadeB,fill=none,line width=0.4981bp] (344.2691,246.624) --(344.2691,133.2363);
\path[draw=shadeB,fill=none,line width=0.4981bp] (253.559,223.9465) --(366.9467,223.9465);
\path[draw=shadeB,fill=none,line width=0.4981bp] (253.559,201.269) --(366.9467,201.269);
\path[draw=shadeB,fill=none,line width=0.4981bp] (253.559,178.5914) --(366.9467,178.5914);
\path[draw=shadeB,fill=none,line width=0.4981bp] (253.559,155.9139) --(366.9467,155.9139);
\path[draw=shadeC,fill=none,line width=1.0959bp] (253.559,246.624) --(253.559,133.2363) --(366.9467,133.2363) --(366.9467,246.624) --(253.559,246.624);
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (264.8977,144.5751) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (310.2528,144.5751) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (332.9303,144.5751) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (355.6079,144.5751) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (287.5753,167.2527) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (310.2528,167.2527) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (332.9303,167.2527) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (355.6079,167.2527) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (264.8977,189.9302) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (287.5753,189.9302) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (310.2528,189.9302) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (332.9303,189.9302) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (355.6079,189.9302) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (264.8977,212.6077) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (287.5753,212.6077) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (332.9303,212.6077) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (355.6079,212.6077) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (264.8977,235.2853) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (287.5753,235.2853) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (332.9303,235.2853) circle[radius=8.1639bp];
\path[draw=none,fill=shadeC] (264.8978,167.2527) circle[radius=2.4946bp];
\path[draw=none,fill=shadeC] (310.2528,212.6077) circle[radius=2.4946bp];
\path[draw=none,fill=shadeA] (400.961,246.624) --(400.961,133.2363) --(514.3487,133.2363) --(514.3487,246.624) --(400.961,246.624);
\path[draw=shadeB,fill=none,line width=0.4981bp] (423.6385,246.624) --(423.6385,133.2363);
\path[draw=shadeB,fill=none,line width=0.4981bp] (446.3161,246.624) --(446.3161,133.2363);
\path[draw=shadeB,fill=none,line width=0.4981bp] (468.9936,246.624) --(468.9936,133.2363);
\path[draw=shadeB,fill=none,line width=0.4981bp] (491.6711,246.624) --(491.6711,133.2363);
\path[draw=shadeB,fill=none,line width=0.4981bp] (400.961,223.9465) --(514.3487,223.9465);
\path[draw=shadeB,fill=none,line width=0.4981bp] (400.961,201.269) --(514.3487,201.269);
\path[draw=shadeB,fill=none,line width=0.4981bp] (400.961,178.5914) --(514.3487,178.5914);
\path[draw=shadeB,fill=none,line width=0.4981bp] (400.961,155.9139) --(514.3487,155.9139);
\path[draw=shadeC,fill=none,line width=1.0959bp] (400.961,246.624) --(400.961,133.2363) --(514.3487,133.2363) --(514.3487,246.624) --(400.961,246.624);
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (412.2998,144.5751) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (457.6548,144.5751) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (480.3324,144.5751) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (503.0099,144.5751) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (434.9773,167.2527) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (457.6548,167.2527) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (480.3324,167.2527) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (503.0099,167.2527) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (412.2998,189.9302) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (434.9773,189.9302) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (457.6548,189.9302) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (480.3324,189.9302) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (503.0099,189.9302) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (412.2998,212.6077) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (434.9773,212.6077) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (457.6548,212.6077) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (480.3324,212.6077) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (412.2998,235.2853) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (434.9773,235.2853) circle[radius=8.1639bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (480.3324,235.2853) circle[radius=8.1639bp];
\path[draw=none,fill=shadeC] (412.2998,167.2527) circle[radius=2.4946bp];
\path[draw=none,fill=shadeC] (503.0099,212.6077) circle[radius=2.4946bp];
\end{tikzpicture}}
\justified{72}{79.359}{147.6765}{\styleH}{An example of sideways moves.}
\justified{225.934}{79.359}{119.651}{\styleG}{In the position of Figure 2,}
\justified{348.9886}{79.359}{191.0072}{\styleG}{the red checkers on c2 and e2 are on either}
\justified{72}{92.908}{150.1855}{\styleG}{side of the unoccupied square d2.}
\justified{228.8837}{92.908}{287.4546}{\styleG}{A sideways move could take either of the two checkers onto d2.}
\piece{523.0365}{92.908}{\styleG}{The}
\justified{72}{106.457}{377.2148}{\styleG}{sideways move restriction allows one of the two moves and does not allow the other.}
\justified{455.6294}{106.457}{84.371}{\styleG}{Figure 3 shows the}
\justified{72}{120.006}{223.1566}{\styleG}{position and the board after each of the two moves.}
\piece{115.948}{254.195}{\styleO}{a}
\piece{138.429}{254.195}{\styleO}{b}
\piece{161.302}{254.195}{\styleO}{c}
\piece{183.784}{254.195}{\styleO}{d}
\piece{206.657}{254.195}{\styleO}{e}
\piece{99.283}{237.649}{\styleO}{1}
\piece{99.283}{214.972}{\styleO}{2}
\piece{99.283}{192.26}{\styleO}{3}
\piece{99.283}{169.618}{\styleO}{4}
\piece{99.283}{146.905}{\styleO}{5}
\piece{114.631}{194.036}{\styleS}{3}
\piece{137.309}{194.104}{\styleS}{2}
\piece{159.986}{194.104}{\styleS}{2}
\piece{182.663}{194.036}{\styleS}{3}
\piece{205.34}{194.104}{\styleS}{4}
\piece{157.321}{267.545}{\styleE}{(a)}
\piece{263.349}{254.195}{\styleO}{a}
\piece{285.831}{254.195}{\styleO}{b}
\piece{308.704}{254.195}{\styleO}{c}
\piece{331.186}{254.195}{\styleO}{d}
\piece{354.058}{254.195}{\styleO}{e}
\piece{246.685}{237.649}{\styleO}{1}
\piece{246.685}{214.972}{\styleO}{2}
\piece{246.685}{192.26}{\styleO}{3}
\piece{246.685}{169.618}{\styleO}{4}
\piece{246.685}{146.905}{\styleO}{5}
\piece{262.033}{194.104}{\styleS}{2}
\piece{284.711}{194.104}{\styleS}{1}
\piece{307.388}{194.104}{\styleS}{2}
\piece{330.065}{194.036}{\styleS}{3}
\piece{352.742}{194.104}{\styleS}{4}
\piece{304.444}{267.545}{\styleE}{(b)}
\piece{410.751}{254.195}{\styleO}{a}
\piece{433.233}{254.195}{\styleO}{b}
\piece{456.106}{254.195}{\styleO}{c}
\piece{478.588}{254.195}{\styleO}{d}
\piece{501.46}{254.195}{\styleO}{e}
\piece{394.087}{237.649}{\styleO}{1}
\piece{394.087}{214.972}{\styleO}{2}
\piece{394.087}{192.26}{\styleO}{3}
\piece{394.087}{169.618}{\styleO}{4}
\piece{394.087}{146.905}{\styleO}{5}
\piece{409.435}{194.104}{\styleS}{4}
\piece{432.112}{194.036}{\styleS}{3}
\piece{454.79}{194.104}{\styleS}{2}
\piece{477.467}{194.036}{\styleS}{3}
\piece{500.144}{194.104}{\styleS}{4}
\piece{452.125}{267.545}{\styleE}{(c)}
\justified{72}{279.816}{38.5652}{\styleD}{Figure 3.}
\justified{116.374}{279.816}{87.8303}{\styleE}{Two sideways moves.}
\justified{210.0224}{279.816}{275.1968}{\styleE}{The dots mark the squares that are openings of at least one checker.}
\justified{491.0274}{279.816}{48.9762}{\styleE}{The number}
\justified{72}{291.771}{174.8337}{\styleE}{on a checker is the distance of that checker.}
\justified{252.2135}{291.771}{114.2311}{\styleE}{(a) The position of Figure 2,}
\justified{369.2641}{291.771}{74.1117}{\styleE}{with Red to move.}
\justified{448.7556}{291.771}{91.2475}{\styleE}{(b) The board after the}
\justified{72}{303.727}{140.901}{\styleE}{move from c2 to d2, which is legal.}
\justified{217.8823}{303.727}{306.2503}{\styleE}{(c) The board as it would be after the move from e2 to d2, which is not legal.}
\justified{72}{336.304}{208.462}{\styleG}{Figure 3(a) shows the position before the move.}
\justified{285.9165}{336.304}{113.0182}{\styleG}{The shortest distance is 2.}
\justified{72}{356.3289}{264.633}{\styleG}{Figure 3(b) shows the board after the move from c2 to d2.}
\justified{343.7239}{356.3289}{196.2765}{\styleG}{The unoccupied square of row 2 is now c2,}
\justified{72}{369.8789}{205.6365}{\styleG}{which is 1 column from the blue checker on b3.}
\justified{282.7965}{369.8789}{186.8401}{\styleG}{The distance of the blue checker on b3 is 1,}
\justified{472.1239}{369.8789}{67.8764}{\styleG}{and the shortest}
\justified{72}{383.4279}{56.0182}{\styleG}{distance is 1.}
\justified{133.1455}{383.4279}{384.7639}{\styleG}{The shortest distance after the move is shorter than the shortest distance before the move.}
\piece{523.0367}{383.4279}{\styleG}{The}
\justified{72}{396.977}{60.3601}{\styleG}{move is legal.}
\justified{72}{417.002}{320.0292}{\styleG}{Figure 3(c) shows the board as it would be after the move from e2 to d2.}
\justified{397.9311}{417.002}{142.0692}{\styleG}{The unoccupied square of row 2}
\justified{72}{430.551}{270.2511}{\styleG}{would be e2, which is 3 columns from the blue checker on b3.}
\justified{347.6184}{430.551}{192.3819}{\styleG}{The distance of the red checker on c3 would}
\justified{72}{444.1}{42.5891}{\styleG}{still be 2,}
\justified{118.7455}{444.1}{187.8655}{\styleG}{and the shortest distance would still be 2.}
\justified{313.7783}{444.1}{226.2218}{\styleG}{The shortest distance after the move would not be}
\justified{72}{457.649}{391.9639}{\styleG}{shorter than the shortest distance before the move, and the move would not win the game.}
\justified{469.5275}{457.649}{70.4727}{\styleG}{The move is not}
\piece{72}{471.199}{\styleG}{legal.}
\piece{72}{512.7889}{\styleF}{3}
\justified{89.2154}{512.7889}{282.3045}{\styleF}{Reachable positions and the plan of the proofs}
\justified{72}{544.105}{95.1492}{\styleH}{Reachable positions.}
\piece{172.596}{544.105}{\styleG}{A}
\piece{183.191}{544.105}{\styleH}{position}
\justified{222.891}{544.105}{206.1274}{\styleG}{is an arrangement of the checkers on the board.}
\piece{434.462}{544.105}{\styleG}{A}
\justified{445.055}{544.105}{84.9491}{\styleH}{reachable position}
\piece{532.724}{544.105}{\styleG}{is}
\justified{72}{557.6539}{168.9274}{\styleG}{a position that can come up in a game.}
\justified{246.6438}{557.6539}{293.3564}{\styleG}{A player has won in a position if all of his groups have at least one}
\justified{72}{571.2029}{99.0438}{\styleG}{checker in his far row.}
\justified{177.4038}{571.2029}{326.7055}{\styleG}{A winning move leads to a reachable position in which a player has won,}
\justified{507.5893}{571.2029}{32.4109}{\styleG}{and the}
\justified{72}{584.752}{57.491}{\styleG}{game is over.}
\justified{72}{604.777}{85.5819}{\styleH}{Plan of the proofs.}
\justified{163.208}{604.777}{125.2473}{\styleG}{The paper proves six claims.}
\justified{294.0735}{604.777}{245.9236}{\styleG}{Claims 1 to 4 are about the reachable positions in which}
\justified{72}{618.3259}{104.5528}{\styleG}{neither player has won.}
\justified{183.4474}{618.3259}{220.9855}{\styleG}{Claim 1 is about the rows in which walls can be.}
\justified{411.3275}{618.3259}{128.6728}{\styleG}{Claim 2 is about unoccupied}
\piece{72}{631.876}{\styleG}{squares,}
\justified{110.5419}{631.876}{171.7528}{\styleG}{and the proof of Claim 2 uses Claim 1.}
\justified{288.1965}{631.876}{117.851}{\styleG}{Claim 3 is about openings,}
\justified{409.1457}{631.876}{130.8546}{\styleG}{and the proof of Claim 3 uses}
\justified{72}{645.4249}{37.7455}{\styleG}{Claim 2.}
\justified{115.44}{645.4249}{121.5492}{\styleG}{Claim 4 is about deadlocks,}
\justified{239.9238}{645.4249}{170.6727}{\styleG}{and the proof of Claim 4 uses Claim 3.}
\justified{416.291}{645.4249}{123.7091}{\styleG}{Claim 5 is about cycles, and}
\justified{72}{658.9739}{212.2256}{\styleG}{the proof of Claim 5 uses Claim 3 and Claim 4.}
\justified{290.4656}{658.9739}{113.9237}{\styleG}{Claim 6 is about winners,}
\justified{407.7711}{658.9739}{132.2291}{\styleG}{and the proof of Claim 6 uses}
\justified{72}{672.5229}{93.6437}{\styleG}{Claim 4 and Claim 5.}
\piece{303.273}{749.8879}{\styleG}{4}
% Navigation
\put(72,-125.556){\hypertarget{reffigure.caption.3}{}}
\put(72,-490.742){\hypertarget{refsection.3}{}}
\put(304.659,-82.717){\hyperlink{reffigure.caption.2}{\phantom{\rule{39.195bp}{11.871bp}}}}
\put(454.635,-109.815){\hyperlink{reffigure.caption.3}{\phantom{\rule{39.297bp}{11.75bp}}}}
\put(329.204,-294.925){\hyperlink{reffigure.caption.2}{\phantom{\rule{35.743bp}{10.904bp}}}}
\put(71.004,-339.662){\hyperlink{reffigure.caption.3}{\phantom{\rule{50.766bp}{11.75bp}}}}
\put(71.004,-359.687){\hyperlink{reffigure.caption.3}{\phantom{\rule{52.464bp}{11.75bp}}}}
\put(71.004,-420.36){\hyperlink{reffigure.caption.3}{\phantom{\rule{51.062bp}{11.751bp}}}}
\put(72,0){\pdfbookmark[1]{Reachable positions and the plan of the proofs}{toc2}}
\end{picture}\par

% Page 5
\newpage
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=none,fill=shadeA] (91.598,601.613) --(91.598,492.4772) --(200.7338,492.4772) --(200.7338,601.613) --(91.598,601.613);
\path[draw=shadeB,fill=none,line width=0.4981bp] (107.1888,601.613) --(107.1888,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (122.7797,601.613) --(122.7797,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (138.3705,601.613) --(138.3705,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (153.9613,601.613) --(153.9613,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (169.5522,601.613) --(169.5522,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (185.143,601.613) --(185.143,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (91.598,586.0222) --(200.7338,586.0222);
\path[draw=shadeB,fill=none,line width=0.4981bp] (91.598,570.4314) --(200.7338,570.4314);
\path[draw=shadeB,fill=none,line width=0.4981bp] (91.598,554.8406) --(200.7338,554.8406);
\path[draw=shadeB,fill=none,line width=0.4981bp] (91.598,539.2498) --(200.7338,539.2498);
\path[draw=shadeB,fill=none,line width=0.4981bp] (91.598,523.6589) --(200.7338,523.6589);
\path[draw=shadeB,fill=none,line width=0.4981bp] (91.598,508.0681) --(200.7338,508.0681);
\path[draw=shadeC,fill=none,line width=1.0959bp] (91.598,601.613) --(91.598,492.4772) --(200.7338,492.4772) --(200.7338,601.613) --(91.598,601.613);
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (99.3934,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (114.9842,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (130.5751,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (146.1659,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (161.7567,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (177.3475,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (192.9384,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (99.3934,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (114.9842,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (130.5751,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (146.1659,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (161.7567,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (177.3475,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (192.9384,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (99.3934,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (114.9842,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (130.5751,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (146.1659,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (161.7567,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (177.3475,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (192.9384,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (99.3934,562.636) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (114.9842,562.636) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (130.5751,562.636) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (146.1659,562.636) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (161.7567,562.636) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (177.3475,562.636) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (192.9384,562.636) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (99.3934,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (114.9842,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (130.5751,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (146.1659,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (161.7567,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (177.3475,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (192.9384,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (99.3934,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (114.9842,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (130.5751,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (146.1659,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (161.7567,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (177.3475,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (192.9384,593.8177) circle[radius=5.6127bp];
\path[draw=none,fill=shadeA] (242.047,601.613) --(242.047,492.4772) --(351.1828,492.4772) --(351.1828,601.613) --(242.047,601.613);
\path[draw=shadeB,fill=none,line width=0.4981bp] (257.6378,601.613) --(257.6378,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (273.2287,601.613) --(273.2287,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (288.8195,601.613) --(288.8195,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (304.4103,601.613) --(304.4103,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (320.0012,601.613) --(320.0012,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (335.592,601.613) --(335.592,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (242.047,586.0222) --(351.1828,586.0222);
\path[draw=shadeB,fill=none,line width=0.4981bp] (242.047,570.4314) --(351.1828,570.4314);
\path[draw=shadeB,fill=none,line width=0.4981bp] (242.047,554.8406) --(351.1828,554.8406);
\path[draw=shadeB,fill=none,line width=0.4981bp] (242.047,539.2498) --(351.1828,539.2498);
\path[draw=shadeB,fill=none,line width=0.4981bp] (242.047,523.6589) --(351.1828,523.6589);
\path[draw=shadeB,fill=none,line width=0.4981bp] (242.047,508.0681) --(351.1828,508.0681);
\path[draw=shadeC,fill=none,line width=1.0959bp] (242.047,601.613) --(242.047,492.4772) --(351.1828,492.4772) --(351.1828,601.613) --(242.047,601.613);
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (249.8424,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (265.4332,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (281.0241,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (296.6149,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (312.2057,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (327.7965,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (343.3874,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (249.8424,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (265.4332,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (281.0241,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (296.6149,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (312.2057,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (327.7965,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (343.3874,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (265.4332,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (281.0241,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (312.2057,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (265.4332,547.0451) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (281.0241,547.0451) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (296.6149,547.0451) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (312.2057,547.0451) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (327.7965,547.0451) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (343.3874,547.0451) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (249.8424,562.636) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (281.0241,562.636) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (296.6149,562.636) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (312.2057,562.636) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (327.7965,562.636) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (343.3874,562.636) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (265.4332,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (281.0241,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (296.6149,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (312.2057,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (327.7965,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (343.3874,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (249.8424,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (265.4332,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (281.0241,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (296.6149,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (312.2057,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (327.7965,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (343.3874,593.8177) circle[radius=5.6127bp];
\path[draw=none,fill=shadeA] (392.497,601.613) --(392.497,492.4772) --(501.6328,492.4772) --(501.6328,601.613) --(392.497,601.613);
\path[draw=shadeB,fill=none,line width=0.4981bp] (408.0878,601.613) --(408.0878,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (423.6787,601.613) --(423.6787,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (439.2695,601.613) --(439.2695,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (454.8603,601.613) --(454.8603,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (470.4512,601.613) --(470.4512,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (486.042,601.613) --(486.042,492.4772);
\path[draw=shadeB,fill=none,line width=0.4981bp] (392.497,586.0222) --(501.6328,586.0222);
\path[draw=shadeB,fill=none,line width=0.4981bp] (392.497,570.4314) --(501.6328,570.4314);
\path[draw=shadeB,fill=none,line width=0.4981bp] (392.497,554.8406) --(501.6328,554.8406);
\path[draw=shadeB,fill=none,line width=0.4981bp] (392.497,539.2498) --(501.6328,539.2498);
\path[draw=shadeB,fill=none,line width=0.4981bp] (392.497,523.6589) --(501.6328,523.6589);
\path[draw=shadeB,fill=none,line width=0.4981bp] (392.497,508.0681) --(501.6328,508.0681);
\path[draw=shadeC,fill=none,line width=1.0959bp] (392.497,601.613) --(392.497,492.4772) --(501.6328,492.4772) --(501.6328,601.613) --(392.497,601.613);
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (400.2924,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (415.8832,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (431.4741,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (447.0649,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (462.6557,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (478.2466,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (493.8374,500.2727) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (400.2924,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (415.8832,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (431.4741,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (447.0649,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (462.6557,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (478.2466,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (493.8374,515.8635) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (400.2924,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (415.8832,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (431.4741,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (447.0649,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (462.6557,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (478.2466,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (493.8374,531.4543) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (400.2924,547.0451) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (415.8832,547.0451) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (431.4741,547.0451) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (447.0649,547.0451) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (462.6557,547.0451) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (478.2466,547.0451) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (493.8374,547.0451) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (400.2924,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (415.8832,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (431.4741,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (447.0649,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (462.6557,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (478.2466,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (493.8374,578.2268) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (400.2924,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (415.8832,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (431.4741,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (447.0649,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (462.6557,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (478.2466,593.8177) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (493.8374,593.8177) circle[radius=5.6127bp];
\end{tikzpicture}}
\piece{72}{79.359}{\styleF}{4}
\justified{89.2154}{79.359}{52.9949}{\styleF}{Claim 1:}
\justified{149.3834}{79.359}{225.5654}{\styleF}{every wall is a near wall or a far wall}
\justified{72}{110.675}{118.2219}{\styleH}{Near walls and far walls.}
\justified{196.71}{110.675}{111.8946}{\styleG}{A wall of Red is called a}
\justified{312.027}{110.675}{44.0182}{\styleH}{near wall}
\justified{359.469}{110.675}{180.5345}{\styleG}{if Red has a wall in every row behind it,}
\justified{72}{124.224}{113.7383}{\styleG}{all the way back to row 1.}
\justified{191.4765}{124.224}{108.8618}{\styleG}{A wall of Red is called a}
\justified{303.253}{124.224}{36.24}{\styleH}{far wall}
\justified{342.406}{124.224}{183.7308}{\styleG}{if Red has a wall in every row ahead of it,}
\piece{529.0932}{124.224}{\styleG}{all}
\justified{72}{137.773}{65.4655}{\styleG}{the way to row}
\piece{140.425}{137.773}{\styleI}{n}
\piece{145.88}{137.773}{\styleG}{.}
\justified{154.4109}{137.773}{150.0873}{\styleG}{A red wall in row 1 is a near wall,}
\justified{307.5092}{137.773}{122.7055}{\styleG}{because no row is behind it.}
\justified{436.0292}{137.773}{77.5091}{\styleG}{A red wall in row}
\piece{516.5}{137.773}{\styleI}{n}
\justified{524.918}{137.773}{15.0873}{\styleG}{is a}
\justified{72}{151.322}{36.3164}{\styleG}{far wall,}
\justified{111.2728}{151.322}{130.2111}{\styleG}{because no row is ahead of it.}
\justified{247.2111}{151.322}{292.7889}{\styleG}{A wall of Blue is called a near wall if Blue has a wall in every row}
\justified{72}{164.871}{41.0073}{\styleG}{behind it,}
\justified{115.5819}{164.871}{100.7019}{\styleG}{all the way back to row}
\piece{218.806}{164.871}{\styleI}{n}
\piece{224.26}{164.871}{\styleG}{.}
\justified{232.2346}{164.871}{307.767}{\styleG}{A wall of Blue is called a far wall if Blue has a wall in every row ahead}
\justified{72}{178.42}{112.6365}{\styleG}{of it, all the way to row 1.}
\justified{72}{198.4451}{36.9709}{\styleH}{Claim 1}
\justified{112.004}{198.4451}{29.4}{\styleG}{is that,}
\justified{144.5132}{198.4451}{265.1783}{\styleG}{in every reachable position in which neither player has won,}
\justified{412.8005}{198.4451}{127.1999}{\styleG}{every wall is a near wall or a}
\justified{72}{211.9951}{36.1309}{\styleG}{far wall.}
\justified{72}{232.019}{120.0001}{\styleH}{No wall in the middle row.}
\justified{197.067}{232.019}{54.3491}{\styleG}{A player has}
\piece{253.753}{232.019}{\styleI}{kn}
\piece{266.572}{232.019}{\styleG}{checkers,}
\justified{309.7611}{232.019}{96.0219}{\styleG}{which is enough to fill}
\piece{408.114}{232.019}{\styleI}{k}
\justified{415.479}{232.019}{79.7455}{\styleG}{rows and no more.}
\justified{500.2863}{232.019}{39.709}{\styleG}{A wall in}
\justified{72}{245.569}{468.0002}{\styleG}{the middle row could not be a far wall, because the player does not have enough checkers to fill the middle}
\justified{72}{259.118}{48.9382}{\styleG}{row and all}
\piece{123.726}{259.118}{\styleI}{k}
\justified{131.546}{259.118}{72.6328}{\styleG}{rows ahead of it.}
\justified{209.7206}{259.118}{330.2836}{\styleG}{A wall in the middle row could not be a near wall either, because the player}
\justified{72}{272.6671}{270.2401}{\styleG}{does not have enough checkers to fill the middle row and all}
\piece{345.727}{272.6671}{\styleI}{k}
\justified{354.24}{272.6671}{66.3928}{\styleG}{rows behind it.}
\justified{427.2219}{272.6671}{112.7782}{\styleG}{A wall in the middle row}
\justified{72}{286.2161}{188.9566}{\styleG}{would be neither a near wall nor a far wall.}
\justified{266.673}{286.2161}{163.6473}{\styleG}{One thing that Claim 1 means is that,}
\justified{433.2657}{286.2161}{106.7346}{\styleG}{as long as neither player}
\justified{72}{299.7651}{165.4583}{\styleG}{has won, no wall is in the middle row.}
\justified{72}{319.7901}{133.6365}{\styleG}{Claim 1 means more than that.}
\justified{211.0256}{319.7901}{37.4618}{\styleG}{On the 7}
\piece{249.942}{319.7901}{\styleK}{\char2{}}
\justified{259.879}{319.7901}{280.1237}{\styleG}{7 board, for example, a red wall in row 3 could not be a far wall,}
\justified{72}{333.3401}{288.0439}{\styleG}{because Red does not have enough checkers to fill the rows 3 to 7.}
\justified{365.433}{333.3401}{174.5674}{\styleG}{A red wall in row 3 could be a near wall}
\justified{72}{346.8891}{194.1601}{\styleG}{only if Red also had walls in rows 1 and 2.}
\justified{272.8474}{346.8891}{89.7273}{\styleG}{Claim 1 means that,}
\justified{366.3274}{346.8891}{152.3456}{\styleG}{as long as neither player has won,}
\piece{522.4258}{346.8891}{\styleG}{Red}
\justified{72}{360.4381}{243.0111}{\styleG}{never has a wall in row 3 without walls in rows 1 and 2.}
\justified{72}{380.4631}{223.9529}{\styleG}{A player can have several walls at the same time.}
\justified{303.0438}{380.4631}{44.9454}{\styleG}{Take Red.}
\justified{355.0693}{380.4631}{184.9308}{\styleG}{Red's near walls are at the bottom of the}
\piece{72}{394.0121}{\styleG}{board,}
\justified{102.8291}{394.0121}{146.6728}{\styleG}{one immediately above the other,}
\justified{252.7529}{394.0121}{75.5455}{\styleG}{starting in row 1.}
\justified{334.3965}{394.0121}{186.5891}{\styleG}{Red's far walls are at the top of the board,}
\piece{524.2475}{394.0121}{\styleG}{one}
\justified{72}{407.5611}{128.0728}{\styleG}{immediately below the other,}
\justified{203.171}{407.5611}{63.971}{\styleG}{starting in row}
\piece{270.173}{407.5611}{\styleI}{n}
\piece{275.628}{407.5611}{\styleG}{.}
\justified{284.268}{407.5611}{109.4727}{\styleG}{Red can have near walls,}
\justified{396.8498}{407.5611}{40.6799}{\styleG}{far walls,}
\justified{440.6388}{407.5611}{48.7964}{\styleG}{both kinds,}
\justified{492.5334}{407.5611}{47.4655}{\styleG}{or no wall.}
\justified{72}{421.1101}{109.6801}{\styleG}{The same is true of Blue.}
\justified{72}{441.1351}{166.7237}{\styleG}{Figure 4 shows three positions on the 7}
\piece{239.681}{441.1351}{\styleK}{\char2{}}
\justified{249.116}{441.1351}{35.1491}{\styleG}{7 board.}
\justified{289.1197}{441.1351}{250.8765}{\styleG}{The positions of Figure 4(a) and Figure 4(b) are reachable.}
\justified{72}{454.6851}{197.1711}{\styleG}{The position of Figure 4(c) is not reachable.}
\justified{275.7165}{454.6851}{176.6509}{\styleG}{Neither player has won in that position,}
\justified{456.0111}{454.6851}{83.9891}{\styleG}{and the red wall in}
\justified{72}{468.2341}{28.8109}{\styleG}{row 4,}
\justified{105.0437}{468.2341}{70.2219}{\styleG}{the middle row,}
\justified{179.5092}{468.2341}{164.149}{\styleG}{is neither a near wall nor a far wall.}
\justified{350.9237}{468.2341}{189.0763}{\styleG}{Claim 1 means that such a position is not}
\piece{72}{481.7831}{\styleG}{reachable.}
\piece{97.845}{609.184}{\styleO}{a}
\piece{113.24}{609.184}{\styleO}{b}
\piece{129.026}{609.184}{\styleO}{c}
\piece{144.421}{609.184}{\styleO}{d}
\piece{160.207}{609.184}{\styleO}{e}
\piece{176.185}{609.184}{\styleO}{f}
\piece{191.193}{609.184}{\styleO}{g}
\piece{84.723}{596.181}{\styleO}{1}
\piece{84.723}{580.5911}{\styleO}{2}
\piece{84.723}{564.965}{\styleO}{3}
\piece{84.723}{549.4091}{\styleO}{4}
\piece{84.723}{533.7841}{\styleO}{5}
\piece{84.723}{518.1931}{\styleO}{6}
\piece{84.723}{502.509}{\styleO}{7}
\piece{204.916}{595.515}{\styleT}{near}
\piece{204.916}{579.925}{\styleT}{near}
\piece{204.916}{564.334}{\styleT}{near}
\piece{204.916}{533.153}{\styleU}{near}
\piece{204.916}{517.562}{\styleU}{near}
\piece{204.916}{501.971}{\styleU}{near}
\piece{140.636}{622.5341}{\styleE}{(a)}
\piece{248.294}{609.184}{\styleO}{a}
\piece{263.69}{609.184}{\styleO}{b}
\piece{279.476}{609.184}{\styleO}{c}
\piece{294.871}{609.184}{\styleO}{d}
\piece{310.657}{609.184}{\styleO}{e}
\piece{326.634}{609.184}{\styleO}{f}
\piece{341.643}{609.184}{\styleO}{g}
\piece{235.173}{596.181}{\styleO}{1}
\piece{235.173}{580.5911}{\styleO}{2}
\piece{235.173}{564.965}{\styleO}{3}
\piece{235.173}{549.4091}{\styleO}{4}
\piece{235.173}{533.7841}{\styleO}{5}
\piece{235.173}{518.1931}{\styleO}{6}
\piece{235.173}{502.509}{\styleO}{7}
\piece{355.366}{595.515}{\styleT}{near}
\piece{355.366}{518.3931}{\styleT}{far}
\piece{355.366}{502.802}{\styleT}{far}
\piece{290.806}{622.5341}{\styleE}{(b)}
\piece{398.744}{609.184}{\styleO}{a}
\piece{414.139}{609.184}{\styleO}{b}
\piece{429.925}{609.184}{\styleO}{c}
\piece{445.32}{609.184}{\styleO}{d}
\piece{461.106}{609.184}{\styleO}{e}
\piece{477.084}{609.184}{\styleO}{f}
\piece{492.092}{609.184}{\styleO}{g}
\piece{385.622}{596.181}{\styleO}{1}
\piece{385.622}{580.5911}{\styleO}{2}
\piece{385.622}{564.965}{\styleO}{3}
\piece{385.622}{549.4091}{\styleO}{4}
\piece{385.622}{533.7841}{\styleO}{5}
\piece{385.622}{518.1931}{\styleO}{6}
\piece{385.622}{502.509}{\styleO}{7}
\piece{505.815}{595.515}{\styleT}{near}
\piece{505.815}{579.925}{\styleT}{near}
\piece{505.815}{549.574}{\styleT}{neither}
\piece{505.815}{533.153}{\styleU}{near}
\piece{505.815}{517.562}{\styleU}{near}
\piece{505.815}{501.971}{\styleU}{near}
\piece{441.535}{622.5341}{\styleE}{(c)}
\justified{72}{634.809}{37.6985}{\styleD}{Figure 4.}
\justified{114.366}{634.809}{56.0994}{\styleE}{Walls on the 7}
\piece{171.564}{634.809}{\styleR}{\char2{}}
\justified{180.401}{634.809}{32.3386}{\styleE}{7 board.}
\justified{217.4021}{634.809}{189.9669}{\styleE}{The word beside a wall is ``near'' for a near wall,}
\justified{409.6105}{634.809}{75.0681}{\styleE}{``far'' for a far wall,}
\justified{486.9202}{634.809}{53.0808}{\styleE}{and ``neither''}
\justified{72}{646.764}{199.0727}{\styleE}{for a wall that is neither a near wall nor a far wall.}
\justified{72}{661.21}{98.5101}{\styleE}{(a) The starting position.}
\justified{175.4914}{661.21}{153.4939}{\styleE}{Red has near walls in rows 1, 2, and 3.}
\justified{333.9666}{661.21}{156.2634}{\styleE}{Blue has near walls in rows 5, 6, and 7.}
\justified{72}{675.656}{215.0327}{\styleE}{(b) A reachable position in which Red has three walls.}
\justified{291.8746}{675.656}{134.3156}{\styleE}{Red's wall in row 1 is a near wall.}
\justified{431.032}{675.656}{108.9709}{\styleE}{Red's walls in rows 6 and 7}
\justified{72}{687.611}{51.5265}{\styleE}{are far walls.}
\justified{128.5078}{687.611}{69.0807}{\styleE}{Blue has no wall.}
\justified{72}{702.057}{141.459}{\styleE}{(c) A position that is not reachable.}
\justified{218.7392}{702.057}{160.607}{\styleE}{The red wall in row 4 is not a near wall,}
\justified{382.0759}{702.057}{137.1551}{\styleE}{because Red has no wall in row 3.}
\piece{524.5112}{702.057}{\styleE}{The}
\justified{72}{714.012}{272.7461}{\styleE}{red wall in row 4 is not a far wall, because Red has no wall in row 5.}
\piece{303.273}{749.888}{\styleG}{5}
% Navigation
\put(72,-485.08){\hypertarget{reffigure.caption.5}{}}
\put(72,-180.782){\hypertarget{refsection*.4}{}}
\put(72,-68.4){\hypertarget{refsection.4}{}}
\put(71.004,-444.493){\hyperlink{reffigure.caption.5}{\phantom{\rule{38.056bp}{11.75bp}}}}
\put(359.952,-444.493){\hyperlink{reffigure.caption.5}{\phantom{\rule{50.165bp}{11.75bp}}}}
\put(428.129,-444.493){\hyperlink{reffigure.caption.5}{\phantom{\rule{50.776bp}{11.75bp}}}}
\put(142.576,-458.043){\hyperlink{reffigure.caption.5}{\phantom{\rule{51.493bp}{11.751bp}}}}
\put(72,0){\pdfbookmark[1]{Claim 1:  every wall is a near wall or a far wall}{toc3}}
\end{picture}\par

% Page 6
\newpage
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=none,fill=shadeA] (91.598,440.534) --(91.598,331.3982) --(200.7338,331.3982) --(200.7338,440.534) --(91.598,440.534);
\path[draw=shadeB,fill=none,line width=0.4981bp] (107.1888,440.534) --(107.1888,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (122.7797,440.534) --(122.7797,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (138.3705,440.534) --(138.3705,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (153.9613,440.534) --(153.9613,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (169.5522,440.534) --(169.5522,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (185.143,440.534) --(185.143,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (91.598,424.9432) --(200.7338,424.9432);
\path[draw=shadeB,fill=none,line width=0.4981bp] (91.598,409.3523) --(200.7338,409.3523);
\path[draw=shadeB,fill=none,line width=0.4981bp] (91.598,393.7615) --(200.7338,393.7615);
\path[draw=shadeB,fill=none,line width=0.4981bp] (91.598,378.1707) --(200.7338,378.1707);
\path[draw=shadeB,fill=none,line width=0.4981bp] (91.598,362.5798) --(200.7338,362.5798);
\path[draw=shadeB,fill=none,line width=0.4981bp] (91.598,346.989) --(200.7338,346.989);
\path[draw=shadeC,fill=none,line width=1.0959bp] (91.598,440.534) --(91.598,331.3982) --(200.7338,331.3982) --(200.7338,440.534) --(91.598,440.534);
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (99.3934,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (114.9842,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (130.5751,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (146.1659,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (161.7567,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (177.3475,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (192.9384,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (99.3934,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (114.9842,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (130.5751,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (146.1659,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (161.7567,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (177.3475,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (192.9384,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (99.3934,370.3753) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (114.9842,370.3753) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (130.5751,370.3753) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (146.1659,370.3753) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (161.7567,370.3753) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (177.3475,370.3753) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (192.9384,370.3753) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (99.3934,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (114.9842,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (130.5751,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (146.1659,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (161.7567,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (177.3475,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (192.9384,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (99.3934,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (114.9842,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (130.5751,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (146.1659,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (161.7567,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (177.3475,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (192.9384,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (99.3934,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (114.9842,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (130.5751,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (146.1659,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (161.7567,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (177.3475,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (192.9384,432.7386) circle[radius=5.6127bp];
\path[draw=shadeI,fill=none,line width=1.6438bp] (141.6447,397.0357) --(132.1679,387.559);
\path[draw=shadeI,fill=shadeI,line width=0.6134bp] (130.5723,385.9633) --(131.5719,389.2969) --(132.0146,387.4057) --(133.9058,386.963) --(130.5723,385.9633);
\path[draw=none,fill=shadeA] (242.047,440.534) --(242.047,331.3982) --(351.1828,331.3982) --(351.1828,440.534) --(242.047,440.534);
\path[draw=shadeB,fill=none,line width=0.4981bp] (257.6378,440.534) --(257.6378,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (273.2287,440.534) --(273.2287,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (288.8195,440.534) --(288.8195,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (304.4103,440.534) --(304.4103,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (320.0012,440.534) --(320.0012,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (335.592,440.534) --(335.592,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (242.047,424.9432) --(351.1828,424.9432);
\path[draw=shadeB,fill=none,line width=0.4981bp] (242.047,409.3523) --(351.1828,409.3523);
\path[draw=shadeB,fill=none,line width=0.4981bp] (242.047,393.7615) --(351.1828,393.7615);
\path[draw=shadeB,fill=none,line width=0.4981bp] (242.047,378.1707) --(351.1828,378.1707);
\path[draw=shadeB,fill=none,line width=0.4981bp] (242.047,362.5798) --(351.1828,362.5798);
\path[draw=shadeB,fill=none,line width=0.4981bp] (242.047,346.989) --(351.1828,346.989);
\path[draw=shadeC,fill=none,line width=1.0959bp] (242.047,440.534) --(242.047,331.3982) --(351.1828,331.3982) --(351.1828,440.534) --(242.047,440.534);
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (265.4332,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (281.0241,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (296.6149,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (312.2057,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (327.7965,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (343.3874,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (249.8424,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (281.0241,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (296.6149,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (312.2057,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (327.7965,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (343.3874,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (265.4332,370.3753) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (281.0241,370.3753) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (296.6149,370.3753) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (312.2057,370.3753) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (265.4332,385.9661) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (281.0241,385.9661) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (296.6149,385.9661) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (312.2057,385.9661) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (327.7965,385.9661) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (343.3874,385.9661) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (249.8424,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (265.4332,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (281.0241,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (296.6149,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (312.2057,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (327.7965,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (249.8424,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (265.4332,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (281.0241,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (296.6149,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (312.2057,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (327.7965,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (343.3874,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (249.8424,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (265.4332,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (281.0241,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (296.6149,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (312.2057,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (327.7965,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (343.3874,432.7386) circle[radius=5.6127bp];
\path[draw=shadeI,fill=none,line width=1.6438bp] (249.8424,348.3922) --(249.8424,341.4371);
\path[draw=shadeI,fill=shadeI,line width=0.8675bp] (249.8424,339.1805) --(248.1921,342.2445) --(249.8424,341.2202) --(251.4927,342.2445) --(249.8424,339.1805);
\path[draw=none,fill=shadeA] (392.497,440.534) --(392.497,331.3982) --(501.6328,331.3982) --(501.6328,440.534) --(392.497,440.534);
\path[draw=shadeB,fill=none,line width=0.4981bp] (408.0878,440.534) --(408.0878,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (423.6787,440.534) --(423.6787,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (439.2695,440.534) --(439.2695,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (454.8603,440.534) --(454.8603,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (470.4512,440.534) --(470.4512,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (486.042,440.534) --(486.042,331.3982);
\path[draw=shadeB,fill=none,line width=0.4981bp] (392.497,424.9432) --(501.6328,424.9432);
\path[draw=shadeB,fill=none,line width=0.4981bp] (392.497,409.3523) --(501.6328,409.3523);
\path[draw=shadeB,fill=none,line width=0.4981bp] (392.497,393.7615) --(501.6328,393.7615);
\path[draw=shadeB,fill=none,line width=0.4981bp] (392.497,378.1707) --(501.6328,378.1707);
\path[draw=shadeB,fill=none,line width=0.4981bp] (392.497,362.5798) --(501.6328,362.5798);
\path[draw=shadeB,fill=none,line width=0.4981bp] (392.497,346.989) --(501.6328,346.989);
\path[draw=shadeC,fill=none,line width=1.0959bp] (392.497,440.534) --(392.497,331.3982) --(501.6328,331.3982) --(501.6328,440.534) --(392.497,440.534);
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (400.2924,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (415.8832,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (431.4741,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (447.0649,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (462.6557,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (478.2466,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (493.8374,339.1936) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (415.8832,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (431.4741,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (447.0649,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (462.6557,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (478.2466,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (493.8374,354.7845) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (415.8832,370.3753) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (431.4741,370.3753) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (462.6557,370.3753) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (400.2924,385.9661) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (415.8832,385.9661) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (431.4741,385.9661) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (447.0649,385.9661) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (462.6557,385.9661) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (478.2466,385.9661) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (493.8374,385.9661) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (400.2924,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (431.4741,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (447.0649,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (462.6557,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (478.2466,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (493.8374,401.5569) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (415.8832,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (431.4741,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (447.0649,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (462.6557,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (478.2466,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (493.8374,417.1478) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (400.2924,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (415.8832,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (431.4741,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (447.0649,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (462.6557,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (478.2466,432.7386) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (493.8374,432.7386) circle[radius=5.6127bp];
\path[draw=shadeI,fill=none,line width=1.6438bp] (400.2924,379.5738) --(400.2924,357.028);
\path[draw=shadeI,fill=shadeI,line width=0.8675bp] (400.2924,354.7713) --(398.6421,357.8353) --(400.2924,356.8111) --(401.9427,357.8353) --(400.2924,354.7713);
\end{tikzpicture}}
\justified{72}{79.359}{81.0764}{\styleH}{Proof of Claim 1.}
\justified{159.172}{79.359}{160.931}{\styleG}{The proof is written for Red's walls.}
\justified{326.2011}{79.359}{190.7347}{\styleG}{The reasoning for Blue's walls is the same.}
\piece{523.0341}{79.359}{\styleG}{The}
\justified{72}{92.908}{187.9856}{\styleG}{proof follows Red's walls through a game,}
\justified{263.2692}{92.908}{132.011}{\styleG}{from the start of the game on,}
\justified{398.5638}{92.908}{141.4365}{\styleG}{for as long as neither player has}
\piece{72}{106.457}{\styleG}{won.}
\justified{72}{126.032}{110.2474}{\styleI}{How Red's walls change.}
\justified{187.816}{126.032}{338.7386}{\styleG}{A move by Blue moves no red checker, and a skipped turn moves no checker.}
\piece{532.1291}{126.032}{\styleG}{A}
\justified{72}{139.582}{337.9419}{\styleG}{sideways move by Red takes no checker out of a wall and completes no wall.}
\justified{415.6038}{139.582}{124.3964}{\styleG}{The checker stays in its row.}
\justified{72}{153.131}{76.3419}{\styleG}{Before the move,}
\justified{151.8437}{153.131}{222.3383}{\styleG}{the square where the checker lands is unoccupied,}
\justified{377.6729}{153.131}{116.2473}{\styleG}{and no wall is in that row.}
\justified{500.302}{153.131}{39.6982}{\styleG}{After the}
\justified{72}{166.6801}{343.8656}{\styleG}{move, the square that the checker left is unoccupied, and no wall is in that row.}
\justified{72}{186.2551}{231.3165}{\styleG}{Only a forward move by Red can change Red's walls,}
\justified{305.7492}{186.2551}{178.091}{\styleG}{and it can change them in two ways only:}
\justified{488.9348}{186.2551}{51.0655}{\styleG}{1) the move}
\justified{72}{199.8051}{141.5456}{\styleG}{can take a checker out of a wall,}
\justified{216.5129}{199.8051}{163.8872}{\styleG}{and 2) the move can complete a wall.}
\justified{386.1383}{199.8051}{153.8618}{\styleG}{After a checker has moved out of a}
\justified{72}{213.3541}{285.5129}{\styleG}{wall, that wall is gone, because its row has an unoccupied square.}
\justified{72}{232.9291}{102.1855}{\styleI}{Two kinds of red walls.}
\justified{180.345}{232.9291}{69.1091}{\styleG}{Take any game.}
\justified{255.6069}{232.9291}{284.3893}{\styleG}{Take any position of that game in which neither player has won,}
\justified{72}{246.4781}{166.7565}{\styleG}{and take any red wall in that position.}
\justified{244.8329}{246.4781}{141.7746}{\styleG}{The wall is of one of two kinds:}
\justified{392.6838}{246.4781}{147.3164}{\styleG}{1) the wall has been on the board}
\justified{72}{260.0271}{406.3092}{\styleG}{ever since the start of the game, or 2) a move by Red has completed the wall during the game.}
\justified{483.622}{260.0271}{56.3782}{\styleG}{In this proof,}
\justified{72}{273.5771}{149.2038}{\styleG}{a wall of the first kind is called an}
\justified{224.109}{273.5771}{58.68}{\styleH}{original wall}
\piece{282.784}{273.5771}{\styleG}{,}
\justified{288.4676}{273.5771}{175.7236}{\styleG}{and a wall of the second kind is called a}
\justified{467.1}{273.5771}{70.1781}{\styleH}{completed wall}
\piece{537.2729}{273.5771}{\styleG}{.}
\justified{71.9999}{287.1261}{430.0363}{\styleG}{The proof shows that every original wall is a near wall, and that every completed wall is a far wall.}
\justified{71.9999}{306.7011}{264.502}{\styleG}{Figure 5 shows three moves by Red from one game on the 7}
\piece{338.0889}{306.7011}{\styleK}{\char2{}}
\justified{348.1469}{306.7011}{35.9346}{\styleG}{7 board.}
\justified{389.7979}{306.7011}{150.2072}{\styleG}{The first move takes a checker out}
\justified{71.9999}{320.2501}{82.9092}{\styleG}{of an original wall.}
\justified{160.3637}{320.2501}{163.0691}{\styleG}{The other two moves complete walls.}
\piece{97.845}{448.106}{\styleO}{a}
\piece{113.24}{448.106}{\styleO}{b}
\piece{129.026}{448.106}{\styleO}{c}
\piece{144.421}{448.106}{\styleO}{d}
\piece{160.207}{448.106}{\styleO}{e}
\piece{176.185}{448.106}{\styleO}{f}
\piece{191.193}{448.106}{\styleO}{g}
\piece{84.723}{435.103}{\styleO}{1}
\piece{84.723}{419.512}{\styleO}{2}
\piece{84.723}{403.887}{\styleO}{3}
\piece{84.723}{388.331}{\styleO}{4}
\piece{84.723}{372.706}{\styleO}{5}
\piece{84.723}{357.115}{\styleO}{6}
\piece{84.723}{341.43}{\styleO}{7}
\piece{204.916}{434.437}{\styleT}{near}
\piece{204.916}{418.846}{\styleT}{near}
\piece{204.916}{403.256}{\styleT}{near}
\piece{204.916}{372.074}{\styleU}{near}
\piece{204.916}{356.484}{\styleU}{near}
\piece{204.916}{340.893}{\styleU}{near}
\piece{140.636}{461.456}{\styleE}{(a)}
\piece{248.294}{448.106}{\styleO}{a}
\piece{263.69}{448.106}{\styleO}{b}
\piece{279.476}{448.106}{\styleO}{c}
\piece{294.871}{448.106}{\styleO}{d}
\piece{310.657}{448.106}{\styleO}{e}
\piece{326.634}{448.106}{\styleO}{f}
\piece{341.643}{448.106}{\styleO}{g}
\piece{235.173}{435.103}{\styleO}{1}
\piece{235.173}{419.512}{\styleO}{2}
\piece{235.173}{403.887}{\styleO}{3}
\piece{235.173}{388.331}{\styleO}{4}
\piece{235.173}{372.706}{\styleO}{5}
\piece{235.173}{357.115}{\styleO}{6}
\piece{235.173}{341.43}{\styleO}{7}
\piece{355.366}{434.437}{\styleT}{near}
\piece{290.806}{461.456}{\styleE}{(b)}
\piece{398.744}{448.106}{\styleO}{a}
\piece{414.139}{448.106}{\styleO}{b}
\piece{429.925}{448.106}{\styleO}{c}
\piece{445.32}{448.106}{\styleO}{d}
\piece{461.106}{448.106}{\styleO}{e}
\piece{477.084}{448.106}{\styleO}{f}
\piece{492.092}{448.106}{\styleO}{g}
\piece{385.622}{435.103}{\styleO}{1}
\piece{385.622}{419.512}{\styleO}{2}
\piece{385.622}{403.887}{\styleO}{3}
\piece{385.622}{388.331}{\styleO}{4}
\piece{385.622}{372.706}{\styleO}{5}
\piece{385.622}{357.115}{\styleO}{6}
\piece{385.622}{341.43}{\styleO}{7}
\piece{505.815}{434.437}{\styleT}{near}
\piece{505.815}{341.724}{\styleT}{far}
\piece{441.535}{461.456}{\styleE}{(c)}
\justified{72}{473.731}{38.0472}{\styleD}{Figure 5.}
\justified{115.097}{473.731}{180.1636}{\styleE}{Three moves by Red from one game on the 7}
\piece{296.661}{473.731}{\styleR}{\char2{}}
\justified{305.802}{473.731}{32.6873}{\styleE}{7 board.}
\justified{343.5403}{473.731}{106.4404}{\styleE}{Each arrow shows a move.}
\justified{455.0317}{473.731}{84.971}{\styleE}{The words beside the}
\justified{72}{485.686}{162.3107}{\styleE}{rows describe the walls before the move.}
\justified{72}{500.132}{239.1123}{\styleE}{(a) The starting position and Red's first move of the game,}
\justified{314.4398}{500.132}{58.4705}{\styleE}{from d3 to c4.}
\justified{378.9078}{500.132}{69.9374}{\styleE}{Before the move,}
\justified{452.1827}{500.132}{87.8203}{\styleE}{Red has near walls in}
\justified{72}{512.087}{40.3186}{\styleE}{rows 1, 2,}
\justified{115.5963}{512.087}{24.9862}{\styleE}{and 3.}
\justified{146.5202}{512.087}{106.1316}{\styleE}{The checker leaves row 3.}
\justified{258.5895}{512.087}{63.7706}{\styleE}{After the move,}
\justified{325.6477}{512.087}{105.5736}{\styleE}{Red has no wall in row 3,}
\justified{434.509}{512.087}{105.4939}{\styleE}{and Red's walls in rows 1}
\justified{72}{524.042}{82.0619}{\styleE}{and 2 are near walls.}
\justified{72}{538.488}{252.6615}{\styleE}{(b) A later position of the game and Red's move from a6 to a7.}
\justified{329.9018}{538.488}{148.363}{\styleE}{The move completes a wall in row 7,}
\justified{480.9747}{538.488}{59.0285}{\styleE}{which is Red's}
\justified{72}{550.443}{30.5354}{\styleE}{far row.}
\justified{107.5167}{550.443}{180.5921}{\styleE}{Exception 2 of the wall rule allows the move.}
\justified{293.09}{550.443}{213.0302}{\styleE}{After the move, the wall in row 7 is a far wall of Red.}
\justified{72}{564.889}{273.8817}{\styleE}{(c) A still later position of the game and Red's move from a4 to a6.}
\justified{351.5704}{564.889}{150.4352}{\styleE}{The move completes a wall in row 6.}
\justified{507.7042}{564.889}{32.2988}{\styleE}{Red has}
\justified{72}{576.844}{117.1801}{\styleE}{a wall in the next row ahead,}
\justified{192.2585}{576.844}{25.6836}{\styleE}{row 7,}
\justified{221.0305}{576.844}{199.9392}{\styleE}{and exception 3 of the wall rule allows the move.}
\justified{426.6683}{576.844}{63.4518}{\styleE}{After the move,}
\justified{493.2085}{576.844}{46.7943}{\styleE}{the walls in}
\justified{72}{588.799}{134.2859}{\styleE}{rows 6 and 7 are far walls of Red.}
\justified{211.2672}{588.799}{229.0999}{\styleE}{The position after the move is the position of Figure 4(b).}
\justified{72}{619.129}{66.6546}{\styleI}{Original walls.}
\justified{144.967}{619.129}{108.251}{\styleG}{At the start of the game,}
\justified{256.6653}{619.129}{174.4255}{\styleG}{Red has a wall in each of the rows 1 to}
\piece{434.394}{619.129}{\styleI}{k}
\piece{439.423}{619.129}{\styleG}{,}
\justified{445.5975}{619.129}{94.4073}{\styleG}{and Red has no other}
\piece{72}{632.679}{\styleG}{wall.}
\justified{99.2728}{632.679}{47.2255}{\styleG}{Only these}
\piece{149.504}{632.679}{\styleI}{k}
\justified{157.533}{632.679}{119.9455}{\styleG}{walls can be original walls.}
\justified{283.3367}{632.679}{256.669}{\styleG}{Each of them is an original wall until a checker moves out}
\justified{72}{646.228}{20.6073}{\styleG}{of it.}
\justified{98.0618}{646.228}{175.342}{\styleG}{From then on, that original wall is gone.}
\justified{72}{665.803}{468.0001}{\styleG}{A checker cannot make a forward move if every square of the next row ahead of the checker is occupied,}
\justified{72}{679.3519}{320.2693}{\styleG}{because the first square on the path of every forward move is in that row.}
\justified{398.1166}{679.3519}{112.3201}{\styleG}{Take two of the rows 1 to}
\piece{513.433}{679.3519}{\styleI}{k}
\justified{518.462}{679.3519}{21.5345}{\styleG}{, one}
\justified{72}{692.902}{132.5564}{\styleG}{immediately behind the other.}
\justified{211.1456}{692.902}{260.2692}{\styleG}{The row ahead stays filled until a checker moves out of it.}
\justified{478.0039}{692.902}{47.4218}{\styleG}{Until then,}
\piece{529.0912}{692.902}{\styleG}{no}
\justified{72}{706.4509}{231.2729}{\styleG}{checker in the row behind can make a forward move.}
\justified{308.7603}{706.4509}{231.2401}{\styleG}{The row behind cannot lose a checker before the row}
\justified{72}{719.9999}{107.4328}{\styleG}{ahead has lost a checker.}
\piece{303.273}{749.8879}{\styleG}{6}
% Navigation
\put(72,-324.002){\hypertarget{reffigure.caption.6}{}}
\put(71.004,-310.059){\hyperlink{reffigure.caption.6}{\phantom{\rule{38.838bp}{11.75bp}}}}
\put(391.778,-593.382){\hyperlink{reffigure.caption.5}{\phantom{\rule{47.093bp}{12.333bp}}}}
\end{picture}\par

% Page 7
\newpage
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=none,fill=shadeA] (157.185,423.321) --(157.185,314.1852) --(266.3208,314.1852) --(266.3208,423.321) --(157.185,423.321);
\path[draw=shadeB,fill=none,line width=0.4981bp] (172.7758,423.321) --(172.7758,314.1852);
\path[draw=shadeB,fill=none,line width=0.4981bp] (188.3667,423.321) --(188.3667,314.1852);
\path[draw=shadeB,fill=none,line width=0.4981bp] (203.9575,423.321) --(203.9575,314.1852);
\path[draw=shadeB,fill=none,line width=0.4981bp] (219.5483,423.321) --(219.5483,314.1852);
\path[draw=shadeB,fill=none,line width=0.4981bp] (235.1391,423.321) --(235.1391,314.1852);
\path[draw=shadeB,fill=none,line width=0.4981bp] (250.73,423.321) --(250.73,314.1852);
\path[draw=shadeB,fill=none,line width=0.4981bp] (157.185,407.7302) --(266.3208,407.7302);
\path[draw=shadeB,fill=none,line width=0.4981bp] (157.185,392.1393) --(266.3208,392.1393);
\path[draw=shadeB,fill=none,line width=0.4981bp] (157.185,376.5485) --(266.3208,376.5485);
\path[draw=shadeB,fill=none,line width=0.4981bp] (157.185,360.9577) --(266.3208,360.9577);
\path[draw=shadeB,fill=none,line width=0.4981bp] (157.185,345.3669) --(266.3208,345.3669);
\path[draw=shadeB,fill=none,line width=0.4981bp] (157.185,329.7761) --(266.3208,329.7761);
\path[draw=shadeC,fill=none,line width=1.0959bp] (157.185,423.321) --(157.185,314.1852) --(266.3208,314.1852) --(266.3208,423.321) --(157.185,423.321);
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (164.9804,321.9806) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (180.5712,321.9806) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (196.1621,321.9806) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (211.7529,321.9806) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (227.3437,321.9806) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (242.9345,321.9806) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (258.5254,321.9806) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (164.9804,337.5715) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (180.5712,337.5715) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (196.1621,337.5715) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (211.7529,337.5715) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (227.3437,337.5715) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (242.9345,337.5715) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (258.5254,337.5715) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (164.9804,353.1623) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (180.5712,353.1623) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (196.1621,353.1623) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (227.3437,353.1623) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (242.9345,353.1623) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (258.5254,353.1623) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (196.1621,368.7531) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (227.3437,368.7531) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (164.9804,384.3439) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (180.5712,384.3439) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (196.1621,384.3439) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (227.3437,384.3439) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (242.9345,384.3439) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (258.5254,384.3439) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (164.9804,399.9348) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (180.5712,399.9348) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (196.1621,399.9348) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (211.7529,399.9348) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (227.3437,399.9348) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (242.9345,399.9348) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (258.5254,399.9348) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (164.9804,415.5256) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (180.5712,415.5256) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (196.1621,415.5256) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (211.7529,415.5256) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (227.3437,415.5256) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (242.9345,415.5256) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (258.5254,415.5256) circle[radius=5.6127bp];
\path[draw=none,fill=shadeC] (211.7529,384.344) circle[radius=2.3385bp];
\path[draw=none,fill=shadeA] (326.91,423.321) --(326.91,314.1852) --(436.0458,314.1852) --(436.0458,423.321) --(326.91,423.321);
\path[draw=shadeB,fill=none,line width=0.4981bp] (342.5008,423.321) --(342.5008,314.1852);
\path[draw=shadeB,fill=none,line width=0.4981bp] (358.0917,423.321) --(358.0917,314.1852);
\path[draw=shadeB,fill=none,line width=0.4981bp] (373.6825,423.321) --(373.6825,314.1852);
\path[draw=shadeB,fill=none,line width=0.4981bp] (389.2733,423.321) --(389.2733,314.1852);
\path[draw=shadeB,fill=none,line width=0.4981bp] (404.8641,423.321) --(404.8641,314.1852);
\path[draw=shadeB,fill=none,line width=0.4981bp] (420.455,423.321) --(420.455,314.1852);
\path[draw=shadeB,fill=none,line width=0.4981bp] (326.91,407.7302) --(436.0458,407.7302);
\path[draw=shadeB,fill=none,line width=0.4981bp] (326.91,392.1393) --(436.0458,392.1393);
\path[draw=shadeB,fill=none,line width=0.4981bp] (326.91,376.5485) --(436.0458,376.5485);
\path[draw=shadeB,fill=none,line width=0.4981bp] (326.91,360.9577) --(436.0458,360.9577);
\path[draw=shadeB,fill=none,line width=0.4981bp] (326.91,345.3669) --(436.0458,345.3669);
\path[draw=shadeB,fill=none,line width=0.4981bp] (326.91,329.7761) --(436.0458,329.7761);
\path[draw=shadeC,fill=none,line width=1.0959bp] (326.91,423.321) --(326.91,314.1852) --(436.0458,314.1852) --(436.0458,423.321) --(326.91,423.321);
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (334.7054,321.9806) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (350.2962,321.9806) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (365.8871,321.9806) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (381.4779,321.9806) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (397.0687,321.9806) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (412.6596,321.9806) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (428.2504,321.9806) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (334.7054,337.5715) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (350.2962,337.5715) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (365.8871,337.5715) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (381.4779,337.5715) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (397.0687,337.5715) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (412.6596,337.5715) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (428.2504,337.5715) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (334.7054,353.1623) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (350.2962,353.1623) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (365.8871,353.1623) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (397.0687,353.1623) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (412.6596,353.1623) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (428.2504,353.1623) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (365.8871,368.7531) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (397.0687,368.7531) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (334.7054,384.3439) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (350.2962,384.3439) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (365.8871,384.3439) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (381.4779,384.3439) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (397.0687,384.3439) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (412.6596,384.3439) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (428.2504,384.3439) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (334.7054,399.9348) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (350.2962,399.9348) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (365.8871,399.9348) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (397.0687,399.9348) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (412.6596,399.9348) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (428.2504,399.9348) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (334.7054,415.5256) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (350.2962,415.5256) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (365.8871,415.5256) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (381.4779,415.5256) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (397.0687,415.5256) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (412.6596,415.5256) circle[radius=5.6127bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (428.2504,415.5256) circle[radius=5.6127bp];
\end{tikzpicture}}
\justified{72}{79.359}{177.9383}{\styleG}{Take an original wall that is not in row 1.}
\justified{255.251}{79.359}{186.0654}{\styleG}{The row of that wall has not lost a checker.}
\justified{446.6292}{79.359}{93.3708}{\styleG}{The row immediately}
\justified{72}{92.908}{199.8546}{\styleG}{behind that wall has not lost a checker either,}
\justified{275.0837}{92.908}{167.9564}{\styleG}{and it still holds its own original wall.}
\justified{449.1056}{92.908}{74.3236}{\styleG}{In the same way,}
\piece{526.6692}{92.908}{\styleG}{the}
\justified{72}{106.457}{212.8037}{\styleG}{next row behind still holds its own original wall,}
\justified{287.8146}{106.457}{45.0001}{\styleG}{and so on,}
\justified{335.8256}{106.457}{113.9782}{\styleG}{all the way back to row 1.}
\justified{455.5965}{106.457}{84.4036}{\styleG}{Every original wall}
\justified{72}{120.006}{60.4801}{\styleG}{is a near wall.}
\justified{72}{140.0311}{201.2838}{\styleG}{Figure 5(a) shows the start of a game on the 7}
\piece{274.855}{140.0311}{\styleK}{\char2{}}
\justified{284.907}{140.0311}{35.9128}{\styleG}{7 board.}
\justified{326.5252}{140.0311}{161.0508}{\styleG}{Red's original walls are in rows 1, 2,}
\justified{490.5106}{140.0311}{26.8255}{\styleG}{and 3.}
\piece{523.0415}{140.0311}{\styleG}{The}
\justified{72}{153.5801}{207.4693}{\styleG}{checkers in row 1 cannot make a forward move,}
\justified{282.0439}{153.5801}{99.24}{\styleG}{because row 2 is filled.}
\justified{386.5421}{153.5801}{153.4583}{\styleG}{The checkers in row 2 cannot make}
\justified{72}{167.1301}{73.2001}{\styleG}{a forward move,}
\justified{149.0837}{167.1301}{103.7019}{\styleG}{because row 3 is filled.}
\justified{259.6256}{167.1301}{233.5419}{\styleG}{Red's first move has to take a checker out of row 3.}
\justified{500.0074}{167.1301}{39.9927}{\styleG}{After the}
\justified{72}{180.6791}{337.6583}{\styleG}{move, Red has no wall in row 3, and Red's original walls are in rows 1 and 2.}
\justified{72}{200.7041}{76.7237}{\styleI}{Completed walls.}
\justified{155.631}{200.7041}{244.1564}{\styleG}{The wall rule decides where Red can complete a wall.}
\justified{406.6928}{200.7041}{85.08}{\styleG}{Under exception 1,}
\justified{495.7002}{200.7041}{44.3017}{\styleG}{a winning}
\justified{72}{214.2531}{468.0001}{\styleG}{move may complete any wall, and the completed wall can be a wall that is neither a near wall nor a far wall.}
\justified{72}{227.8021}{336.7092}{\styleG}{A winning move ends the game, and Claim 1 is not about the position after it.}
\justified{414.0329}{227.8021}{125.9673}{\styleG}{This step is about moves that}
\justified{72}{241.3511}{141.4692}{\styleG}{complete a wall and do not win.}
\justified{219.4037}{241.3511}{320.5966}{\styleG}{The wall rule allows such a move only under exception 2 or exception 3.}
\justified{72}{254.9001}{83.8364}{\styleG}{Under exception 2,}
\justified{158.9892}{254.9001}{125.2583}{\styleG}{the completed wall is in row}
\piece{287.311}{254.9001}{\styleI}{n}
\piece{292.766}{254.9001}{\styleG}{.}
\justified{301.4605}{254.9001}{83.8364}{\styleG}{Under exception 3,}
\justified{388.4496}{254.9001}{151.549}{\styleG}{the completed wall is immediately}
\justified{72}{268.4501}{105.9274}{\styleG}{behind another red wall.}
\justified{72}{288.4751}{225.1091}{\styleG}{Figure 6 shows a move that would complete a wall.}
\justified{302.7382}{288.4751}{237.262}{\styleG}{None of the three exceptions of the wall rule holds for}
\justified{72}{302.0241}{198.9711}{\styleG}{that move, and the wall rule does not allow it.}
\piece{163.432}{430.892}{\styleO}{a}
\piece{178.827}{430.892}{\styleO}{b}
\piece{194.613}{430.892}{\styleO}{c}
\piece{210.008}{430.892}{\styleO}{d}
\piece{225.794}{430.892}{\styleO}{e}
\piece{241.772}{430.892}{\styleO}{f}
\piece{256.78}{430.892}{\styleO}{g}
\piece{150.31}{417.889}{\styleO}{1}
\piece{150.31}{402.299}{\styleO}{2}
\piece{150.31}{386.673}{\styleO}{3}
\piece{150.31}{371.118}{\styleO}{4}
\piece{150.31}{355.492}{\styleO}{5}
\piece{150.31}{339.901}{\styleO}{6}
\piece{150.31}{324.217}{\styleO}{7}
\piece{270.503}{417.223}{\styleT}{near}
\piece{270.503}{401.633}{\styleT}{near}
\piece{270.503}{339.27}{\styleU}{near}
\piece{270.503}{323.68}{\styleU}{near}
\piece{206.223}{444.242}{\styleE}{(a)}
\piece{333.157}{430.892}{\styleO}{a}
\piece{348.552}{430.892}{\styleO}{b}
\piece{364.338}{430.892}{\styleO}{c}
\piece{379.733}{430.892}{\styleO}{d}
\piece{395.519}{430.892}{\styleO}{e}
\piece{411.497}{430.892}{\styleO}{f}
\piece{426.505}{430.892}{\styleO}{g}
\piece{320.035}{417.889}{\styleO}{1}
\piece{320.035}{402.299}{\styleO}{2}
\piece{320.035}{386.673}{\styleO}{3}
\piece{320.035}{371.118}{\styleO}{4}
\piece{320.035}{355.492}{\styleO}{5}
\piece{320.035}{339.901}{\styleO}{6}
\piece{320.035}{324.217}{\styleO}{7}
\piece{440.228}{417.223}{\styleT}{near}
\piece{440.228}{386.873}{\styleT}{neither}
\piece{440.228}{339.27}{\styleU}{near}
\piece{440.228}{323.68}{\styleU}{near}
\piece{375.669}{444.242}{\styleE}{(b)}
\justified{72}{456.517}{38.3261}{\styleD}{Figure 6.}
\justified{115.786}{456.517}{165.8972}{\styleE}{A move that the wall rule does not allow.}
\justified{287.1427}{456.517}{196.2631}{\styleE}{The word beside a wall is ``near'' for a near wall,}
\justified{486.2949}{456.517}{53.7084}{\styleE}{and ``neither''}
\justified{72}{468.472}{199.0727}{\styleE}{for a wall that is neither a near wall nor a far wall.}
\justified{72}{482.918}{316.1232}{\styleE}{(a) The position after Red's move from d3 to c4 and Blue's move from d5 to e4,}
\justified{390.5043}{482.918}{72.8764}{\styleE}{with Red to move.}
\justified{468.2125}{482.918}{71.7906}{\styleE}{The dot marks the}
\justified{72}{494.873}{40.9463}{\styleE}{square d3.}
\justified{72}{509.319}{307.3661}{\styleE}{(b) The board as it would be after the move from d2 to d3, which is not legal.}
\justified{72}{541.897}{334.3638}{\styleG}{In Figure 6(a), Red's first move of the game has taken a checker out of row 3.}
\justified{411.5893}{541.897}{110.1055}{\styleG}{Red has no wall in row 3,}
\piece{524.2475}{541.897}{\styleG}{and}
\justified{72}{555.446}{179.8256}{\styleG}{Red's original walls are in rows 1 and 2.}
\justified{258.0656}{555.446}{241.5602}{\styleG}{The square d3 is the only unoccupied square of row 3.}
\justified{505.855}{555.446}{34.1454}{\styleG}{The red}
\justified{72}{568.996}{157.6474}{\styleG}{checker on d2 is directly behind d3.}
\justified{235.5274}{568.996}{304.4729}{\styleG}{Figure 6(b) shows the board as it would be after the move from d2 to}
\piece{72}{582.545}{\styleG}{d3.}
\justified{91.08}{582.545}{186.6656}{\styleG}{The move would complete a wall in row 3.}
\justified{283.2002}{582.545}{256.8}{\styleG}{The completed wall would not be a near wall, because Red}
\justified{72}{596.094}{124.5601}{\styleG}{would have no wall in row 2.}
\justified{201.6547}{596.094}{189.7091}{\styleG}{The completed wall would not be a far wall,}
\justified{393.8074}{596.094}{146.1927}{\styleG}{because Red has no wall in row 4.}
\justified{72}{609.643}{363.5239}{\styleG}{The wall rule does not allow the move, because none of the three exceptions holds:}
\justified{441.1639}{609.643}{98.8364}{\styleG}{1) the move would not}
\justified{72}{623.192}{338.6839}{\styleG}{win the game, 2) row 3 is not Red's far row, and 3) Red has no wall in row 4.}
\justified{416.3676}{623.192}{123.6328}{\styleG}{For the same reason, the red}
\justified{72}{636.742}{182.2474}{\styleG}{checkers on c2 and e2 cannot move to d3.}
\justified{72}{656.766}{266.182}{\styleG}{Take a move by Red that completes a wall under exception 3.}
\justified{343.5166}{656.766}{166.1128}{\styleG}{Two red walls play a part in the move:}
\justified{514.9748}{656.766}{25.0255}{\styleG}{1) the}
\justified{72}{670.316}{42.4146}{\styleG}{new wall,}
\justified{117.6219}{670.316}{120.1965}{\styleG}{which the move completes,}
\justified{241.0147}{670.316}{97.4509}{\styleG}{and 2) the wall ahead,}
\justified{341.6729}{670.316}{198.3273}{\styleG}{which Red already has in the next row ahead}
\justified{72}{683.865}{69.9055}{\styleG}{of the new wall.}
\justified{147.3601}{683.865}{308.6073}{\styleG}{In Figure 5(c), the new wall is in row 6, and the wall ahead is in row 7.}
\piece{303.273}{749.888}{\styleG}{7}
% Navigation
\put(72,-306.788){\hypertarget{reffigure.caption.7}{}}
\put(71.004,-143.389){\hyperlink{reffigure.caption.6}{\phantom{\rule{50.931bp}{11.75bp}}}}
\put(71.004,-291.833){\hyperlink{reffigure.caption.7}{\phantom{\rule{38.779bp}{11.751bp}}}}
\put(82.598,-545.255){\hyperlink{reffigure.caption.7}{\phantom{\rule{50.546bp}{11.75bp}}}}
\put(234.532,-572.354){\hyperlink{reffigure.caption.7}{\phantom{\rule{51.664bp}{11.751bp}}}}
\put(158.177,-687.223){\hyperlink{reffigure.caption.6}{\phantom{\rule{50.767bp}{11.751bp}}}}
\end{picture}\par

% Page 8
\newpage
\noindent\begin{picture}(612,0)%
\justified{72}{79.359}{187.7456}{\styleG}{The wall ahead cannot be an original wall,}
\justified{262.9311}{79.359}{108.6873}{\styleG}{for the following reason.}
\justified{377.6183}{79.359}{162.3819}{\styleG}{The rows behind an original wall are}
\justified{72}{92.908}{38.771}{\styleG}{all filled.}
\justified{116.2146}{92.908}{405.022}{\styleG}{Each of these rows still holds its own original wall, as shown in the step about original walls.}
\piece{526.6693}{92.908}{\styleG}{No}
\justified{72}{106.457}{395.5309}{\styleG}{checker can land in a filled row, and no move can complete a wall behind an original wall.}
\justified{473.1928}{106.457}{66.8072}{\styleG}{The wall ahead}
\justified{72}{120.006}{87.1528}{\styleG}{is a completed wall.}
\justified{72}{140.0311}{325.8983}{\styleG}{A move by Red that does not win can complete a wall in two places only:}
\justified{403.8437}{140.0311}{40.3855}{\styleG}{1) in row}
\piece{447.288}{140.0311}{\styleI}{n}
\piece{452.743}{140.0311}{\styleG}{,}
\justified{458.6121}{140.0311}{81.3927}{\styleG}{under exception 2,}
\justified{72}{153.5801}{280.5929}{\styleG}{and 2) immediately behind a completed wall, under exception 3.}
\justified{72}{173.6051}{392.3239}{\styleG}{When Red completes a wall for the first time in a game, Red has no other completed wall.}
\justified{469.8002}{173.6051}{70.2}{\styleG}{The wall cannot}
\justified{72}{187.1541}{178.5383}{\styleG}{be immediately behind a completed wall,}
\justified{253.0583}{187.1541}{92.52}{\styleG}{and the wall is in row}
\piece{348.036}{187.1541}{\styleI}{n}
\piece{353.491}{187.1541}{\styleG}{.}
\justified{361.4109}{187.1541}{87.5673}{\styleG}{The checkers in row}
\piece{451.445}{187.1541}{\styleI}{n}
\justified{459.361}{187.1541}{80.64}{\styleG}{have no row ahead}
\justified{72}{200.7041}{122.9347}{\styleG}{of them, and the wall in row}
\piece{197.661}{200.7041}{\styleI}{n}
\justified{205.842}{200.7041}{94.5709}{\styleG}{never loses a checker.}
\justified{72}{220.7291}{209.5747}{\styleG}{When Red completes a wall for the second time,}
\justified{284.0946}{220.7291}{90.7309}{\styleG}{the wall is not in row}
\piece{377.292}{220.7291}{\styleI}{n}
\piece{382.746}{220.7291}{\styleG}{,}
\justified{387.9933}{220.7291}{53.6837}{\styleG}{because row}
\piece{444.141}{220.7291}{\styleI}{n}
\justified{452.061}{220.7291}{34.8982}{\styleG}{is filled.}
\justified{492.1519}{220.7291}{47.8473}{\styleG}{The wall is}
\justified{72}{234.2781}{231.4582}{\styleG}{immediately behind Red's only other completed wall,}
\justified{305.8255}{234.2781}{91.6364}{\styleG}{and the wall is in row}
\piece{399.746}{234.2781}{\styleI}{n}
\piece{406.305}{234.2781}{\styleK}{\char0{}}
\piece{415.886}{234.2781}{\styleG}{1.}
\justified{429.0751}{234.2781}{87.0436}{\styleG}{The checkers in row}
\piece{518.406}{234.2781}{\styleI}{n}
\piece{524.965}{234.2781}{\styleK}{\char0{}}
\piece{534.546}{234.2781}{\styleG}{1}
\justified{72}{247.8271}{185.4765}{\styleG}{cannot make a forward move, because row}
\piece{260.099}{247.8271}{\styleI}{n}
\justified{268.176}{247.8271}{135.6655}{\styleG}{stays filled, and the wall in row}
\piece{406.465}{247.8271}{\styleI}{n}
\piece{413.337}{247.8271}{\styleK}{\char0{}}
\justified{423.231}{247.8271}{102.3274}{\styleG}{1 never loses a checker.}
\piece{530.9149}{247.8271}{\styleG}{In}
\justified{72.0001}{261.3762}{249.0765}{\styleG}{the same way, the third wall that Red completes is in row}
\piece{323.8}{261.3762}{\styleI}{n}
\piece{330.7701}{261.3762}{\styleK}{\char0{}}
\justified{340.761}{261.3762}{55.451}{\styleG}{2, and so on.}
\justified{72.0001}{281.4012}{152.7928}{\styleG}{As long as neither player has won,}
\justified{228.0002}{281.4012}{147.2945}{\styleG}{Red's completed walls are in row}
\piece{378.4061}{281.4012}{\styleI}{n}
\justified{383.8611}{281.4012}{22.6255}{\styleG}{, row}
\piece{409.605}{281.4012}{\styleI}{n}
\piece{416.718}{281.4012}{\styleK}{\char0{}}
\piece{426.8531}{281.4012}{\styleG}{1,}
\justified{438.2422}{281.4012}{45.3164}{\styleG}{and so on,}
\justified{486.7768}{281.4012}{53.2254}{\styleG}{with no row}
\justified{72.0001}{294.9502}{33.6982}{\styleG}{left out.}
\justified{110.9237}{294.9502}{238.211}{\styleG}{Red has a wall in every row ahead of a completed wall,}
\justified{351.6765}{294.9502}{77.4436}{\styleG}{all the way to row}
\piece{431.61}{294.9502}{\styleI}{n}
\piece{437.065}{294.9502}{\styleG}{.}
\justified{445.0068}{294.9502}{94.9963}{\styleG}{Every completed wall}
\justified{72}{308.4992}{53.7055}{\styleG}{is a far wall.}
\justified{72}{328.5242}{113.2147}{\styleG}{In the game of Figure 5,}
\justified{189.8947}{328.5242}{176.64}{\styleG}{Red's first completed wall is in row 7,}
\justified{371.2256}{328.5242}{168.7746}{\styleG}{and Figure 5(b) shows the move that}
\justified{72}{342.0742}{55.7564}{\styleG}{completes it.}
\justified{133.211}{342.0742}{398.9783}{\styleG}{Red's second completed wall is in row 6, and Figure 5(c) shows the move that completes it.}
\justified{72}{362.0981}{46.811}{\styleI}{The result.}
\justified{125.089}{362.0981}{273.7529}{\styleG}{Take any position of a game in which neither player has won.}
\justified{405.1256}{362.0981}{134.88}{\styleG}{Every red wall in that position}
\justified{72}{375.6481}{174.502}{\styleG}{is an original wall or a completed wall.}
\justified{252.9056}{375.6481}{150.9709}{\styleG}{Every original wall is a near wall,}
\justified{407.4002}{375.6481}{132.6}{\styleG}{and every completed wall is a}
\justified{72}{389.1971}{36.5455}{\styleG}{far wall.}
\justified{114.6219}{389.1971}{399.9054}{\styleG}{The same reasoning shows that every blue wall in that position is a near wall or a far wall.}
\piece{520.6036}{389.1971}{\styleG}{This}
\justified{72}{402.7462}{138.7747}{\styleG}{completes the proof of Claim 1.}
\piece{72}{444.3362}{\styleF}{5}
\justified{89.2155}{444.3362}{52.9949}{\styleF}{Claim 2:}
\justified{149.3834}{444.3362}{251.4603}{\styleF}{an unoccupied square ahead of a checker}
\justified{72}{475.6522}{37.4728}{\styleH}{Claim 2}
\justified{113.005}{475.6522}{29.9018}{\styleG}{is that,}
\justified{146.6378}{475.6522}{269.6838}{\styleG}{in every reachable position in which neither player has won,}
\justified{420.0634}{475.6522}{119.9345}{\styleG}{at least one checker has an}
\justified{72}{489.2012}{201.0329}{\styleG}{unoccupied square in the next row ahead of it.}
\justified{72}{509.2262}{82.3201}{\styleH}{Proof of Claim 2.}
\justified{161.047}{509.2262}{378.9491}{\styleG}{Suppose that Claim 2 is false in some reachable position in which neither player has}
\piece{72}{522.7751}{\styleG}{won.}
\justified{99.3928}{522.7751}{69.5019}{\styleG}{In that position,}
\justified{172.0692}{522.7751}{285.7528}{\styleG}{no checker has an unoccupied square in the next row ahead of it.}
\justified{463.8111}{522.7751}{76.1892}{\styleG}{This proof shows}
\justified{72}{536.3252}{120.7528}{\styleG}{that no such position exists.}
\justified{72}{556.3492}{61.6255}{\styleG}{The board has}
\piece{136.261}{556.3492}{\styleI}{n}
\justified{144.354}{556.3492}{88.3746}{\styleG}{unoccupied squares.}
\piece{238.0959}{556.3492}{\styleG}{Let}
\piece{255.272}{556.3492}{\styleI}{L}
\justified{264.008}{556.3492}{275.9893}{\styleG}{be the number of the lowest row that has an unoccupied square.}
\justified{72}{569.8992}{358.9748}{\styleG}{The proof shows in three steps that all of Blue's checkers are in the rows below row}
\piece{433.34}{569.8992}{\styleI}{L}
\piece{439.438}{569.8992}{\styleG}{,}
\justified{444.598}{569.8992}{95.4}{\styleG}{and that Blue has won}
\justified{72}{583.4482}{69.2073}{\styleG}{in that position.}
\justified{147.4146}{583.4482}{101.0073}{\styleG}{Blue cannot have won,}
\justified{251.782}{583.4482}{267.0219}{\styleG}{because the position is one in which neither player has won.}
\piece{525.0112}{583.4482}{\styleG}{For}
\justified{72}{596.9972}{207.4037}{\styleG}{the highest row that has an unoccupied square,}
\justified{282.8619}{596.9972}{257.1383}{\styleG}{the same reasoning would show that all of Red's checkers}
\justified{72}{610.5461}{203.4984}{\styleG}{are in the rows above it, and that Red has won.}
\justified{72}{630.5712}{31.2109}{\styleI}{Step 1:}
\justified{109.8873}{630.5712}{189.2401}{\styleI}{Blue has a wall in every row below row L.}
\piece{305.495}{630.5712}{\styleG}{If}
\piece{316.098}{630.5712}{\styleI}{L}
\piece{324.959}{630.5712}{\styleJ}{=}
\piece{336.199}{630.5712}{\styleG}{1,}
\justified{347.8717}{630.5712}{91.3092}{\styleG}{no row is below row}
\piece{442.518}{630.5712}{\styleI}{L}
\piece{448.616}{630.5712}{\styleG}{,}
\justified{454.8342}{630.5712}{85.1673}{\styleG}{and Step 1 is done.}
\piece{72}{644.1202}{\styleG}{Suppose}
\piece{112.042}{644.1202}{\styleI}{L}
\justified{121.212}{644.1202}{68.7055}{\styleG}{is larger than 1,}
\justified{193.0703}{644.1202}{68.9346}{\styleG}{and look at row}
\piece{265.074}{644.1202}{\styleI}{L}
\piece{272.815}{644.1202}{\styleK}{\char0{}}
\justified{282.934}{644.1202}{34.4837}{\styleG}{1. Row}
\piece{320.493}{644.1202}{\styleI}{L}
\piece{328.234}{644.1202}{\styleK}{\char0{}}
\justified{338.353}{644.1202}{124.6801}{\styleG}{1 has no unoccupied square,}
\justified{466.1967}{644.1202}{54.2836}{\styleG}{because row}
\piece{523.554}{644.1202}{\styleI}{L}
\piece{532.7239}{644.1202}{\styleG}{is}
\justified{71.9999}{657.6702}{123.7092}{\styleG}{the lowest row that has one.}
\piece{201.9055}{657.6702}{\styleG}{Row}
\piece{225.4559}{657.6702}{\styleI}{L}
\piece{233.2509}{657.6702}{\styleK}{\char0{}}
\justified{243.4239}{657.6702}{102.7418}{\styleG}{1 holds no red checker.}
\justified{352.3621}{657.6702}{93.6654}{\styleG}{A red checker in row}
\piece{449.2449}{657.6702}{\styleI}{L}
\piece{457.0399}{657.6702}{\styleK}{\char0{}}
\justified{467.213}{657.6702}{72.7855}{\styleG}{1 would have an}
\justified{71.9999}{671.2192}{199.5165}{\styleG}{unoccupied square in the next row ahead of it,}
\piece{274.1019}{671.2192}{\styleG}{row}
\piece{293.3259}{671.2192}{\styleI}{L}
\justified{299.4239}{671.2192}{240.5781}{\styleG}{, and the supposition that Claim 2 is false rules that out.}
\piece{71.9999}{684.7682}{\styleG}{Row}
\piece{95.0619}{684.7682}{\styleI}{L}
\piece{102.6749}{684.7682}{\styleK}{\char0{}}
\justified{112.6659}{684.7682}{289.3092}{\styleG}{1 is filled with blue checkers, and these checkers form a blue wall.}
\piece{303.2729}{749.8882}{\styleG}{8}
% Navigation
\put(72,-458.539){\hypertarget{refsection*.8}{}}
\put(72,-422.29){\hypertarget{refsection.5}{}}
\put(143.258,-331.882){\hyperlink{reffigure.caption.6}{\phantom{\rule{40.224bp}{11.75bp}}}}
\put(390.272,-331.882){\hyperlink{reffigure.caption.6}{\phantom{\rule{52.943bp}{11.75bp}}}}
\put(332.415,-345.432){\hyperlink{reffigure.caption.6}{\phantom{\rule{50.767bp}{11.751bp}}}}
\put(72,0){\pdfbookmark[1]{Claim 2:  an unoccupied square ahead of a checker}{toc4}}
\end{picture}\par

% Page 9
\newpage
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=none,fill=shadeA] (260.571,482.1) --(260.571,382.8866) --(359.7844,382.8866) --(359.7844,482.1) --(260.571,482.1);
\path[draw=shadeB,fill=none,line width=0.4981bp] (280.4137,482.1) --(280.4137,382.8866);
\path[draw=shadeB,fill=none,line width=0.4981bp] (300.2564,482.1) --(300.2564,382.8866);
\path[draw=shadeB,fill=none,line width=0.4981bp] (320.0991,482.1) --(320.0991,382.8866);
\path[draw=shadeB,fill=none,line width=0.4981bp] (339.9418,482.1) --(339.9418,382.8866);
\path[draw=shadeB,fill=none,line width=0.4981bp] (260.571,462.2573) --(359.7844,462.2573);
\path[draw=shadeB,fill=none,line width=0.4981bp] (260.571,442.4146) --(359.7844,442.4146);
\path[draw=shadeB,fill=none,line width=0.4981bp] (260.571,422.572) --(359.7844,422.572);
\path[draw=shadeB,fill=none,line width=0.4981bp] (260.571,402.7292) --(359.7844,402.7292);
\path[draw=shadeC,fill=none,line width=1.0959bp] (260.571,482.1) --(260.571,382.8866) --(359.7844,382.8866) --(359.7844,482.1) --(260.571,482.1);
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (270.4924,452.336) circle[radius=7.1434bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (290.335,452.336) circle[radius=7.1434bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (310.1777,452.336) circle[radius=7.1434bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (330.0204,452.336) circle[radius=7.1434bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (349.8631,452.336) circle[radius=7.1434bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (270.4924,472.1787) circle[radius=7.1434bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (290.335,472.1787) circle[radius=7.1434bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (310.1777,472.1787) circle[radius=7.1434bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (330.0204,472.1787) circle[radius=7.1434bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (349.8631,472.1787) circle[radius=7.1434bp];
\path[draw=none,fill=shadeJ] (261.1663,441.8194) --(261.1663,383.4818) --(359.1892,383.4818) --(359.1892,441.8194) --(261.1663,441.8194);
\end{tikzpicture}}
\justified{72}{79.359}{122.2147}{\styleG}{By Claim 1, the wall in row}
\piece{197.114}{79.359}{\styleI}{L}
\piece{204.791}{79.359}{\styleK}{\char0{}}
\justified{214.847}{79.359}{161.0509}{\styleG}{1 is a near wall or a far wall of Blue.}
\justified{381.6142}{79.359}{158.389}{\styleG}{If the wall were a near wall of Blue,}
\justified{72}{92.908}{191.3239}{\styleG}{Blue would have a wall in each of the rows}
\piece{266.437}{92.908}{\styleI}{L}
\piece{275.646}{92.908}{\styleG}{to}
\piece{287.244}{92.908}{\styleI}{n}
\piece{292.699}{92.908}{\styleG}{,}
\justified{298.6335}{92.908}{93.3492}{\styleG}{and no wall is in row}
\piece{395.089}{92.908}{\styleI}{L}
\piece{401.187}{92.908}{\styleG}{.}
\justified{409.947}{92.908}{70.1455}{\styleG}{The wall in row}
\piece{483.205}{92.908}{\styleI}{L}
\piece{490.96}{92.908}{\styleK}{\char0{}}
\justified{501.093}{92.908}{38.9019}{\styleG}{1 is a far}
\justified{72}{106.457}{56.5528}{\styleG}{wall of Blue.}
\justified{134.0073}{106.457}{171.7092}{\styleG}{Blue has a wall in each of the rows 1 to}
\piece{308.441}{106.457}{\styleI}{L}
\piece{316.054}{106.457}{\styleK}{\char0{}}
\piece{326.045}{106.457}{\styleG}{1.}
\justified{72}{126.4821}{31.3419}{\styleI}{Step 2:}
\justified{110.3018}{126.4821}{142.4947}{\styleI}{no blue checker is above row L.}
\justified{259.367}{126.4821}{152.8365}{\styleG}{Suppose that some row above row}
\piece{415.683}{126.4821}{\styleI}{L}
\justified{425.256}{126.4821}{93.6219}{\styleG}{holds a blue checker.}
\piece{525.4561}{126.4821}{\styleG}{Let}
\piece{72}{140.0311}{\styleI}{M}
\justified{84.827}{140.0311}{193.1129}{\styleG}{be the number of the lowest row above row}
\piece{281.2469}{140.0311}{\styleI}{L}
\justified{290.649}{140.0311}{112.7782}{\styleG}{that holds a blue checker.}
\justified{409.7435}{140.0311}{130.2545}{\styleG}{The next row ahead of a blue}
\justified{72}{153.5801}{66.0873}{\styleG}{checker in row}
\piece{141.6389}{153.5801}{\styleI}{M}
\justified{154.7139}{153.5801}{27.5237}{\styleG}{is row}
\piece{185.7839}{153.5801}{\styleI}{M}
\piece{197.1269}{153.5801}{\styleK}{\char0{}}
\piece{207.4239}{153.5801}{\styleG}{1.}
\justified{222.293}{153.5801}{180.2182}{\styleG}{By the supposition that Claim 2 is false,}
\piece{406.264}{153.5801}{\styleG}{row}
\piece{426.5099}{153.5801}{\styleI}{M}
\piece{437.8539}{153.5801}{\styleK}{\char0{}}
\justified{448.1499}{153.5801}{91.8546}{\styleG}{1 has no unoccupied}
\justified{71.9999}{167.1301}{57.0655}{\styleG}{square. Row}
\piece{131.8519}{167.1301}{\styleI}{M}
\piece{142.9109}{167.1301}{\styleK}{\char0{}}
\justified{152.9229}{167.1301}{51.7091}{\styleG}{1 is not row}
\piece{207.4139}{167.1301}{\styleI}{L}
\justified{213.5119}{167.1301}{59.52}{\styleG}{, because row}
\piece{275.8159}{167.1301}{\styleI}{L}
\justified{284.696}{167.1301}{114.6765}{\styleG}{has an unoccupied square.}
\piece{404.9034}{167.1301}{\styleG}{Row}
\piece{428.024}{167.1301}{\styleI}{M}
\piece{439.0829}{167.1301}{\styleK}{\char0{}}
\justified{449.0949}{167.1301}{63.491}{\styleG}{1 is above row}
\piece{515.3679}{167.1301}{\styleI}{L}
\piece{524.2469}{167.1301}{\styleG}{and}
\justified{71.9999}{180.6791}{46.0146}{\styleG}{below row}
\piece{120.9419}{180.6791}{\styleI}{M}
\justified{130.4649}{180.6791}{28.8219}{\styleG}{. Row}
\piece{162.2189}{180.6791}{\styleI}{M}
\piece{173.3329}{180.6791}{\styleK}{\char0{}}
\justified{183.3999}{180.6791}{106.6146}{\styleG}{1 holds no blue checker,}
\justified{292.9927}{180.6791}{54.1527}{\styleG}{because row}
\piece{350.0729}{180.6791}{\styleI}{M}
\justified{362.5269}{180.6791}{122.5746}{\styleG}{is the lowest row above row}
\piece{488.037}{180.6791}{\styleI}{L}
\justified{497.0659}{180.6791}{42.9381}{\styleG}{that holds}
\justified{71.9999}{194.2281}{44.2691}{\styleG}{one. Row}
\piece{118.9959}{194.2281}{\styleI}{M}
\piece{130.0349}{194.2281}{\styleK}{\char0{}}
\justified{140.0259}{194.2281}{279.6}{\styleG}{1 is filled with red checkers, and these checkers form a red wall.}
\justified{71.9999}{214.2531}{53.5746}{\styleG}{By Claim 1,}
\justified{128.64}{214.2531}{66.1746}{\styleG}{the wall in row}
\piece{197.8099}{214.2531}{\styleI}{M}
\piece{208.9479}{214.2531}{\styleK}{\char0{}}
\justified{219.0389}{214.2531}{158.9781}{\styleG}{1 is a near wall or a far wall of Red.}
\justified{383.8753}{214.2531}{156.1199}{\styleG}{If the wall were a near wall of Red,}
\justified{71.9999}{227.8021}{207.5674}{\styleG}{Red would have a wall in each of the rows 1 to}
\piece{282.5919}{227.8021}{\styleI}{M}
\piece{293.7429}{227.8021}{\styleK}{\char0{}}
\piece{303.8459}{227.8021}{\styleG}{1,}
\justified{315.1368}{227.8021}{92.9345}{\styleG}{and no wall is in row}
\piece{411.1019}{227.8021}{\styleI}{L}
\piece{417.1999}{227.8021}{\styleG}{.}
\justified{425.8399}{227.8021}{114.1635}{\styleG}{If the wall were a far wall}
\justified{71.9999}{241.3511}{218.7056}{\styleG}{of Red, Red would have a wall in each of the rows}
\piece{293.3379}{241.3511}{\styleI}{M}
\piece{304.2929}{241.3511}{\styleK}{\char0{}}
\justified{314.1999}{241.3511}{16.5818}{\styleG}{1 to}
\piece{333.4139}{241.3511}{\styleI}{n}
\justified{338.8679}{241.3511}{40.4619}{\styleG}{, and row}
\piece{381.9659}{241.3511}{\styleI}{M}
\justified{394.1259}{241.3511}{91.1128}{\styleG}{holds a blue checker.}
\justified{490.6059}{241.3511}{49.3963}{\styleG}{The wall in}
\piece{71.9999}{254.9001}{\styleG}{row}
\piece{91.4179}{254.9001}{\styleI}{M}
\piece{102.4569}{254.9001}{\styleK}{\char0{}}
\justified{112.4479}{254.9001}{162.6547}{\styleG}{1 is neither a near wall nor a far wall.}
\justified{280.5571}{254.9001}{110.3018}{\styleG}{This contradicts Claim 1.}
\justified{396.3135}{254.9001}{129.2509}{\styleG}{No blue checker is above row}
\piece{528.2869}{254.9001}{\styleI}{L}
\piece{534.3849}{254.9001}{\styleG}{.}
\justified{71.9999}{274.9252}{31.3528}{\styleI}{Step 3:}
\justified{110.3017}{274.9252}{63.0109}{\styleI}{Blue has won.}
\justified{179.8899}{274.9252}{38.6291}{\styleG}{Blue has}
\piece{221.9899}{274.9252}{\styleI}{kn}
\piece{235.9489}{274.9252}{\styleG}{checkers.}
\justified{283.3052}{274.9252}{47.2582}{\styleG}{By Step 2,}
\justified{334.2289}{274.9252}{139.6364}{\styleG}{all of them are in the rows 1 to}
\piece{477.3369}{274.9252}{\styleI}{L}
\piece{483.4348}{274.9252}{\styleG}{.}
\justified{492.7403}{274.9252}{47.2582}{\styleG}{By Step 1,}
\justified{71.9998}{288.4752}{60.6873}{\styleG}{the rows 1 to}
\piece{136.8448}{288.4752}{\styleI}{L}
\piece{144.9888}{288.4752}{\styleK}{\char0{}}
\justified{155.5108}{288.4752}{140.9565}{\styleG}{1 are filled with blue checkers.}
\justified{304.071}{288.4752}{74.7055}{\styleG}{These rows hold}
\piece{382.9338}{288.4752}{\styleJ}{(}
\piece{387.1668}{288.4752}{\styleI}{L}
\piece{395.3098}{288.4752}{\styleK}{\char0{}}
\piece{405.8318}{288.4752}{\styleG}{1}
\piece{411.2868}{288.4752}{\styleJ}{)}
\piece{415.5188}{288.4752}{\styleI}{n}
\justified{425.1328}{288.4752}{63.72}{\styleG}{blue checkers.}
\justified{496.4565}{288.4752}{43.5382}{\styleG}{The other}
\piece{71.9998}{302.0242}{\styleI}{kn}
\piece{84.2029}{302.0242}{\styleK}{\char0{}}
\piece{94.3988}{302.0242}{\styleJ}{(}
\piece{98.6319}{302.0242}{\styleI}{L}
\piece{106.4489}{302.0242}{\styleK}{\char0{}}
\piece{116.6449}{302.0242}{\styleG}{1}
\piece{122.0999}{302.0242}{\styleJ}{)}
\piece{126.3329}{302.0242}{\styleI}{n}
\justified{135.0668}{302.0242}{108.4474}{\styleG}{blue checkers are in row}
\piece{246.7989}{302.0242}{\styleI}{L}
\piece{252.8969}{302.0242}{\styleG}{.}
\justified{261.9078}{302.0242}{127.2982}{\styleG}{That number is a multiple of}
\piece{392.4869}{302.0242}{\styleI}{n}
\piece{397.9409}{302.0242}{\styleG}{.}
\justified{406.9518}{302.0242}{121.5818}{\styleG}{The number is smaller than}
\piece{531.8179}{302.0242}{\styleI}{n}
\piece{537.2729}{302.0242}{\styleG}{,}
\justified{71.9999}{315.5732}{54.2073}{\styleG}{because row}
\piece{129.1979}{315.5732}{\styleI}{L}
\justified{138.2869}{315.5732}{115.2982}{\styleG}{has an unoccupied square.}
\justified{259.4324}{315.5732}{150.0874}{\styleG}{The only non-negative multiple of}
\piece{412.5079}{315.5732}{\styleI}{n}
\justified{420.9529}{315.5732}{53.8909}{\styleG}{smaller than}
\piece{477.8349}{315.5732}{\styleI}{n}
\justified{486.2799}{315.5732}{18.4473}{\styleG}{is 0.}
\piece{510.5745}{315.5732}{\styleG}{Row}
\piece{533.9019}{315.5732}{\styleI}{L}
\justified{71.9998}{329.1222}{98.5856}{\styleG}{holds no blue checker,}
\piece{173.7054}{329.1222}{\styleG}{and}
\piece{192.5128}{329.1222}{\styleI}{L}
\piece{200.2448}{329.1222}{\styleK}{\char0{}}
\piece{210.3558}{329.1222}{\styleG}{1}
\piece{218.4138}{329.1222}{\styleJ}{=}
\piece{229.4928}{329.1222}{\styleI}{k}
\piece{234.5218}{329.1222}{\styleG}{.}
\justified{243.1837}{329.1222}{144.5673}{\styleG}{Blue's checkers fill the rows 1 to}
\piece{390.8048}{329.1222}{\styleI}{k}
\piece{395.8338}{329.1222}{\styleG}{,}
\justified{401.692}{329.1222}{63.3818}{\styleG}{as in Figure 7.}
\justified{471.0193}{329.1222}{68.9782}{\styleG}{Blue's checkers}
\justified{71.9998}{342.6712}{70.211}{\styleG}{form one group,}
\justified{144.7853}{342.6712}{161.2583}{\styleG}{and that group has checkers in row 1,}
\justified{308.6182}{342.6712}{102.6654}{\styleG}{which is Blue's far row.}
\justified{416.5418}{342.6712}{61.6255}{\styleG}{Blue has won.}
\justified{483.4254}{342.6712}{56.5746}{\styleG}{A premise of}
\justified{71.9998}{356.2212}{236.4765}{\styleG}{this proof is that neither player has won in the position.}
\justified{313.5054}{356.2212}{151.8982}{\styleG}{Blue's win contradicts the premise.}
\justified{470.4327}{356.2212}{69.5673}{\styleG}{The supposition}
\justified{71.9998}{369.7702}{284.4329}{\styleG}{that Claim 2 is false led to this contradiction, and Claim 2 is true.}
\justified{361.8872}{369.7702}{160.8982}{\styleG}{This completes the proof of Claim 2.}
\piece{268.944}{489.671}{\styleO}{a}
\piece{288.591}{489.671}{\styleO}{b}
\piece{308.629}{489.671}{\styleO}{c}
\piece{328.276}{489.671}{\styleO}{d}
\piece{348.314}{489.671}{\styleO}{e}
\piece{253.697}{474.543}{\styleO}{1}
\piece{253.697}{454.7}{\styleO}{2}
\piece{253.697}{434.823}{\styleO}{3}
\piece{253.697}{415.015}{\styleO}{4}
\piece{253.697}{395.138}{\styleO}{5}
\justified{273.5}{403.263}{73.3541}{\styleC}{the red checkers and}
\justified{267.224}{414.72}{85.907}{\styleC}{the unoccupied squares,}
\justified{272.577}{426.177}{75.2012}{\styleC}{in some arrangement}
\justified{72}{506.502}{38.0372}{\styleD}{Figure 7.}
\justified{115.074}{506.502}{193.364}{\styleE}{The end of the proof of Claim 2, drawn for the 5}
\piece{309.832}{506.502}{\styleR}{\char2{}}
\justified{318.969}{506.502}{32.6773}{\styleE}{5 board.}
\justified{356.6874}{506.502}{183.3117}{\styleE}{If no checker had an unoccupied square in the}
\justified{72}{518.457}{241.8222}{\styleE}{next row ahead of it, Blue's checkers would fill the rows 1 to}
\piece{316.312}{518.457}{\styleV}{k}
\justified{320.904}{518.457}{110.9634}{\styleE}{, and Blue would have won.}
\piece{72}{572.6}{\styleF}{6}
\justified{89.2155}{572.6}{52.9949}{\styleF}{Claim 3:}
\justified{149.3834}{572.6}{144.911}{\styleF}{an opening of a checker}
\justified{72}{603.916}{37.4728}{\styleH}{Claim 3}
\justified{113.005}{603.916}{29.9018}{\styleG}{is that,}
\justified{146.6378}{603.916}{269.6838}{\styleG}{in every reachable position in which neither player has won,}
\justified{420.0634}{603.916}{119.9345}{\styleG}{at least one checker has an}
\piece{72}{617.465}{\styleG}{opening.}
\justified{72}{637.49}{288.1529}{\styleG}{The shortest distance exists if at least one checker has an opening.}
\justified{72}{657.515}{80.6619}{\styleH}{Proof of Claim 3.}
\justified{158.553}{657.515}{269.182}{\styleG}{Take any reachable position in which neither player has won.}
\justified{433.6259}{657.515}{53.6182}{\styleG}{By Claim 2,}
\justified{490.3423}{657.515}{49.6582}{\styleG}{at least one}
\justified{72}{671.064}{281.5856}{\styleG}{checker has an unoccupied square in the next row ahead of it.}
\justified{360.9165}{671.064}{179.0837}{\styleG}{Take such a checker and such a square.}
\justified{72}{684.614}{123.2619}{\styleG}{Suppose the checker is blue.}
\justified{200.5747}{684.614}{191.16}{\styleG}{The reasoning for a red checker is the same.}
\justified{397.0583}{684.614}{65.1709}{\styleG}{Call the square}
\piece{464.816}{684.614}{\styleI}{s}
\justified{469.059}{684.614}{34.5927}{\styleG}{, and let}
\piece{507.884}{684.614}{\styleI}{j}
\justified{513.78}{684.614}{26.2254}{\styleG}{be the}
\justified{72}{698.163}{92.4328}{\styleG}{number of the row of}
\piece{167.159}{698.163}{\styleI}{s}
\piece{171.403}{698.163}{\styleG}{.}
\justified{179.5849}{698.163}{115.6474}{\styleG}{The blue checker is in row}
\piece{299.594}{698.163}{\styleI}{j}
\piece{304.415}{698.163}{\styleJ}{+}
\piece{314.406}{698.163}{\styleG}{1.}
\piece{303.273}{749.888}{\styleG}{9}
% Navigation
\put(72,-375.32){\hypertarget{reffigure.caption.9}{}}
\put(72,-586.804){\hypertarget{refsection*.10}{}}
\put(72,-548.192){\hypertarget{refsection.6}{}}
\put(86.635,-82.717){\hyperlink{refsection*.4}{\phantom{\rule{37.019bp}{11.751bp}}}}
\put(86.731,-217.611){\hyperlink{refsection*.4}{\phantom{\rule{37.115bp}{11.751bp}}}}
\put(352.278,-256.802){\hyperlink{refsection*.4}{\phantom{\rule{36.846bp}{10.294bp}}}}
\put(424.368,-332.48){\hyperlink{reffigure.caption.9}{\phantom{\rule{38.98bp}{11.865bp}}}}
\put(448.379,-660.873){\hyperlink{refsection*.8}{\phantom{\rule{37.137bp}{11.87bp}}}}
\put(72,0){\pdfbookmark[1]{Claim 3:  an opening of a checker}{toc5}}
\end{picture}\par

% Page 10
\newpage
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=none,fill=shadeA] (248.61,458.099) --(248.61,335.0748) --(371.6342,335.0748) --(371.6342,458.099) --(248.61,458.099);
\path[draw=shadeB,fill=none,line width=0.4981bp] (266.1849,458.099) --(266.1849,335.0748);
\path[draw=shadeB,fill=none,line width=0.4981bp] (283.7598,458.099) --(283.7598,335.0748);
\path[draw=shadeB,fill=none,line width=0.4981bp] (301.3347,458.099) --(301.3347,335.0748);
\path[draw=shadeB,fill=none,line width=0.4981bp] (318.9095,458.099) --(318.9095,335.0748);
\path[draw=shadeB,fill=none,line width=0.4981bp] (336.4844,458.099) --(336.4844,335.0748);
\path[draw=shadeB,fill=none,line width=0.4981bp] (354.0593,458.099) --(354.0593,335.0748);
\path[draw=shadeB,fill=none,line width=0.4981bp] (248.61,440.5241) --(371.6342,440.5241);
\path[draw=shadeB,fill=none,line width=0.4981bp] (248.61,422.9492) --(371.6342,422.9492);
\path[draw=shadeB,fill=none,line width=0.4981bp] (248.61,405.3743) --(371.6342,405.3743);
\path[draw=shadeB,fill=none,line width=0.4981bp] (248.61,387.7995) --(371.6342,387.7995);
\path[draw=shadeB,fill=none,line width=0.4981bp] (248.61,370.2246) --(371.6342,370.2246);
\path[draw=shadeB,fill=none,line width=0.4981bp] (248.61,352.6497) --(371.6342,352.6497);
\path[draw=shadeC,fill=none,line width=1.0959bp] (248.61,458.099) --(248.61,335.0748) --(371.6342,335.0748) --(371.6342,458.099) --(248.61,458.099);
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (257.3974,343.8623) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (274.9723,343.8623) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (292.5472,343.8623) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (310.1221,343.8623) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (327.697,343.8623) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (345.2719,343.8623) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (362.8467,343.8623) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (257.3974,361.4371) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (274.9723,361.4371) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (292.5472,361.4371) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (310.1221,361.4371) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (327.697,361.4371) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (345.2719,361.4371) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (362.8467,361.4371) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (274.9723,379.012) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (292.5472,379.012) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (327.697,379.012) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (274.9723,396.5869) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (292.5472,396.5869) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (310.1221,396.5869) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (327.697,396.5869) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (345.2719,396.5869) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (362.8467,396.5869) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (257.3974,414.1618) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (292.5472,414.1618) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (310.1221,414.1618) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (327.697,414.1618) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (345.2719,414.1618) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (362.8467,414.1618) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (274.9723,431.7367) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (292.5472,431.7367) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (310.1221,431.7367) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (327.697,431.7367) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (345.2719,431.7367) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (362.8467,431.7367) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (257.3974,449.3116) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (274.9723,449.3116) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (292.5472,449.3116) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (310.1221,449.3116) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (327.697,449.3116) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (345.2719,449.3116) circle[radius=6.327bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (362.8467,449.3116) circle[radius=6.327bp];
\path[draw=none,fill=shadeC] (257.3974,396.5869) circle[radius=1.9332bp];
\path[draw=none,fill=shadeC] (274.9723,414.1618) circle[radius=1.9332bp];
\path[draw=none,fill=shadeC] (257.3974,431.7367) circle[radius=1.9332bp];
\end{tikzpicture}}
\piece{72}{79.359}{\styleG}{If}
\piece{83.048}{79.359}{\styleI}{s}
\justified{91.074}{79.359}{152.7165}{\styleG}{is an opening of the blue checker,}
\justified{247.8378}{79.359}{66.0655}{\styleG}{Claim 3 holds.}
\piece{320.9396}{79.359}{\styleG}{Suppose}
\piece{361.692}{79.359}{\styleI}{s}
\justified{369.718}{79.359}{170.2802}{\styleG}{is not an opening of the blue checker.}
\justified{72}{92.908}{234.251}{\styleG}{Then all three conditions of the opening rule are true.}
\justified{311.9674}{92.908}{67.931}{\styleG}{By condition 1,}
\justified{382.8438}{92.908}{77.0509}{\styleG}{a blue checker on}
\piece{462.797}{92.908}{\styleI}{s}
\justified{469.942}{92.908}{70.0582}{\styleG}{would complete}
\justified{72}{106.457}{29.1273}{\styleG}{a wall.}
\justified{106.811}{106.457}{87.5128}{\styleG}{By condition 2, row}
\piece{198.836}{106.457}{\styleI}{j}
\justified{205.024}{106.457}{91.3418}{\styleG}{is not Blue's far row.}
\piece{302.0495}{106.457}{\styleG}{Row}
\piece{326.902}{106.457}{\styleI}{j}
\justified{333.0891}{106.457}{92.9782}{\styleG}{is not row 1, and row}
\piece{430.5901}{106.457}{\styleI}{j}
\piece{435.468}{106.457}{\styleK}{\char0{}}
\justified{445.5171}{106.457}{76.0692}{\styleG}{1 is on the board.}
\piece{527.2699}{106.457}{\styleG}{By}
\justified{72.0001}{120.006}{158.4002}{\styleG}{condition 3, Blue has no wall in row}
\piece{234.7621}{120.006}{\styleI}{j}
\piece{239.5821}{120.006}{\styleK}{\char0{}}
\piece{249.5741}{120.006}{\styleG}{1.}
\justified{263.2104}{120.006}{70.8109}{\styleG}{Two cases arise.}
\justified{72.0001}{140.0311}{32.6182}{\styleG}{Case 1:}
\piece{110.4655}{140.0311}{\styleG}{row}
\piece{131.7171}{140.0311}{\styleI}{j}
\piece{136.6101}{140.0311}{\styleK}{\char0{}}
\justified{146.6751}{140.0311}{140.1273}{\styleG}{1 holds at least one red checker.}
\piece{292.5515}{140.0311}{\styleG}{Row}
\piece{317.4471}{140.0311}{\styleI}{j}
\justified{323.6761}{140.0311}{180.2291}{\styleG}{is the next row ahead of that red checker,}
\piece{506.8834}{140.0311}{\styleG}{and}
\piece{525.5561}{140.0311}{\styleI}{s}
\piece{532.7241}{140.0311}{\styleG}{is}
\justified{72.0001}{153.5801}{127.9747}{\styleG}{an unoccupied square of row}
\piece{204.8891}{153.5801}{\styleI}{j}
\piece{208.1941}{153.5801}{\styleG}{.}
\justified{217.205}{153.5801}{76.3746}{\styleG}{A red checker on}
\piece{296.8621}{153.5801}{\styleI}{s}
\justified{304.3891}{153.5801}{120.4799}{\styleG}{would not complete a wall,}
\justified{428.2836}{153.5801}{54.5018}{\styleG}{because row}
\piece{487.7041}{153.5801}{\styleI}{j}
\justified{494.2921}{153.5801}{45.7091}{\styleG}{holds blue}
\piece{72.0002}{167.1301}{\styleG}{checkers.}
\justified{117.982}{167.1301}{254.6946}{\styleG}{Condition 1 of the opening rule is false for the red checker,}
\piece{375.1966}{167.1301}{\styleG}{and}
\piece{393.4282}{167.1301}{\styleI}{s}
\justified{400.1461}{167.1301}{139.8547}{\styleG}{is an opening of the red checker.}
\justified{72.0002}{180.6791}{63.9491}{\styleG}{Claim 3 holds.}
\justified{72.0002}{200.7041}{32.5091}{\styleG}{Case 2:}
\piece{110.1275}{200.7041}{\styleG}{row}
\piece{131.2652}{200.7041}{\styleI}{j}
\piece{136.1172}{200.7041}{\styleK}{\char0{}}
\justified{146.1392}{200.7041}{101.1164}{\styleG}{1 holds no red checker.}
\piece{252.8301}{200.7041}{\styleG}{Row}
\piece{277.6142}{200.7041}{\styleI}{j}
\piece{282.4652}{200.7041}{\styleK}{\char0{}}
\justified{292.4882}{200.7041}{222.7419}{\styleG}{1 is not filled with blue checkers either, and so row}
\piece{519.6722}{200.7041}{\styleI}{j}
\piece{524.5232}{200.7041}{\styleK}{\char0{}}
\piece{534.5452}{200.7041}{\styleG}{1}
\justified{72.0002}{214.2531}{116.5637}{\styleG}{has an unoccupied square.}
\piece{195.033}{214.2531}{\styleG}{Row}
\piece{220.4182}{214.2531}{\styleI}{j}
\piece{225.4911}{214.2531}{\styleK}{\char0{}}
\justified{235.7352}{214.2531}{228.7528}{\styleG}{1 is the next row ahead of the blue checkers in row}
\piece{469.5352}{214.2531}{\styleI}{j}
\piece{472.8401}{214.2531}{\styleG}{.}
\justified{482.0474}{214.2531}{57.949}{\styleG}{The situation}
\justified{72.0002}{227.8021}{97.2219}{\styleG}{is the same as before,}
\justified{173.073}{227.8021}{66.3928}{\styleG}{one row lower.}
\justified{246.2731}{227.8021}{153.5237}{\styleG}{The same reasoning applies again,}
\justified{403.6476}{227.8021}{81.0873}{\styleG}{with two changes:}
\justified{491.5422}{227.8021}{48.4582}{\styleG}{1) the blue}
\justified{72.0002}{241.3511}{74.4437}{\styleG}{checker is in row}
\piece{150.8062}{241.3511}{\styleI}{j}
\justified{156.8392}{241.3511}{62.1382}{\styleG}{instead of row}
\piece{223.3401}{241.3511}{\styleI}{j}
\piece{228.1611}{241.3511}{\styleJ}{+}
\justified{238.1521}{241.3511}{179.3891}{\styleG}{1, and 2) the unoccupied square is in row}
\piece{421.9031}{241.3511}{\styleI}{j}
\piece{426.7231}{241.3511}{\styleK}{\char0{}}
\justified{436.7151}{241.3511}{70.32}{\styleG}{1 instead of row}
\piece{511.3981}{241.3511}{\styleI}{j}
\piece{514.7031}{241.3511}{\styleG}{.}
\justified{72.0001}{261.3762}{160.8547}{\styleG}{The reasoning cannot repeat forever.}
\justified{238.9203}{261.3762}{122.6292}{\styleG}{Each time case 2 comes up,}
\justified{364.7894}{261.3762}{175.211}{\styleG}{the unoccupied square is one row lower}
\justified{72.0001}{274.9252}{90.851}{\styleG}{than the time before.}
\justified{168.6002}{274.9252}{181.9745}{\styleG}{Any unoccupied square in Blue's far row,}
\justified{353.5421}{274.9252}{27.7855}{\styleG}{row 1,}
\justified{384.2948}{274.9252}{155.7055}{\styleG}{is an opening of every blue checker}
\justified{72.0001}{288.4752}{40.2}{\styleG}{in row 2,}
\justified{115.8002}{288.4752}{213.6}{\styleG}{because condition 2 of the opening rule is false.}
\justified{335.8911}{288.4752}{73.2108}{\styleG}{After fewer than}
\piece{412.5201}{288.4752}{\styleI}{n}
\piece{421.3961}{288.4752}{\styleG}{rounds,}
\justified{457.418}{288.4752}{82.5818}{\styleG}{the reasoning ends}
\justified{72.0001}{302.0242}{153.491}{\styleG}{with a checker that has an opening.}
\justified{230.9457}{302.0242}{160.8982}{\styleG}{This completes the proof of Claim 3.}
\justified{72.0001}{322.0492}{58.1782}{\styleH}{An example.}
\justified{135.6321}{322.0492}{213.2946}{\styleG}{Figure 8 shows the position of Figure 4(b) again.}
\piece{255.849}{465.67}{\styleO}{a}
\piece{273.228}{465.67}{\styleO}{b}
\piece{290.998}{465.67}{\styleO}{c}
\piece{308.378}{465.67}{\styleO}{d}
\piece{326.148}{465.67}{\styleO}{e}
\piece{344.109}{465.67}{\styleO}{f}
\piece{361.102}{465.67}{\styleO}{g}
\piece{241.736}{451.675}{\styleO}{1}
\piece{241.736}{434.101}{\styleO}{2}
\piece{241.736}{416.491}{\styleO}{3}
\piece{241.736}{398.951}{\styleO}{4}
\piece{241.736}{381.342}{\styleO}{5}
\piece{241.736}{363.767}{\styleO}{6}
\piece{241.736}{346.098}{\styleO}{7}
\justified{72}{482.503}{38.9637}{\styleD}{Figure 8.}
\justified{117.381}{482.503}{114.7891}{\styleE}{The position of Figure 4(b).}
\justified{238.586}{482.503}{173.13}{\styleE}{The dots mark the unoccupied squares a4,}
\piece{415.4021}{482.503}{\styleE}{b3,}
\justified{431.5415}{482.503}{29.7284}{\styleE}{and a2.}
\justified{467.6859}{482.503}{72.3185}{\styleE}{None of the three}
\justified{72}{494.458}{158.1562}{\styleE}{squares is an opening of a blue checker.}
\justified{235.1375}{494.458}{227.3465}{\styleE}{The square a2 is an opening of the red checkers in row 1.}
\justified{72}{527.036}{147.2728}{\styleG}{Start with the blue checker on b5.}
\justified{224.8365}{527.036}{315.1638}{\styleG}{The square a4 is unoccupied, and a4 is in the next row ahead of the blue}
\justified{72}{540.585}{63.8946}{\styleG}{checker on b5.}
\justified{141.4146}{540.585}{398.5854}{\styleG}{The square a4 is not an opening of that checker, because all three conditions of the opening}
\justified{72}{554.134}{56.6073}{\styleG}{rule are true:}
\justified{134.7273}{554.134}{249.7637}{\styleG}{1) a blue checker on a4 would complete a wall in row 4,}
\justified{387.7638}{554.134}{133.211}{\styleG}{2) row 4 is not Blue's far row,}
\piece{524.2474}{554.134}{\styleG}{and}
\justified{72}{567.683}{126.2729}{\styleG}{3) Blue has no wall in row 3.}
\justified{72}{587.7079}{125.8474}{\styleG}{Row 3 holds no red checker,}
\justified{201.0329}{587.7079}{70.1782}{\styleG}{which is case 2.}
\justified{277.222}{587.7079}{164.6401}{\styleG}{Row 3 has the unoccupied square b3,}
\justified{445.0476}{587.7079}{94.9527}{\styleG}{in the next row ahead}
\justified{72}{601.2579}{130.3856}{\styleG}{of the blue checkers in row 4.}
\justified{208.1892}{601.2579}{222.862}{\styleG}{The square b3 is not an opening of those checkers:}
\justified{436.8549}{601.2579}{103.1454}{\styleG}{1) a blue checker on b3}
\justified{72}{614.8069}{420.742}{\styleG}{would complete a wall in row 3, 2) row 3 is not Blue's far row, and 3) Blue has no wall in row 2.}
\justified{72}{634.832}{126.4037}{\styleG}{Row 2 holds no red checker,}
\justified{201.7419}{634.832}{97.2982}{\styleG}{which is case 2 again.}
\justified{305.2147}{634.832}{164.7056}{\styleG}{Row 2 has the unoccupied square a2,}
\justified{473.2476}{634.832}{66.7527}{\styleG}{in the next row}
\justified{72}{648.381}{158.771}{\styleG}{ahead of the blue checkers in row 3.}
\justified{236.5638}{648.381}{222.2401}{\styleG}{The square a2 is not an opening of those checkers:}
\justified{464.5966}{648.381}{75.4037}{\styleG}{1) a blue checker}
\justified{72}{661.9299}{447.4038}{\styleG}{on a2 would complete a wall in row 2, 2) row 2 is not Blue's far row, and 3) Blue has no wall in row 1.}
\justified{72}{681.955}{116.291}{\styleG}{Row 1 holds red checkers,}
\justified{191.4001}{681.955}{70.0037}{\styleG}{which is case 1.}
\justified{267.3275}{681.955}{258.8727}{\styleG}{The square a2 is an opening of every red checker in row 1.}
\piece{532.1238}{681.955}{\styleG}{A}
\justified{72}{695.504}{202.7237}{\styleG}{red checker on a2 would not complete a wall,}
\justified{278.171}{695.504}{156.3928}{\styleG}{because row 2 holds blue checkers.}
\justified{440.8801}{695.504}{99.12}{\styleG}{The red checker on a1}
\justified{72}{709.053}{245.5856}{\styleG}{has distance 0, and the red checker on b1 has distance 1.}
\piece{300.546}{749.8879}{\styleG}{10}
% Navigation
\put(72,-327.598){\hypertarget{reffigure.caption.11}{}}
\put(134.636,-325.407){\hyperlink{reffigure.caption.11}{\phantom{\rule{38.658bp}{11.871bp}}}}
\put(269.514,-325.407){\hyperlink{reffigure.caption.5}{\phantom{\rule{51.378bp}{11.871bp}}}}
\put(182.626,-485.656){\hyperlink{reffigure.caption.5}{\phantom{\rule{48.05bp}{12.518bp}}}}
\end{picture}\par

% Page 11
\newpage
\noindent\begin{picture}(612,0)%
\piece{72}{79.359}{\styleF}{7}
\justified{89.2154}{79.359}{52.9949}{\styleF}{Claim 4:}
\justified{149.3834}{79.359}{79.3201}{\styleF}{no deadlocks}
\justified{72}{110.675}{36.6546}{\styleH}{Claim 4}
\justified{111.368}{110.675}{201.6438}{\styleG}{is that deadlocks cannot occur in Counterflow.}
\justified{318.4554}{110.675}{221.5418}{\styleG}{In every reachable position in which neither player}
\justified{72}{124.224}{38.9237}{\styleG}{has won,}
\justified{113.9782}{124.224}{210.6328}{\styleG}{at least one of the two players has a legal move.}
\justified{330.4474}{124.224}{209.5528}{\styleG}{If the player whose turn it is has no legal move,}
\justified{72}{137.773}{250.0256}{\styleG}{his turn is skipped, and the other player has a legal move.}
\justified{72}{157.798}{74.171}{\styleH}{A skipped turn.}
\justified{152.588}{157.798}{52.4946}{\styleG}{In Figure 8,}
\justified{208.6171}{157.798}{71.64}{\styleG}{it is Blue's turn.}
\justified{286.6717}{157.798}{107.171}{\styleG}{Blue has no legal move,}
\justified{397.3772}{157.798}{118.6256}{\styleG}{and Blue's turn is skipped.}
\piece{522.4283}{157.798}{\styleG}{Red}
\justified{72}{171.347}{256.582}{\styleG}{then has two legal moves, from a1 to a2 and from b1 to a2.}
\justified{72}{191.3721}{80.6619}{\styleH}{Proof of Claim 4.}
\justified{158.553}{191.3721}{269.182}{\styleG}{Take any reachable position in which neither player has won.}
\justified{433.6259}{191.3721}{53.6182}{\styleG}{By Claim 3,}
\justified{490.3423}{191.3721}{49.6582}{\styleG}{at least one}
\justified{72}{204.9211}{244.6256}{\styleG}{checker has an opening, and the shortest distance exists.}
\piece{322.0911}{204.9211}{\styleG}{Let}
\piece{339.372}{204.9211}{\styleI}{d}
\justified{348.133}{204.9211}{104.2582}{\styleG}{be the shortest distance.}
\piece{457.8676}{204.9211}{\styleG}{Let}
\piece{475.144}{204.9211}{\styleI}{X}
\justified{485.574}{204.9211}{54.4255}{\styleG}{be a checker}
\justified{72}{218.4701}{77.8474}{\styleG}{whose distance is}
\piece{153.323}{218.4701}{\styleI}{d}
\justified{159.345}{218.4701}{23.8473}{\styleG}{. Let}
\piece{186.665}{218.4701}{\styleI}{q}
\justified{195.595}{218.4701}{75.2619}{\styleG}{be an opening of}
\piece{274.328}{218.4701}{\styleI}{X}
\justified{285.494}{218.4701}{74.8255}{\styleG}{whose column is}
\piece{363.795}{218.4701}{\styleI}{d}
\justified{373.292}{218.4701}{127.2219}{\styleG}{columns from the column of}
\piece{503.991}{218.4701}{\styleI}{X}
\justified{511.682}{218.4701}{28.32}{\styleG}{. Two}
\justified{72}{232.0201}{49.0691}{\styleG}{cases arise.}
\justified{72}{252.0441}{32.6618}{\styleG}{Case 1:}
\piece{110.604}{252.0441}{\styleI}{d}
\justified{119.596}{252.0441}{38.9127}{\styleG}{is 0 or 1.}
\justified{164.3233}{252.0441}{48.4037}{\styleG}{The square}
\piece{215.701}{252.0441}{\styleI}{q}
\justified{224.126}{252.0441}{83.4437}{\styleG}{is straight ahead of}
\piece{310.536}{252.0441}{\styleI}{X}
\piece{321.197}{252.0441}{\styleG}{if}
\piece{330.833}{252.0441}{\styleI}{d}
\justified{339.825}{252.0441}{18.4255}{\styleG}{is 0,}
\justified{361.2832}{252.0441}{105.251}{\styleG}{and diagonally ahead of}
\piece{469.501}{252.0441}{\styleI}{X}
\piece{480.162}{252.0441}{\styleG}{if}
\piece{489.798}{252.0441}{\styleI}{d}
\justified{498.79}{252.0441}{18.4255}{\styleG}{is 1.}
\piece{523.0409}{252.0441}{\styleG}{The}
\piece{72}{265.5941}{\styleG}{checker}
\piece{108.806}{265.5941}{\styleI}{X}
\justified{119.497}{265.5941}{136.2328}{\styleG}{can make a forward move onto}
\piece{258.726}{265.5941}{\styleI}{q}
\piece{264.18}{265.5941}{\styleG}{.}
\justified{272.7654}{265.5941}{80.8691}{\styleG}{The move is legal,}
\piece{356.7109}{265.5941}{\styleG}{because}
\piece{394.232}{265.5941}{\styleI}{q}
\justified{402.686}{265.5941}{70.811}{\styleG}{is an opening of}
\piece{476.494}{265.5941}{\styleI}{X}
\piece{484.185}{265.5941}{\styleG}{.}
\justified{492.7705}{265.5941}{47.2254}{\styleG}{The player}
\justified{72}{279.1431}{44.2691}{\styleG}{who owns}
\piece{118.996}{279.1431}{\styleI}{X}
\justified{129.414}{279.1431}{75.1964}{\styleG}{has a legal move.}
\justified{72}{299.1681}{32.6946}{\styleG}{Case 2:}
\piece{110.708}{299.1681}{\styleI}{d}
\justified{119.735}{299.1681}{55.9746}{\styleG}{is 2 or more.}
\piece{181.5787}{299.1681}{\styleG}{Let}
\piece{199.948}{299.1681}{\styleI}{p}
\justified{208.407}{299.1681}{88.9855}{\styleG}{be the square beside}
\piece{300.4}{299.1681}{\styleI}{q}
\justified{308.86}{299.1681}{71.9564}{\styleG}{in the same row,}
\justified{383.8927}{299.1681}{59.9128}{\styleG}{on the side of}
\piece{446.813}{299.1681}{\styleI}{q}
\justified{455.273}{299.1681}{84.7308}{\styleG}{that is nearer to the}
\justified{72}{312.7171}{44.5419}{\styleG}{column of}
\piece{119.269}{312.7171}{\styleI}{X}
\piece{126.959}{312.7171}{\styleG}{.}
\justified{135.1408}{312.7171}{64.2328}{\styleG}{The column of}
\piece{202.919}{312.7171}{\styleI}{p}
\piece{211.101}{312.7171}{\styleG}{is}
\piece{221.104}{312.7171}{\styleI}{d}
\piece{228.641}{312.7171}{\styleK}{\char0{}}
\justified{238.632}{312.7171}{132.4146}{\styleG}{1 columns from the column of}
\piece{373.773}{312.7171}{\styleI}{X}
\piece{381.464}{312.7171}{\styleG}{.}
\justified{72}{332.7421}{48.9273}{\styleG}{The square}
\piece{125.236}{332.7421}{\styleI}{p}
\justified{134.181}{332.7421}{52.8764}{\styleG}{is occupied,}
\justified{190.7338}{332.7421}{109.8764}{\styleG}{for the following reason.}
\piece{307.2102}{332.7421}{\styleG}{Suppose}
\piece{348.493}{332.7421}{\styleI}{p}
\justified{357.4391}{332.7421}{77.7055}{\styleG}{were unoccupied.}
\justified{441.7445}{332.7421}{48.9273}{\styleG}{The square}
\piece{494.9791}{332.7421}{\styleI}{p}
\justified{503.9241}{332.7421}{36.0763}{\styleG}{is in the}
\justified{72.0001}{346.2911}{78.491}{\styleG}{next row ahead of}
\piece{153.3731}{346.2911}{\styleI}{X}
\piece{161.0641}{346.2911}{\styleG}{.}
\justified{169.475}{346.2911}{58.3637}{\styleG}{A checker on}
\piece{231.541}{346.2911}{\styleI}{p}
\justified{239.879}{346.2911}{118.8763}{\styleG}{would not complete a wall,}
\piece{361.679}{346.2911}{\styleG}{because}
\piece{399.09}{346.2911}{\styleI}{q}
\justified{407.428}{346.2911}{132.5673}{\styleG}{is an unoccupied square in the}
\justified{72}{359.8401}{43.7128}{\styleG}{same row.}
\justified{121.0255}{359.8401}{223.3419}{\styleG}{Condition 1 of the opening rule would be false, and}
\piece{347.766}{359.8401}{\styleI}{p}
\justified{355.804}{359.8401}{102.3274}{\styleG}{would be an opening of}
\piece{460.718}{359.8401}{\styleI}{X}
\piece{468.409}{359.8401}{\styleG}{.}
\justified{476.449}{359.8401}{54.6982}{\styleG}{The opening}
\piece{534.545}{359.8401}{\styleI}{p}
\justified{72}{373.3891}{81.3819}{\styleG}{would be nearer to}
\piece{156.108}{373.3891}{\styleI}{X}
\piece{166.526}{373.3891}{\styleG}{than}
\piece{188.039}{373.3891}{\styleI}{q}
\justified{193.493}{373.3891}{198.4582}{\styleG}{, which is impossible, because the distance of}
\piece{394.676}{373.3891}{\styleI}{X}
\piece{405.094}{373.3891}{\styleG}{is}
\piece{415.098}{373.3891}{\styleI}{d}
\piece{421.119}{373.3891}{\styleG}{.}
\piece{72}{393.4141}{\styleG}{Let}
\piece{88.65}{393.4141}{\styleI}{Y}
\justified{98.755}{393.4141}{76.3092}{\styleG}{be the checker on}
\piece{178.534}{393.4141}{\styleI}{p}
\piece{183.988}{393.4141}{\styleG}{.}
\justified{192.0935}{393.4141}{53.4328}{\styleG}{The checker}
\piece{247.629}{393.4141}{\styleI}{Y}
\justified{257.734}{393.4141}{80.5855}{\styleG}{can be red or blue.}
\justified{343.6977}{393.4141}{196.2983}{\styleG}{The rest of the proof shows that the sideways}
\justified{72}{406.9641}{35.7273}{\styleG}{move of}
\piece{109.909}{406.9641}{\styleI}{Y}
\piece{120.087}{406.9641}{\styleG}{from}
\piece{144.8391}{406.9641}{\styleI}{p}
\piece{153.0211}{406.9641}{\styleG}{to}
\piece{164.2361}{406.9641}{\styleI}{q}
\justified{172.4171}{406.9641}{33.72}{\styleG}{is legal.}
\justified{72.0001}{426.9881}{202.8438}{\styleG}{Look at the position after the sideways move.}
\justified{281.3239}{426.9881}{48.84}{\styleG}{The square}
\piece{334.3961}{426.9881}{\styleI}{p}
\justified{343.2621}{426.9881}{63.7091}{\styleG}{is unoccupied,}
\justified{410.5494}{426.9881}{64.3746}{\styleG}{and the square}
\piece{478.3381}{426.9881}{\styleI}{q}
\justified{487.2041}{426.9881}{52.8}{\styleG}{is occupied.}
\justified{72.0001}{440.5381}{53.4982}{\styleG}{The checker}
\piece{128.2251}{440.5381}{\styleI}{X}
\justified{138.6431}{440.5381}{84.5128}{\styleG}{has not moved, and}
\piece{226.7011}{440.5381}{\styleI}{p}
\justified{234.8821}{440.5381}{212.5419}{\styleG}{is an unoccupied square in the next row ahead of}
\piece{450.1501}{440.5381}{\styleI}{X}
\piece{457.8401}{440.5381}{\styleG}{.}
\justified{72.0001}{460.563}{69.2073}{\styleG}{After the move,}
\piece{145.2331}{460.563}{\styleI}{p}
\justified{153.7981}{460.563}{71.1382}{\styleG}{is an opening of}
\piece{228.0501}{460.563}{\styleI}{X}
\piece{235.7411}{460.563}{\styleG}{,}
\justified{241.6756}{460.563}{108.731}{\styleG}{for the following reason.}
\justified{356.4394}{460.563}{183.5564}{\styleG}{Each condition of the opening rule is true}
\piece{72.0001}{474.1121}{\styleG}{for}
\piece{87.4531}{474.1121}{\styleI}{X}
\piece{97.8781}{474.1121}{\styleG}{and}
\piece{117.1821}{474.1121}{\styleI}{p}
\justified{125.3701}{474.1121}{169.7129}{\styleG}{after the move exactly if it was true for}
\piece{297.8111}{474.1121}{\styleI}{X}
\piece{308.2351}{474.1121}{\styleG}{and}
\piece{326.7211}{474.1121}{\styleI}{q}
\justified{334.9101}{474.1121}{73.2982}{\styleG}{before the move.}
\justified{413.6737}{474.1121}{48.2073}{\styleG}{The row of}
\piece{465.4331}{474.1121}{\styleI}{p}
\piece{473.6221}{474.1121}{\styleG}{and}
\piece{492.1081}{474.1121}{\styleI}{q}
\justified{500.2961}{474.1121}{39.709}{\styleG}{holds the}
\justified{72.0001}{487.6611}{179.9674}{\styleG}{same checkers before and after the move.}
\justified{257.3457}{487.6611}{189.2838}{\styleG}{Condition 1 is true exactly if that row holds}
\piece{449.2851}{487.6611}{\styleI}{n}
\piece{456.1881}{487.6611}{\styleK}{\char0{}}
\justified{466.1121}{487.6611}{73.8873}{\styleG}{1 checkers of the}
\justified{72.0001}{501.2101}{34.1891}{\styleG}{color of}
\piece{108.8661}{501.2101}{\styleI}{X}
\piece{116.5571}{501.2101}{\styleG}{.}
\justified{124.6953}{501.2101}{358.1127}{\styleG}{Condition 2 is about the row in which the wall would be, and that row is the same.}
\justified{488.219}{501.2101}{51.7854}{\styleG}{Condition 3}
\justified{72.0001}{514.7591}{168.4256}{\styleG}{is about the next row ahead of that row,}
\justified{242.8367}{514.7591}{140.6182}{\styleG}{and the move has not changed it.}
\justified{388.5167}{514.7591}{74.3127}{\styleG}{Before the move,}
\piece{465.2451}{514.7591}{\styleI}{q}
\justified{473.0331}{514.7591}{66.9709}{\styleG}{was an opening}
\piece{72.0001}{528.3091}{\styleG}{of}
\piece{84.3651}{528.3091}{\styleI}{X}
\piece{92.0561}{528.3091}{\styleG}{,}
\justified{98.1979}{528.3091}{218.6293}{\styleG}{and at least one of the three conditions was false.}
\justified{323.1108}{528.3091}{137.4655}{\styleG}{The same condition is false for}
\piece{463.8561}{528.3091}{\styleI}{X}
\piece{474.8251}{528.3091}{\styleG}{and}
\piece{494.6741}{528.3091}{\styleI}{p}
\justified{503.4061}{528.3091}{36.589}{\styleG}{after the}
\piece{72.0001}{541.8581}{\styleG}{move.}
\justified{72.0001}{561.8831}{68.8473}{\styleG}{After the move,}
\justified{143.8256}{561.8831}{51.4037}{\styleG}{the opening}
\piece{198.9741}{561.8831}{\styleI}{p}
\piece{207.3561}{561.8831}{\styleG}{is}
\piece{217.5591}{561.8831}{\styleI}{d}
\piece{225.1701}{561.8831}{\styleK}{\char0{}}
\justified{235.2361}{561.8831}{133.4183}{\styleG}{1 columns from the column of}
\piece{371.5771}{561.8831}{\styleI}{X}
\piece{379.2681}{561.8831}{\styleG}{.}
\justified{387.7554}{561.8831}{67.6473}{\styleG}{The distance of}
\piece{458.3321}{561.8831}{\styleI}{X}
\piece{468.9501}{561.8831}{\styleG}{is}
\piece{479.1531}{561.8831}{\styleI}{d}
\piece{486.7641}{561.8831}{\styleK}{\char0{}}
\piece{496.8301}{561.8831}{\styleG}{1,}
\justified{507.9901}{561.8831}{32.0072}{\styleG}{and the}
\justified{72.0001}{575.4321}{83.3237}{\styleG}{shortest distance is}
\piece{158.5101}{575.4321}{\styleI}{d}
\piece{166.2161}{575.4321}{\styleK}{\char0{}}
\piece{176.3761}{575.4321}{\styleG}{1.}
\justified{190.6998}{575.4321}{349.2983}{\styleG}{The shortest distance after the move is shorter than the shortest distance before}
\justified{72.0001}{588.9811}{43.2001}{\styleG}{the move.}
\justified{121.4184}{588.9811}{212.291}{\styleG}{The sideways move restriction allows the move.}
\justified{339.9276}{588.9811}{154.1127}{\styleG}{The wall rule allows the move too,}
\justified{497.4004}{588.9811}{42.5999}{\styleG}{because a}
\justified{72.0001}{602.53}{360.4691}{\styleG}{sideways move leaves an unoccupied square in its row and cannot complete a wall.}
\justified{437.8474}{602.53}{79.811}{\styleG}{The move is legal.}
\piece{523.0366}{602.53}{\styleG}{The}
\justified{72.0001}{616.079}{74.2582}{\styleG}{player who owns}
\piece{148.4391}{616.079}{\styleI}{Y}
\justified{158.6171}{616.079}{75.1964}{\styleG}{has a legal move.}
\justified{239.2681}{616.079}{160.8982}{\styleG}{This completes the proof of Claim 4.}
\piece{300.5451}{749.8881}{\styleG}{11}
% Navigation
\put(72,-90.822){\hypertarget{refsection*.12}{}}
\put(72,-68.4){\hypertarget{refsection.7}{}}
\put(164.05,-161.156){\hyperlink{reffigure.caption.11}{\phantom{\rule{39.301bp}{11.871bp}}}}
\put(448.379,-194.73){\hyperlink{refsection*.10}{\phantom{\rule{37.137bp}{11.871bp}}}}
\put(72,0){\pdfbookmark[1]{Claim 4:  no deadlocks}{toc6}}
\end{picture}\par

% Page 12
\newpage
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=none,fill=shadeA] (179.859,198.81) --(179.859,91.0929) --(287.5761,91.0929) --(287.5761,198.81) --(179.859,198.81);
\path[draw=shadeB,fill=none,line width=0.4981bp] (201.4024,198.81) --(201.4024,91.0929);
\path[draw=shadeB,fill=none,line width=0.4981bp] (222.9458,198.81) --(222.9458,91.0929);
\path[draw=shadeB,fill=none,line width=0.4981bp] (244.4893,198.81) --(244.4893,91.0929);
\path[draw=shadeB,fill=none,line width=0.4981bp] (266.0327,198.81) --(266.0327,91.0929);
\path[draw=shadeB,fill=none,line width=0.4981bp] (179.859,177.2666) --(287.5761,177.2666);
\path[draw=shadeB,fill=none,line width=0.4981bp] (179.859,155.7232) --(287.5761,155.7232);
\path[draw=shadeB,fill=none,line width=0.4981bp] (179.859,134.1797) --(287.5761,134.1797);
\path[draw=shadeB,fill=none,line width=0.4981bp] (179.859,112.6363) --(287.5761,112.6363);
\path[draw=shadeC,fill=none,line width=1.0959bp] (179.859,198.81) --(179.859,91.0929) --(287.5761,91.0929) --(287.5761,198.81) --(179.859,198.81);
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (190.6307,101.8646) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (233.7175,101.8646) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (255.261,101.8646) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (276.8044,101.8646) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (212.1741,123.408) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (233.7175,123.408) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (255.261,123.408) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (276.8044,123.408) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (190.6307,144.9515) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (212.1741,144.9515) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (233.7175,144.9515) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (255.261,144.9515) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (276.8044,144.9515) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (190.6307,166.4949) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (212.1741,166.4949) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (233.7175,166.4949) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (276.8044,166.4949) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (190.6307,188.0383) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (212.1741,188.0383) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (255.261,188.0383) circle[radius=7.7556bp];
\path[draw=shadeI,fill=none,line width=2.2715bp] (242.5504,166.4949) --(252.1669,166.4949);
\path[draw=shadeI,fill=shadeI,line width=1.197bp] (255.2824,166.4949) --(251.0518,164.213) --(252.4661,166.4949) --(251.0518,168.7768) --(255.2824,166.4949);
\path[draw=none,fill=shadeA] (332.87,198.81) --(332.87,91.0929) --(440.5871,91.0929) --(440.5871,198.81) --(332.87,198.81);
\path[draw=shadeB,fill=none,line width=0.4981bp] (354.4134,198.81) --(354.4134,91.0929);
\path[draw=shadeB,fill=none,line width=0.4981bp] (375.9568,198.81) --(375.9568,91.0929);
\path[draw=shadeB,fill=none,line width=0.4981bp] (397.5002,198.81) --(397.5002,91.0929);
\path[draw=shadeB,fill=none,line width=0.4981bp] (419.0437,198.81) --(419.0437,91.0929);
\path[draw=shadeB,fill=none,line width=0.4981bp] (332.87,177.2666) --(440.5871,177.2666);
\path[draw=shadeB,fill=none,line width=0.4981bp] (332.87,155.7232) --(440.5871,155.7232);
\path[draw=shadeB,fill=none,line width=0.4981bp] (332.87,134.1797) --(440.5871,134.1797);
\path[draw=shadeB,fill=none,line width=0.4981bp] (332.87,112.6363) --(440.5871,112.6363);
\path[draw=shadeC,fill=none,line width=1.0959bp] (332.87,198.81) --(332.87,91.0929) --(440.5871,91.0929) --(440.5871,198.81) --(332.87,198.81);
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (343.6417,101.8646) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (386.7285,101.8646) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (408.272,101.8646) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (429.8154,101.8646) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (365.1851,123.408) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (386.7285,123.408) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (408.272,123.408) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (429.8154,123.408) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (343.6417,144.9515) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeD,line width=0.5978bp] (365.1851,144.9515) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (386.7285,144.9515) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (408.272,144.9515) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (429.8154,144.9515) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (343.6417,166.4949) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (365.1851,166.4949) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (408.272,166.4949) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (429.8154,166.4949) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (343.6417,188.0383) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (365.1851,188.0383) circle[radius=7.7556bp];
\path[draw=shadeC,fill=shadeE,line width=0.5978bp] (408.272,188.0383) circle[radius=7.7556bp];
\path[draw=shadeI,fill=none,line width=2.2715bp] (371.4326,151.1989) --(384.5317,164.298);
\path[draw=shadeI,fill=shadeI,line width=0.8464bp] (386.7346,166.501) --(385.3568,161.896) --(384.7433,164.5096) --(382.1297,165.1231) --(386.7346,166.501);
\end{tikzpicture}}
\justified{72}{79.359}{120.2947}{\styleH}{An example of both cases.}
\justified{197.748}{79.359}{213.7201}{\styleG}{Figure 9 shows two successive positions on the 5}
\piece{412.981}{79.359}{\styleK}{\char2{}}
\justified{422.972}{79.359}{35.7491}{\styleG}{5 board.}
\piece{189.082}{206.381}{\styleO}{a}
\piece{210.43}{206.381}{\styleO}{b}
\piece{232.169}{206.381}{\styleO}{c}
\piece{253.517}{206.381}{\styleO}{d}
\piece{275.255}{206.381}{\styleO}{e}
\piece{172.985}{190.402}{\styleO}{1}
\piece{172.985}{168.859}{\styleO}{2}
\piece{172.985}{147.281}{\styleO}{3}
\piece{172.985}{125.773}{\styleO}{4}
\piece{172.985}{104.195}{\styleO}{5}
\piece{208.22}{149.239}{\styleW}{X}
\piece{230.095}{170.782}{\styleW}{Y}
\piece{228.188}{219.731}{\styleE}{(a)}
\piece{342.093}{206.381}{\styleO}{a}
\piece{363.441}{206.381}{\styleO}{b}
\piece{385.18}{206.381}{\styleO}{c}
\piece{406.528}{206.381}{\styleO}{d}
\piece{428.266}{206.381}{\styleO}{e}
\piece{325.996}{190.402}{\styleO}{1}
\piece{325.996}{168.859}{\styleO}{2}
\piece{325.996}{147.281}{\styleO}{3}
\piece{325.996}{125.773}{\styleO}{4}
\piece{325.996}{104.195}{\styleO}{5}
\piece{361.231}{149.239}{\styleW}{X}
\piece{404.649}{170.782}{\styleW}{Y}
\piece{380.92}{219.731}{\styleE}{(b)}
\justified{72}{232.001}{38.4756}{\styleD}{Figure 9.}
\justified{116.148}{232.001}{136.8961}{\styleE}{Two successive positions on the 5}
\piece{254.597}{232.001}{\styleR}{\char2{}}
\justified{263.893}{232.001}{33.1157}{\styleE}{5 board.}
\justified{302.6774}{232.001}{68.0545}{\styleE}{(a) Red to move.}
\justified{376.4106}{232.001}{105.0656}{\styleE}{The shortest distance is 2,}
\justified{484.5446}{232.001}{55.4518}{\styleE}{and the arrow}
\justified{72}{243.956}{179.008}{\styleE}{shows the sideways move of the red checker}
\piece{253.38}{243.956}{\styleV}{Y}
\justified{263.055}{243.956}{57.5838}{\styleE}{from c2 to d2.}
\justified{326.1979}{243.956}{71.123}{\styleE}{(b) Blue to move.}
\justified{402.8701}{243.956}{104.7368}{\styleE}{The shortest distance is 1,}
\justified{510.5657}{243.956}{29.4296}{\styleE}{and the}
\justified{72}{255.911}{201.5135}{\styleE}{arrow shows the forward move of the blue checker}
\piece{276.004}{255.911}{\styleV}{X}
\justified{285.518}{255.911}{56.4481}{\styleE}{from b3 to c2.}
\justified{72}{286.675}{216.6001}{\styleG}{Figure 9(a) shows the position of Figure 2 again,}
\justified{291.9383}{286.675}{81.7418}{\styleG}{with Red to move.}
\justified{379.8765}{286.675}{114.9709}{\styleG}{The shortest distance is 2.}
\justified{501.0329}{286.675}{38.9672}{\styleG}{The blue}
\justified{72}{300.225}{201.6765}{\styleG}{checker on b3 has distance 2, and it is marked}
\piece{276.542}{300.225}{\styleI}{X}
\piece{284.233}{300.225}{\styleG}{.}
\justified{292.633}{300.225}{89.2037}{\styleG}{The only opening of}
\piece{384.709}{300.225}{\styleI}{X}
\justified{395.271}{300.225}{71.3236}{\styleG}{is the square d2,}
\justified{469.5074}{300.225}{36.8073}{\styleG}{which is}
\piece{509.185}{300.225}{\styleI}{q}
\justified{514.639}{300.225}{25.3636}{\styleG}{. The}
\justified{72}{313.774}{207.9164}{\styleG}{square beside d2 on the side of column b is c2,}
\justified{283.1455}{313.774}{37.0691}{\styleG}{which is}
\piece{324.155}{313.774}{\styleI}{p}
\piece{329.61}{313.774}{\styleG}{.}
\justified{338.3918}{313.774}{153.011}{\styleG}{The square c2 holds a red checker,}
\piece{494.6319}{313.774}{\styleG}{marked}
\piece{529.822}{313.774}{\styleI}{Y}
\piece{537.2729}{313.774}{\styleG}{.}
\justified{71.9999}{327.323}{65.9455}{\styleG}{Case 2 applies.}
\justified{143.5527}{327.323}{98.0619}{\styleG}{The sideways move of}
\piece{243.8989}{327.323}{\styleI}{Y}
\justified{254.1779}{327.323}{96.0328}{\styleG}{from c2 to d2 is legal.}
\justified{355.818}{327.323}{184.1783}{\styleG}{This move is Red's only legal move in the}
\piece{72}{340.872}{\styleG}{position.}
\justified{72}{360.534}{205.5711}{\styleG}{Figure 9(b) shows the position after that move,}
\justified{280.5383}{360.534}{83.8909}{\styleG}{with Blue to move.}
\justified{370.1674}{360.534}{156.4911}{\styleG}{The square c2 is now an opening of}
\piece{529.582}{360.534}{\styleI}{X}
\piece{537.2729}{360.534}{\styleG}{,}
\justified{71.9999}{374.084}{141.6001}{\styleG}{one column from the column of}
\piece{216.9509}{374.084}{\styleI}{X}
\piece{224.6419}{374.084}{\styleG}{.}
\justified{233.7619}{374.084}{115.5273}{\styleG}{The shortest distance is 1.}
\justified{355.682}{374.084}{66.9927}{\styleG}{Case 1 applies.}
\justified{429.0675}{374.084}{54.1309}{\styleG}{The checker}
\piece{486.5479}{374.084}{\styleI}{X}
\justified{497.5919}{374.084}{42.4037}{\styleG}{can move}
\justified{71.9999}{387.633}{158.6511}{\styleG}{diagonally forward from b3 onto c2.}
\justified{236.1055}{387.633}{227.0182}{\styleG}{This move is Blue's only legal move in the position.}
\piece{71.9999}{428.146}{\styleF}{8}
\justified{89.2154}{428.146}{52.9949}{\styleF}{Claim 5:}
\justified{149.3833}{428.146}{54.5873}{\styleF}{no cycles}
\justified{71.9999}{459.099}{37.7019}{\styleH}{Claim 5}
\justified{113.4679}{459.099}{191.4219}{\styleG}{is that cycles cannot occur in Counterflow.}
\justified{311.8935}{459.099}{228.1091}{\styleG}{No move leads to a position that was on the board}
\justified{71.9999}{472.648}{109.3092}{\styleG}{earlier in the same game.}
\justified{186.7637}{472.648}{120.6873}{\styleG}{No game can go on forever.}
\justified{312.9055}{472.648}{92.16}{\styleG}{Counterflow is finite.}
\justified{71.9999}{492.31}{81.0546}{\styleH}{Proof of Claim 5.}
\justified{159.1409}{492.31}{128.5201}{\styleG}{The proof uses two numbers.}
\justified{293.7483}{492.31}{164.3564}{\styleG}{The first number is the total advance.}
\justified{464.192}{492.31}{75.8073}{\styleG}{The advance of a}
\justified{71.9999}{505.859}{178.6365}{\styleG}{checker is the number of rows behind it.}
\justified{256.8001}{505.859}{93.5891}{\styleG}{A red checker in row}
\piece{353.5849}{505.859}{\styleI}{r}
\justified{361.2779}{505.859}{53.2037}{\styleG}{has advance}
\piece{417.6819}{505.859}{\styleI}{r}
\piece{423.8659}{505.859}{\styleK}{\char0{}}
\piece{434.0319}{505.859}{\styleG}{1,}
\justified{445.5301}{505.859}{94.4727}{\styleG}{and a blue checker in}
\piece{71.9999}{519.4081}{\styleG}{row}
\piece{91.5369}{519.4081}{\styleI}{r}
\justified{98.8769}{519.4081}{52.8546}{\styleG}{has advance}
\piece{154.5759}{519.4081}{\styleI}{n}
\piece{161.5899}{519.4081}{\styleK}{\char0{}}
\piece{171.6249}{519.4081}{\styleI}{r}
\justified{176.1189}{519.4081}{25.32}{\styleG}{. The}
\justified{204.2889}{519.4081}{62.1273}{\styleH}{total advance}
\justified{269.2599}{519.4081}{248.1493}{\styleG}{is the sum of the advances of all checkers of both colors.}
\piece{523.0383}{519.4081}{\styleG}{The}
\justified{71.9999}{532.958}{173.6183}{\styleG}{second number is the shortest distance.}
\justified{252.0764}{532.958}{54.3709}{\styleG}{By Claim 3,}
\justified{310.0146}{532.958}{229.9854}{\styleG}{the shortest distance exists as long as neither player}
\justified{71.9999}{546.507}{38.6728}{\styleG}{has won.}
\justified{71.9999}{566.1691}{187.9747}{\styleG}{A forward move raises the total advance,}
\justified{264.7092}{566.1691}{259.5491}{\styleG}{because the checker lands in a row that is further ahead.}
\piece{532.1237}{566.1691}{\styleG}{A}
\justified{71.9999}{579.718}{220.5601}{\styleG}{sideways move does not change the total advance.}
\justified{298.4837}{579.718}{241.5165}{\styleG}{A sideways move that does not win lowers the shortest}
\piece{71.9999}{593.267}{\styleG}{distance,}
\justified{113.4545}{593.267}{146.4328}{\styleG}{by the sideways move restriction.}
\justified{265.6474}{593.267}{156.011}{\styleG}{A skipped turn changes no checker.}
\justified{427.4184}{593.267}{112.5818}{\styleG}{A winning move ends the}
\justified{71.9999}{606.817}{298.8874}{\styleG}{game, and so no position in which a player has won comes up twice.}
\justified{71.9999}{626.479}{147.4037}{\styleG}{Take any move that does not win,}
\justified{222.4036}{626.479}{234.3491}{\styleG}{and call the position after the move the later position.}
\justified{462.5346}{626.479}{77.4655}{\styleG}{Take any position}
\justified{71.9999}{640.028}{386.4437}{\styleG}{that was on the board earlier in the same game, and call that position the earlier position.}
\justified{463.8982}{640.028}{70.811}{\styleG}{Two cases arise.}
\justified{71.9999}{659.6901}{32.9128}{\styleG}{Case 1:}
\justified{111.3381}{659.6901}{405.5127}{\styleG}{at least one of the moves from the earlier position to the later position was a forward move.}
\piece{523.0364}{659.6901}{\styleG}{The}
\justified{71.9999}{673.239}{258.742}{\styleG}{total advance never goes down, and it went up at least once.}
\justified{336.0328}{673.239}{203.9671}{\styleG}{The total advance is larger in the later position.}
\justified{71.9999}{692.902}{33.0109}{\styleG}{Case 2:}
\justified{111.6436}{692.902}{405.0548}{\styleG}{every one of the moves from the earlier position to the later position was a sideways move.}
\piece{523.0366}{692.902}{\styleG}{The}
\justified{71.9999}{706.451}{192.0983}{\styleG}{total advance is the same in both positions.}
\justified{270.6546}{706.451}{269.3456}{\styleG}{Each of these sideways moves lowered the shortest distance.}
\justified{71.9999}{720}{226.9529}{\styleG}{The shortest distance is smaller in the later position.}
\piece{300.5449}{749.8881}{\styleG}{12}
% Navigation
\put(72,-83.458){\hypertarget{reffigure.caption.13}{}}
\put(72,-442.349){\hypertarget{refsection*.14}{}}
\put(72,-406.461){\hypertarget{refsection.8}{}}
\put(196.752,-82.717){\hyperlink{reffigure.caption.13}{\phantom{\rule{38.657bp}{11.871bp}}}}
\put(71.004,-290.033){\hyperlink{reffigure.caption.13}{\phantom{\rule{51.256bp}{11.75bp}}}}
\put(220.928,-290.033){\hyperlink{reffigure.caption.2}{\phantom{\rule{39.147bp}{11.75bp}}}}
\put(71.004,-363.892){\hyperlink{reffigure.caption.13}{\phantom{\rule{51.569bp}{11.75bp}}}}
\put(267.203,-536.316){\hyperlink{refsection*.10}{\phantom{\rule{37.514bp}{11.751bp}}}}
\put(72,0){\pdfbookmark[1]{Claim 5:  no cycles}{toc7}}
\end{picture}\par

% Page 13
\newpage
\noindent\begin{picture}(612,0)%
\justified{72}{79.359}{59.2583}{\styleG}{In both cases,}
\justified{133.811}{79.359}{240.7854}{\styleG}{one of the two numbers is different in the later position,}
\justified{377.1492}{79.359}{162.851}{\styleG}{and so the two positions are different.}
\justified{72}{92.908}{329.7601}{\styleG}{No move leads to a position that was on the board earlier in the same game.}
\justified{72}{112.933}{168.262}{\styleG}{Two turns in a row are never skipped,}
\justified{243.8074}{112.933}{199.4292}{\styleG}{because at least one player has a legal move,}
\justified{446.782}{112.933}{52.5055}{\styleG}{by Claim 4.}
\justified{505.7239}{112.933}{34.2763}{\styleG}{At least}
\justified{72}{126.4821}{184.9311}{\styleG}{every other turn, a new position comes up.}
\justified{262.3638}{126.4821}{277.6366}{\styleG}{The board has a limited number of positions, and so a game has}
\justified{72}{140.0311}{119.9674}{\styleG}{a limited number of moves.}
\justified{197.4219}{140.0311}{120.6873}{\styleG}{No game can go on forever.}
\justified{323.5638}{140.0311}{160.8982}{\styleG}{This completes the proof of Claim 5.}
\piece{72}{181.6211}{\styleF}{9}
\justified{89.2154}{181.6211}{52.9949}{\styleF}{Claim 6:}
\justified{149.3834}{181.6211}{114.7553}{\styleF}{exactly one winner}
\justified{72}{212.9371}{36.6655}{\styleH}{Claim 6}
\justified{111.392}{212.9371}{134.1383}{\styleG}{is that Counterflow is decisive.}
\justified{250.9848}{212.9371}{223.8109}{\styleG}{Every game ends with a win for exactly one player.}
\justified{72}{232.9621}{80.4219}{\styleH}{Proof of Claim 6.}
\justified{158.199}{232.9621}{53.4655}{\styleG}{By Claim 5,}
\justified{214.6536}{232.9621}{75.971}{\styleG}{every game ends.}
\justified{296.3954}{232.9621}{152.411}{\styleG}{A game can end in two ways only:}
\justified{454.5774}{232.9621}{73.3418}{\styleG}{1) a player wins,}
\piece{530.9083}{232.9621}{\styleG}{or}
\justified{72}{246.5111}{266.8692}{\styleG}{2) neither player has won and neither player has a legal move.}
\justified{344.0292}{246.5111}{131.6837}{\styleG}{The second way is a deadlock,}
\justified{478.2002}{246.5111}{61.8}{\styleG}{and deadlocks}
\justified{72}{260.0611}{112.2765}{\styleG}{cannot occur, by Claim 4.}
\justified{189.731}{260.0611}{126.4255}{\styleG}{Every game ends with a win.}
\justified{72}{280.0851}{445.3968}{\styleG}{A player moves only checkers of his own color, and so a player can win only with a move of his own.}
\piece{523.0368}{280.0851}{\styleG}{The}
\justified{72}{293.6351}{257.4765}{\styleG}{last move of a game is a win for the player who makes it,}
\justified{333.0111}{293.6351}{124.3855}{\styleG}{and not for the other player.}
\justified{463.8111}{293.6351}{76.1891}{\styleG}{Every game ends}
\justified{72}{307.1841}{146.171}{\styleG}{with a win for exactly one player.}
\justified{223.6256}{307.1841}{160.8982}{\styleG}{This completes the proof of Claim 6.}
\piece{72}{348.7741}{\styleF}{10}
\justified{96.3886}{348.7741}{120.8811}{\styleF}{Checks by program}
\justified{72}{380.0901}{241.1237}{\styleG}{The proofs in this paper do not depend on a computer.}
\justified{319.3419}{380.0901}{143.8036}{\styleG}{As a safeguard against mistakes,}
\justified{466.5056}{380.0901}{73.4945}{\styleG}{every step of the}
\justified{72}{393.6391}{162.1637}{\styleG}{proofs was also checked by program.}
\justified{72}{413.6641}{102.8401}{\styleH}{Every position on the}
\piece{178.852}{413.6641}{\styleG}{5}
\piece{186.297}{413.6641}{\styleK}{\char2{}}
\piece{196.764}{413.6641}{\styleG}{5}
\piece{206.23}{413.6641}{\styleH}{board.}
\justified{244.221}{413.6641}{295.7784}{\styleG}{A program went through all 9,816,086,280 positions with ten red}
\justified{72}{427.2131}{172.462}{\styleG}{checkers and ten blue checkers on the 5}
\piece{245.938}{427.2131}{\styleK}{\char2{}}
\justified{255.891}{427.2131}{35.7055}{\styleG}{5 board.}
\justified{297.0074}{427.2131}{242.9892}{\styleG}{In 9,240,427,245 of these positions, every wall is a near}
\justified{72}{440.7621}{80.4655}{\styleG}{wall or a far wall,}
\justified{156.2946}{440.7621}{123.7092}{\styleG}{and neither player has won.}
\justified{286.7784}{440.7621}{54.8182}{\styleG}{By Claim 1,}
\justified{345.4257}{440.7621}{148.5055}{\styleG}{every reachable position on the 5}
\piece{495.773}{440.7621}{\styleK}{\char2{}}
\justified{506.093}{440.7621}{33.9055}{\styleG}{5 board}
\justified{72}{454.3121}{213.8401}{\styleG}{in which neither player has won is among them.}
\justified{292.1456}{454.3121}{121.811}{\styleG}{For each of these positions,}
\justified{417.4039}{454.3121}{122.5964}{\styleG}{the program confirmed four}
\piece{72}{467.8611}{\styleG}{things.}
\justified{107.3128}{467.8611}{339.1091}{\styleG}{1) At least one checker has an unoccupied square in the next row ahead of it,}
\justified{449.531}{467.8611}{61.5272}{\styleG}{as in Claim 2.}
\justified{516.971}{467.8611}{23.0291}{\styleG}{2) At}
\justified{72}{481.4101}{148.331}{\styleG}{least one checker has an opening,}
\justified{223.6692}{481.4101}{62.0618}{\styleG}{as in Claim 3.}
\justified{291.9165}{481.4101}{232.0364}{\styleG}{3) The move named in the proof of Claim 4 is legal,}
\piece{527.2802}{481.4101}{\styleG}{for}
\justified{72}{494.9591}{122.3129}{\styleG}{every choice of the checker}
\piece{197.768}{494.9591}{\styleI}{X}
\justified{208.914}{494.9591}{71.1382}{\styleG}{and the opening}
\piece{283.513}{494.9591}{\styleI}{q}
\piece{288.968}{494.9591}{\styleG}{.}
\justified{298.2408}{494.9591}{241.7564}{\styleG}{4) Every legal move that takes a checker out of a wall}
\justified{72}{508.5081}{91.1456}{\styleG}{or completes a wall,}
\justified{167.291}{508.5081}{100.5818}{\styleG}{and that does not win,}
\justified{272.0183}{508.5081}{267.9819}{\styleG}{leads to a position in which every wall is again a near wall}
\justified{72}{522.0581}{59.1928}{\styleG}{or a far wall.}
\justified{138.491}{522.0581}{151.0801}{\styleG}{The program found no exception.}
\justified{296.8584}{522.0581}{114.2946}{\styleG}{The same check on the 3}
\piece{413.118}{522.0581}{\styleK}{\char2{}}
\justified{423.5641}{522.0581}{36.9709}{\styleG}{3 board,}
\justified{464.8005}{522.0581}{75.1964}{\styleG}{with 1,169 of its}
\justified{72.0001}{535.6072}{70.3855}{\styleG}{1,680 positions,}
\justified{146.3347}{535.6072}{116.6946}{\styleG}{found no exception either.}
\justified{269.9456}{535.6072}{219.9164}{\styleG}{Every wall is a near wall in the starting position,}
\justified{493.8111}{535.6072}{46.1891}{\styleG}{and so the}
\justified{72.0001}{549.1561}{225.622}{\styleG}{fourth check confirms Claim 1 on these two boards.}
\piece{72.0001}{569.1812}{\styleH}{Games.}
\justified{113.7691}{569.1812}{300.0002}{\styleG}{A second program played 14,400 games with random legal moves.}
\justified{420.6966}{569.1812}{119.3019}{\styleG}{It played 10,000 games on}
\justified{72.0001}{582.7301}{21.9164}{\styleG}{the 5}
\piece{95.5771}{582.7301}{\styleK}{\char2{}}
\justified{105.7171}{582.7301}{36.1528}{\styleG}{5 board,}
\justified{145.0989}{582.7301}{63.6218}{\styleG}{3,000 on the 7}
\piece{210.3831}{582.7301}{\styleK}{\char2{}}
\justified{220.5231}{582.7301}{36.1527}{\styleG}{7 board,}
\justified{259.9049}{582.7301}{63.6219}{\styleG}{1,000 on the 9}
\piece{325.1891}{582.7301}{\styleK}{\char2{}}
\justified{335.3291}{582.7301}{36.1528}{\styleG}{9 board,}
\justified{374.7109}{582.7301}{79.7783}{\styleG}{and 400 on the 11}
\piece{456.1491}{582.7301}{\styleK}{\char2{}}
\justified{466.2891}{582.7301}{41.6073}{\styleG}{11 board.}
\piece{513.951}{582.7301}{\styleG}{These}
\justified{72.0001}{596.2791}{123.3492}{\styleG}{games had 1,418,244 turns,}
\justified{199.5056}{596.2791}{121.5928}{\styleG}{counting the skipped turns.}
\justified{328.2657}{596.2791}{62.7382}{\styleG}{At every turn,}
\justified{395.1494}{596.2791}{144.851}{\styleG}{the program confirmed Claim 1,}
\justified{72.0001}{609.8281}{38.4655}{\styleG}{Claim 2,}
\justified{114.2947}{609.8281}{38.4655}{\styleG}{Claim 3,}
\justified{156.5892}{609.8281}{340.1455}{\styleG}{and the moves named in the proof of Claim 4 for the position on the board.}
\justified{503.5093}{609.8281}{36.4909}{\styleG}{In every}
\piece{72.0001}{623.3781}{\styleG}{game,}
\justified{103.4292}{623.3781}{349.2219}{\styleG}{the program kept track of each player's original walls and completed walls,}
\justified{457.7893}{623.3781}{82.211}{\styleG}{as in the proof of}
\justified{72.0001}{636.9271}{38.9128}{\styleG}{Claim 1.}
\justified{118.3529}{636.9271}{365.5856}{\styleG}{No original wall lost a checker before the original wall ahead of it had lost one.}
\justified{491.3785}{636.9271}{48.6218}{\styleG}{Every wall}
\justified{72.0001}{650.4761}{468.0001}{\styleG}{that a move completed without winning was in the mover's far row or immediately behind a completed wall.}
\justified{72.0001}{664.0251}{151.3093}{\styleG}{No completed wall lost a checker.}
\justified{229.8657}{664.0251}{66.0982}{\styleG}{In every game,}
\justified{299.6076}{664.0251}{240.3928}{\styleG}{the program confirmed the statements in the proofs of}
\justified{72.0001}{677.5741}{93.5346}{\styleG}{Claim 5 and Claim 6.}
\justified{170.9675}{677.5741}{197.3891}{\styleG}{Every forward move raised the total advance.}
\justified{373.7784}{677.5741}{166.2217}{\styleG}{Every sideways move that did not win}
\justified{72.0001}{691.1241}{250.8765}{\styleG}{kept the total advance and lowered the shortest distance.}
\justified{329.4221}{691.1241}{210.5783}{\styleG}{No move led to a position that had been on the}
\justified{72.0001}{704.6731}{139.8874}{\styleG}{board earlier in the same game.}
\justified{218.2475}{704.6731}{175.8219}{\styleG}{Two turns in a row were never skipped.}
\justified{400.4294}{704.6731}{139.5709}{\styleG}{Every game ended with exactly}
\justified{72.0001}{718.2221}{50.9019}{\styleG}{one winner.}
\piece{300.5451}{749.8881}{\styleG}{13}
% Navigation
\put(72,-195.825){\hypertarget{refsection*.15}{}}
\put(72,-326.727){\hypertarget{refsection.10}{}}
\put(72,-159.575){\hypertarget{refsection.9}{}}
\put(460.065,-116.291){\hyperlink{refsection*.12}{\phantom{\rule{37.495bp}{11.751bp}}}}
\put(172.873,-236.32){\hyperlink{refsection*.14}{\phantom{\rule{37.059bp}{11.87bp}}}}
\put(145.698,-263.419){\hyperlink{refsection*.12}{\phantom{\rule{36.846bp}{11.751bp}}}}
\put(302.13,-444.12){\hyperlink{refsection*.4}{\phantom{\rule{37.732bp}{11.805bp}}}}
\put(472.173,-471.219){\hyperlink{refsection*.8}{\phantom{\rule{37.153bp}{11.751bp}}}}
\put(246.668,-484.768){\hyperlink{refsection*.10}{\phantom{\rule{37.332bp}{11.751bp}}}}
\put(450.195,-484.768){\hyperlink{refsection*.12}{\phantom{\rule{37.331bp}{11.751bp}}}}
\put(169.468,-550.261){\hyperlink{refsection*.4}{\phantom{\rule{36.847bp}{9.498bp}}}}
\put(500.283,-599.637){\hyperlink{refsection*.4}{\phantom{\rule{37.986bp}{11.75bp}}}}
\put(71.004,-613.186){\hyperlink{refsection*.8}{\phantom{\rule{37.729bp}{11.75bp}}}}
\put(113.298,-613.186){\hyperlink{refsection*.10}{\phantom{\rule{37.728bp}{11.75bp}}}}
\put(325.325,-613.186){\hyperlink{refsection*.12}{\phantom{\rule{37.729bp}{11.75bp}}}}
\put(71.004,-640.285){\hyperlink{refsection*.4}{\phantom{\rule{38.174bp}{11.751bp}}}}
\put(71.004,-680.932){\hyperlink{refsection*.14}{\phantom{\rule{36.819bp}{11.75bp}}}}
\put(126.984,-680.932){\hyperlink{refsection*.15}{\phantom{\rule{36.819bp}{11.75bp}}}}
\put(72,0){\pdfbookmark[1]{Claim 6:  exactly one winner}{toc8}}
\put(72,0){\pdfbookmark[1]{Checks by program}{toc9}}
\end{picture}\par

% Page 14
\newpage
\noindent\begin{picture}(612,0)%
\justified{72}{79.359}{69.1419}{\styleH}{The programs.}
\justified{146.974}{79.359}{187.6582}{\styleG}{The two programs were written separately,}
\justified{337.6758}{79.359}{202.3201}{\styleG}{and neither program uses code from the other.}
\justified{72}{92.908}{38.5637}{\styleG}{On the 3}
\piece{112.258}{92.908}{\styleK}{\char2{}}
\justified{122.432}{92.908}{36.24}{\styleG}{3 board,}
\justified{162.0211}{92.908}{193.5274}{\styleG}{both programs went through every position,}
\justified{358.8976}{92.908}{181.1019}{\styleG}{and their counts of positions and of legal}
\justified{72}{106.457}{90.491}{\styleG}{moves agree exactly.}
\justified{167.9019}{106.457}{372.0983}{\styleG}{The second program also agrees with the program of the web version of Counterflow.}
\justified{72}{120.006}{468.0004}{\styleG}{The two were compared at 64,095 turns of random games on the same four boards, and they listed the same}
\justified{72}{133.5551}{243.5129}{\styleG}{legal moves for both players at every one of these turns.}
\piece{300.545}{749.8881}{\styleG}{14}
% Navigation
\end{picture}\par
\end{document}